\pdfoutput=1
\pdftrailerid{}
\documentclass[reprint,superscriptaddress,nofootinbib,amsmath,amssymb,aps,physrev,longbibliography,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{bm}
\usepackage{graphicx}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Dissipation barriers and intermittency scaling in quantics tensor-train compression of turbulent flows},
  pdfauthor={Ruifeng Cao, Xidan Song}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\col}{col}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\dist}{dist}

\makeatletter
\newcommand*\@emit@fn[1]{\frontmatter@footnote{#1}}
\newcommand*\@join@fn[2]{\relax\@if@empty{#1}{\@emit@fn{#2}}{#1\comma@space\@emit@fn{#2}}}
\renewcommand*\@author@join@[3]{\renewcommand*\@author{{#1}{\@join@fn{#2}{#3}}}}
\renewcommand*\doauthor[3]{%
  \ignorespaces#1\unskip\@listcomma
  \begingroup
   #3%
  \@if@empty{#2}{\endgroup{}{}}{\endgroup{\comma@space}{}#2}%
  \space \@listand
}
\makeatother

\begin{document}

\title{Dissipation barriers and intermittency scaling in quantics tensor-train compression of turbulent flows}

\author{Ruifeng Cao}
\email[Contact author: ]{ruifeng.cao@manchester.ac.uk}
\thanks{These authors contributed equally to this work.}
\affiliation{Department of Mechanical and Aerospace Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom}

\author{Xidan Song}
\thanks{These authors contributed equally to this work.}
\email[Contact author: ]{liuqingdamafen@whu.edu.cn}
\affiliation{School of Computer Science, Wuhan University, Wuhan 430072, China}

\date{December 9, 2026}

\begin{abstract}
Quantics tensor-train compression represents multiscale fluid fields on dyadic grids as matrix product states across spatial scales. Although velocity bond dimensions saturate with Reynolds number under kinetic-energy truncation, compressed direct numerical simulation snapshots show artificial small-scale discontinuities, large viscous dissipation errors, and spurious divergence spikes unless bond dimensions grow rapidly. We resolve this tension via a finite-grid theory separating kinetic energy from viscous energy dissipation and two-dimensional palinstrophy under axis-sequential and scale-interleaved orderings. Kinetic-energy compressibility depends solely on infrared decay: periodic fields whose radial shell energy decays faster than inverse wavenumber obey an interscale area law uniform in grid depth and viscous cutoff, settling three-dimensional Kolmogorov saturation. Low-pass kinetic-energy truncations, however, discard nearly all dissipation when gradient spectra tilt toward high wavenumbers, while singular-value truncations create dyadic cell-boundary jumps amplified by inverse grid spacing. Enforcing dissipation fidelity separates compressibility by geometry. Isolated viscous shocks compress polylogarithmically, whereas discrete-divergence-free cascades with bent or random phases force bond dimensions to grow as the $9/8$ and $1/2$ powers of the Reynolds number in three-dimensional Kolmogorov and two-dimensional Kraichnan turbulence, up to logarithmic factors. On fractal sets, scale-interleaved derivative ranks interpolate algebraically by box dimension, whereas base-2 automatic Rudin--Shapiro and self-similar Cantor fields collapse to polylogarithmic or constant rank. A complete 158-theorem Lean~4 proof checks the algebraic core, and one- to three-dimensional singular-value benchmarks and $2048^2$ Navier--Stokes runs verify all regimes.
\end{abstract}

\maketitle
\emergencystretch=3em

\section{Introduction}
\label{sec:intro}

Direct numerical simulation (DNS) of three-dimensional turbulence must resolve fluid motions from the energy-containing integral scale down to the viscous Kolmogorov microscale, forcing grid-point counts to grow as the $9/4$ power of the Reynolds number. Quantized tensor trains (QTT), introduced in numerical analysis by Oseledets~\cite{Oseledets2010SIMAX,Oseledets2011SISC} and Khoromskij~\cite{Khoromskij2011}, offer a multiscale route around this resolution bottleneck. A field sampled on a uniform dyadic mesh is reshaped into a binary tensor indexed by spatial length scale and compressed as a matrix product state (MPS) whose virtual bond dimension controls correlations across scales. Because smooth structures decouple across widely separated scales, QTT encodings achieve polylogarithmic storage for bandlimited functions~\cite{Lindsey2024}, singularly perturbed boundary layers~\cite{MarcatiRakhubaUlander2022}, and elliptic operators and point singularities~\cite{BachmayrKazeev2020,KazeevKhoromskij2012,KazeevSchwab2018,MarcatiRakhubaSchwab2022}.

Under the name quantics tensor trains or MPS, this multiscale ansatz has recently been applied to homogeneous and decaying turbulence and jets~\cite{Gourianov2022NCS,Gourianov2025SciAdv,Holscher2025PRR,Horner2026,Pisoni2026PRR}, wall-bounded cavity flows~\cite{KiffnerJaksch2023,Peddinti2024}, Vlasov--Maxwell plasma turbulence~\cite{YeLoureiro2024}, and two-dimensional Rayleigh--B\'enard convection~\cite{vanHulst2026}. Several of these studies~\cite{Gourianov2022NCS,Holscher2025PRR,Peddinti2024,Pisoni2026PRR} report that when velocity fields are compressed to a fixed relative kinetic-energy tolerance, the maximum bond dimension saturates with both grid refinement and Reynolds number. Viscous fluid dynamics, however, depends directly on spatial velocity gradients alongside kinetic energy: vorticity, viscous energy dissipation (governed by mean-square velocity gradients in three dimensions), and viscous enstrophy dissipation (governed in two dimensions by palinstrophy, half the mean-square vorticity gradient).

Recent numerical studies expose a sharp empirical mismatch between kinetic-energy compression and small-scale dissipation physics on $1024^3$ three-dimensional DNS snapshots. Pisoni \textit{et~al.}~\cite{Pisoni2026PRR} found that scale-interleaved tensor-train compression at low bond dimension introduces artificial small-scale discontinuities and persistent flatness overshoots that survive global divergence-free projection. In a systematic audit of $1024^3$ homogeneous isotropic turbulence (Taylor-scale Reynolds number $433$) and unity-Schmidt-number passive-scalar mixing (Taylor-scale Reynolds number $180$), Esmaeili \textit{et~al.}~\cite{Esmaeili2026} quantified this gap across progressively tighter singular-value cutoffs. At a $22$-fold average velocity compression ratio ($4.5\%$ of DNS memory, relative squared-tail cutoff $10^{-4}$, maximum bond dimensions $2952$--$3385$), kinetic-energy error was $0.18\%$ while mean viscous dissipation error was $3.96\%$ ($22\times$ larger). At $264$-fold compression (cutoff $10^{-3}$, maximum bond dimension $1061$), kinetic-energy error was $1.83\%$ against $19.16\%$ dissipation error, accompanied by spurious divergence spikes of $\pm 130$ compared with $10^{-4}$ in DNS. Even at fourfold compression (cutoff $10^{-5}$, maximum bond dimension $7284$), kinetic-energy error dropped to $0.02\%$ while dissipation error remained $2.63\%$ ($\approx 132\times$ larger). For the passive scalar at $6.5$-fold compression ($15.4\%$ memory, maximum bond dimension $5979$), variance error was $0.17\%$ versus $10.47\%$ scalar dissipation error ($62\times$ larger).

Parallel analytical questions remain open across three-dimensional cascades, finite-viscosity shocks, and spatial intermittency. H\"olscher \textit{et~al.}~\cite{Holscher2025PRR} (Appendix~F) attempted to prove kinetic-energy saturation for isotropic power-law spectra by applying the arithmetic-geometric mean inequality to reduce radial decay to the axis-factorized Fourier bound of Jobst \textit{et~al.}~\cite{Jobst2024Quantum}. For three-dimensional Kolmogorov turbulence (radial slope $-5/3$), however, that reduction yields a directional exponent of $11/18$, which falls below the unit summability threshold and leaves kinetic-energy saturation open in three dimensions (and likewise at the exact $-3$ slope of two-dimensional Kraichnan turbulence). Horner \textit{et~al.}~\cite{Horner2026} bounded lossless ranks of finite one-dimensional Fourier series while noting that lossy singular-value truncation scaling remains open. For one-dimensional viscous Burgers shocks, Gourianov \textit{et~al.}~\cite{Gourianov2022NCS} (Supplementary Sec.~3) established exact bond dimension $3$ in the inviscid triangular-shock limit and sketched a global polynomial argument at finite viscosity. Complex poles at distance proportional to viscosity from the real axis, however, force any global polynomial degree to grow inversely with viscosity. Meanwhile, Besov-space tree-tensor bounds~\cite{AliNouy2023,AliNouy2024Multivariate} control worst-case function balls rather than separating energy and gradient norms at a fixed turbulent spectrum, leaving open how spatial intermittency governs dissipation-accurate bond dimensions~\cite{Pisoni2026PRR}.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_concept_schematic.pdf}
  \caption{Multiscale quantics encoding, physical mechanism of energy-dissipation separation, and scale-resonance bottlenecks. (a)~Comparison of scale-interleaved ($\mathrm{int}$; grouping bits $\sigma_{1,m}, \sigma_{2,m}$ from the same dyadic length scale $2^{-m}$) and axis-sequential ($\mathrm{seq}$; grouping all bits of coordinate $x_1$ before $x_2$) MPS encodings on a $2^L \times 2^L$ grid; virtual bond dimension $\chi_k$ mediates interscale entanglement across bipartition cut $k$. (b)~Exact 1D demonstration ($L = 8$, $N = 256$): a rank-$3$ coarse-cut kinetic-energy truncation (cut $m = 3$, red dotted cell interfaces) tracks the velocity waveform $u(x)$ closely yet introduces small cell-boundary steps $\Delta u$ that the discrete difference operator $D_h$ amplifies by inverse grid spacing $h^{-1} = 2^L$ into grid-scale gradient spikes (red curve, lower panel). (c)~Cooley--Tukey scale-resonance balance between active coarse boxes ($\sim 2^{D_F m}$, for box dimension $D_F$) and local subcell spectral rank [$\sim (k_\eta 2^{-m})^d$, for viscous cutoff $k_\eta$ in $d$ dimensions], pinning the entanglement peak at $m^*(D_F) = \lfloor \frac{d}{d + D_F}\log_2 k_\eta\rfloor$ across coherent shocks ($D_F = 0$), fractal intermittency ($0 < D_F < d$), and space-filling cascades ($D_F = d$).}
  \label{fig:concept_schematic}
\end{figure*}

In this paper, we resolve both the empirical anomalies and the analytical gaps within a unified finite-grid framework. Figure~\ref{fig:concept_schematic} summarizes the framework conceptually, Sec.~\ref{sec:framework} formulates the quantics encoding and discrete physical norms, and Table~\ref{tab:notation} collects all symbols. First, in Sec.~\ref{sec:L2_separation}, we prove that whenever the radial shell energy decays faster than inverse wavenumber, the relative kinetic-energy bond dimension obeys a universal interscale area law uniform in grid depth and viscous cutoff, and scales as a minimax-optimal inverse power of the tolerance. This settles the three-dimensional kinetic-energy saturation question of Ref.~\cite{Holscher2025PRR}. Whenever the gradient or palinstrophy spectrum tilts toward small scales, however, that low-pass kinetic-energy approximation discards asymptotically $100\%$ of viscous dissipation. Meanwhile, physical-space QTT singular-value truncation leaves small amplitude mismatches across dyadic cell boundaries that are amplified by inverse grid spacing under differentiation, directly explaining the $22\times$--$132\times$ error gaps and divergence spikes reported in Refs.~\cite{Pisoni2026PRR,Esmaeili2026}.

Second, in Sec.~\ref{sec:intermittency}, we show that enforcing dissipation fidelity separates compressibility sharply by flow geometry and cross-scale phase structure (classified across six regimes in Table~\ref{tab:regime_summary}). Isolated periodic viscous Burgers shocks compress polylogarithmically in both velocity and velocity-gradient norms despite diverging peak gradients. By contrast, strictly discrete-divergence-free space-filling cascades with bent or random phases enforce a scale-resonance barrier that grows algebraically with the viscous cutoff under both scale-interleaved and axis-sequential orderings. Up to logarithmic factors, the required bond dimension scales as the $9/8$ and $1/2$ powers of the Reynolds number for three-dimensional Kolmogorov energy dissipation and two-dimensional Kraichnan palinstrophy. Between these extremes, under scale-interleaved ordering, derivative fields on fractal dissipation sets obey an algebraic resonance law determined by the active box dimension, matched by strictly discrete-divergence-free lower bounds. Twin counterexamples ($2$-automatic Rudin--Shapiro phases and unperturbed self-similar Cantor pulses) collapse to polylogarithmic or constant rank, isolating cross-scale nonautomatic phase or offset entanglement as essential for high dissipation rank.

Third, we test every analytical scaling law against exact binary64 singular-value benchmarks across one- to three-dimensional synthetic flows (placed alongside each theorem in Secs.~\ref{sec:L2_separation} and~\ref{sec:intermittency}) and matched $1024^2$ and $2048^2$ decaying two-dimensional Navier--Stokes vortex-merger simulations in Sec.~\ref{sec:ns_dynamics}. In the evolving Navier--Stokes flow, inverse energy transfer condenses the velocity rank while filamentation drives a $7.8\times$ palinstrophy-rank surge, followed by merger-driven relaxation as palinstrophy decays and the active fractal dimension contracts. Section~\ref{sec:discussion} examines implications for tensor-network fluid solvers and quantum state preparation. Appendixes~\ref{app:bridge}--\ref{app:tables} present the complete nonasymptotic proofs, a 158-theorem zero-\texttt{sorry} Lean~4 formalization~\cite{MouraUllrich2021Lean4} of the discrete algebraic core (Appendix~\ref{app:lean}, Table~\ref{tab:lean_map}), and full tabulated numerical benchmarks (Tables~\ref{tab:kolmogorov_sweep}, \ref{tab:leray_multidim}, and~\ref{tab:ns_vortex_merger}).

\section{Quantics tensor-train encoding of turbulent fields}
\label{sec:framework}

To analyze finite-grid DNS snapshots without invoking unverified continuum limits, we formulate quantics encodings, discrete energy and dissipation norms, and exact discrete incompressibility directly on a periodic dyadic grid. Table~\ref{tab:notation} collects all recurring symbols and physical quantities for quick reference.

\subsection{Multiscale binary encoding and interscale entanglement}
\label{sec:encoding}

Consider first a one-dimensional periodic domain of unit length, $\mathbb{T} = [0, 1)$, discretized at grid depth $L \ge 2$ into $N = 2^L$ uniformly spaced grid points $x_j = j h$ with mesh spacing $h = 2^{-L}$ and integer index $j \in \{0, \dots, N - 1\}$. Expanding the index in binary from the coarsest scale ($\ell = 1$) to the finest scale ($\ell = L$) gives
\begin{equation}
  \label{eq:binary_1d}
  j = \sum_{\ell=1}^L \sigma_\ell\, 2^{L - \ell}, \qquad \sigma_\ell \in \{0, 1\},
\end{equation}
where each bit $\sigma_\ell$ selects the left or right subinterval at dyadic length scale $2^{-\ell}$. Identifying $j$ with its bit string $(\sigma_1, \dots, \sigma_L)$ reshapes any grid vector $u \in \mathbb{C}^{2^L}$ into an order-$L$ binary tensor $\mathcal{T}(u)_{\sigma_1, \dots, \sigma_L} = u(x_j)$.

Smooth Fourier modes compress exponentially in this multiscale basis because the binary expansion in Eq.~\eqref{eq:binary_1d} factors every complex plane wave across scales:
\begin{equation}
  \label{eq:plane_wave_rank1}
  e^{2\pi i \kappa x_j} = \prod_{\ell=1}^L e^{2\pi i \kappa \sigma_\ell 2^{-\ell}},
\end{equation}
where $\kappa \in \mathbb{Z}$ is the integer wavenumber. Because each binary scale contributes an independent scalar factor, every complex plane wave is a product state of exact bond dimension $1$, and every real cosine or sine mode has exact real bond dimension at most $2$, uniformly in both wavenumber and grid depth~\cite{Khoromskij2011}.

In $d \ge 1$ spatial dimensions, the periodic unit torus $\mathbb{T}^d = [0, 1)^d$ is discretized onto the lattice $\mathcal{G}_{L,d} := (\mathbb{Z}/N\mathbb{Z})^d$, with grid coordinates $\boldsymbol{x}_{\boldsymbol{j}} = h \boldsymbol{j}$ indexed by $\boldsymbol{j} = (j_1, \dots, j_d) \in \{0, \dots, N - 1\}^d$. Expanding each coordinate index $j_p$ ($p \in \{1, \dots, d\}$) into binary digits $\sigma_{p,\ell} \in \{0, 1\}$ reshapes any scalar field $u : \mathcal{G}_{L,d} \to \mathbb{C}$ [with $u(\boldsymbol{j}) \equiv u(\boldsymbol{x}_{\boldsymbol{j}})$] into an order-$(dL)$ binary tensor $\mathcal{T}_{\mathrm{ord}}(u) \in \mathbb{C}^{2 \times \cdots \times 2}$ ($\mathrm{ord} \in \{\mathrm{seq}, \mathrm{int}\}$). Two tensor-index orderings are standard in fluid simulations [Fig.~\ref{fig:concept_schematic}(a)]:
\begin{align}
  \boldsymbol{\sigma}_{\mathrm{seq}} &:= (\sigma_{1,1}, \dots, \sigma_{1,L},\; \dots,\; \sigma_{d,1}, \dots, \sigma_{d,L}), \label{eq:ord_seq} \\
  \boldsymbol{\sigma}_{\mathrm{int}} &:= (\sigma_{1,1}, \dots, \sigma_{d,1},\; \dots,\; \sigma_{1,L}, \dots, \sigma_{d,L}). \label{eq:ord_int}
\end{align}
Here, sequential (axis-stacked) ordering ($\mathrm{ord} = \mathrm{seq}$) places all $L$ bits of axis $1$ before those of axis $2$ and subsequent axes, whereas scale-interleaved ordering ($\mathrm{ord} = \mathrm{int}$) groups the $d$ spatial bits belonging to the same dyadic length scale $2^{-\ell}$ together from coarsest to finest.

Splitting the order-$(dL)$ tensor chain after site $k \in \{1, \dots, dL - 1\}$ reshapes $\mathcal{T}_{\mathrm{ord}}(u)$ into a $2^k \times 2^{dL - k}$ unfolding matrix $M_k^{\mathrm{ord}}(u)$ whose Frobenius norm conserves the discrete Euclidean norm of the field:
\begin{equation}
  \label{eq:unfolding_frob}
  \bigl\|M_k^{\mathrm{ord}}(u)\bigr\|_F = \|u\|_{\ell_2} := \biggl[\sum_{\boldsymbol{j}\in\mathcal{G}_{L,d}} |u(\boldsymbol{j})|^2\biggr]^{1/2},
\end{equation}
where for any matrix $A$, we denote its singular values in nonincreasing order by $\sigma_1(A) \ge \sigma_2(A) \ge \cdots$ and its Frobenius norm by $\|A\|_F := [\sum_j \sigma_j(A)^2]^{1/2}$. The singular values of $M_k^{\mathrm{ord}}(u)$ form the Schmidt spectrum across bipartition $k$. In one dimension, both orderings coincide and we write $\mathcal{G}_L := \mathcal{G}_{L,1}$ and $M_k(u)$. By Theorem~2.1 of Oseledets~\cite{Oseledets2011SISC}, the smallest maximum bond dimension of an exact real QTT representation of a real scalar field $v : \mathcal{G}_{L,d} \to \mathbb{R}$ (or complex QTT for $v : \mathcal{G}_{L,d} \to \mathbb{C}$) equals the worst-cut unfolding rank:
\begin{equation}
  \label{eq:exact_qtt_rank}
  \rank_{\mathrm{QTT}}^{\mathrm{ord}}(v) := \max_{1 \le k \le dL - 1} \rank\bigl(M_k^{\mathrm{ord}}(v)\bigr).
\end{equation}
We write $\chi_k$ for the virtual bond dimension across bipartition cut $k$ [so $\chi_k = \rank(M_k^{\mathrm{ord}}(v))$ for a minimal exact representation]. Geometrically, at scale cut $k = dm$ under scale-interleaved ordering, the $2^{dm}$ rows of the unfolding matrix index the coarse dyadic boxes of side $2^{-m}$ in $[0, 1)^d$, while its columns record the fine subgrid profile inside each box. Its rank therefore counts the linearly independent local flow patterns across spatial scale $2^{-m}$. Under sequential ordering, cut $k = jL$ separates spatial coordinates $(x_1, \dots, x_j)$ from $(x_{j+1}, \dots, x_d)$.

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Summary of notation, physical quantities, and asymptotic conventions used throughout this paper. Primary symbols retain consistent meanings across the main text and Appendixes~\ref{app:bridge}--\ref{app:tables}; local indices are disambiguated by context or boldface.}
\label{tab:notation}
\begin{ruledtabular}
\begin{tabular}{p{2.7cm}p{11.1cm}p{2.9cm}}
Symbol & Definition / physical meaning & First appearance \\
\colrule
\multicolumn{3}{l}{\textit{I. Grid and quantics encoding}} \\
$d,\ L,\ N,\ h$ & \raggedright Spatial dimension ($d \ge 1$; $d \in \{1, 2, 3\}$ in benchmarks); bits per axis ($L \ge 2$); grid points per axis $N = 2^L$; mesh spacing $h = 2^{-L}$ & Sec.~\ref{sec:encoding} \tabularnewline
$\sigma_{p,\ell} \in \{0, 1\}$ & \raggedright Binary quantics bit along spatial axis $p \in \{1, \dots, d\}$ at dyadic scale $\ell \in \{1, \dots, L\}$ & Sec.~\ref{sec:encoding} \tabularnewline
$\mathrm{int},\ \mathrm{seq}$ & \raggedright Scale-interleaved and axis-sequential (stacked) QTT index orderings & Sec.~\ref{sec:encoding} \tabularnewline
$k,\ m,\ \chi_k,\ M_k^{\mathrm{ord}}(u)$ & \raggedright Bipartition cut $k \in \{1, \dots, dL - 1\}$; coarse scale level $m = \lfloor k/d \rfloor$; cut bond dimension $\chi_k$; $2^k \times 2^{dL-k}$ unfolding & Sec.~\ref{sec:encoding} \tabularnewline
$\mathcal{M}_k^{\mathrm{ord}}(\boldsymbol{w})$ & \raggedright Stacked unfolding matrix combining component unfoldings $\{M_k^{\mathrm{ord}}(w_c)\}$ & Sec.~\ref{sec:norms} \tabularnewline
\colrule
\multicolumn{3}{l}{\textit{II. Physical norms, matrix ranks, and bond dimensions}} \\
$\|\boldsymbol{u}\|_{L^2_h},\ |\boldsymbol{u}|_{\dot{H}^s_h}$ & \raggedright Discrete kinetic-energy norm ($L^2_h$) and $s$th-order Sobolev seminorm ($s = 1$: dissipation/enstrophy; $s = 2$: palinstrophy) & Sec.~\ref{sec:norms} \tabularnewline
$D_{h,p},\ \lambda_{h,p}(\boldsymbol{\kappa})$ & \raggedright Axis-$p$ periodic forward difference operator and its Fourier symbol $(e^{2\pi i \kappa_p/N} - 1)/h$ & Sec.~\ref{sec:norms} \tabularnewline
$\nabla_h \cdot \boldsymbol{u} = 0$ & \raggedright Exact discrete incompressibility (Leray divergence-free condition for $d \ge 2$) & Sec.~\ref{sec:norms} \tabularnewline
$\varepsilon,\ r_\varepsilon(A)$ & \raggedright Relative error tolerance $\varepsilon \in (0, 1)$; matrix $\varepsilon$-rank $\min\{r : \sum_{j > r}\sigma_j(A)^2 \le \varepsilon^2\|A\|_F^2\}$ & Sec.~\ref{sec:norms} \tabularnewline
$\chi_{L^2}^{\mathrm{ord}},\ \chi_{\dot{H}^s}^{\mathrm{ord}}$ & \raggedright Minimal maximal QTT bond dimension achieving relative $L^2_h$ or $\dot{H}^s_h$ error $\le \varepsilon$ & Sec.~\ref{sec:norms} \tabularnewline
$r_\varepsilon^{\mathrm{ord}}(\boldsymbol{w}),\ \|A\|_{S_4}$ & \raggedright Exact worst-cut unfolding rank $\max_k r_\varepsilon(\mathcal{M}_k^{\mathrm{ord}}(\boldsymbol{w}))$; Schatten-$4$ norm $[\sum_j \sigma_j(A)^4]^{1/4}$ & Sec.~\ref{sec:norms} \tabularnewline
\colrule
\multicolumn{3}{l}{\textit{III. Turbulence spectra, viscous scales, and flow diagnostics}} \\
$\boldsymbol{\kappa},\ \tilde{g},\ E(\kappa),\ \alpha$ & \raggedright Discrete wavevector $\boldsymbol{\kappa} \in \mathbb{Z}^d$; unitary discrete Fourier transform (DFT) $\tilde{g} = \mathcal{F}_{N,d} g$; radial shell energy $E(\kappa) \propto \kappa^{-\alpha}$ & \raggedright Secs.~\ref{sec:norms}, \ref{sec:L2_area_law}, Appendix~\ref{app:bridge} \tabularnewline
$\nu,\ \mathrm{Re},\ k_\eta,\ \epsilon_{\mathrm{diss}}$ & \raggedright Kinematic viscosity; Reynolds number; viscous cutoff wavenumber; mean dissipation $\epsilon_{\mathrm{diss}} = \nu|\boldsymbol{u}|_{\dot{H}^1_h}^2$ & Sec.~\ref{sec:norms} \tabularnewline
$D_F,\ m^*,\ N_{\mathrm{sh}}$ & \raggedright Active dissipation fractal box dimension $D_F \in [0, d]$; resonance scale $m^* \approx \frac{d}{d+D_F}\log_2 k_\eta$ (exact rounding by regime); shock count & Sec.~\ref{sec:intermittency} \tabularnewline
$u_\nu^{\mathrm{Fay}},\ \Phi_{\mathrm{bent}}$ & \raggedright Periodic Fay viscous Burgers shock profile; binary $\{0, 1\}$ Walsh-bent phase exponent & Secs.~\ref{sec:shocks}, \ref{sec:cascades} \tabularnewline
$\phi_{\mathrm{CH}},\ \psi,\ \omega$ & \raggedright 1D Cole--Hopf heat potential $\phi_{\mathrm{CH}}$; streamfunction $\psi$ ($d \ge 2$); 2D vorticity $\omega$ & Secs.~\ref{sec:shocks}, \ref{sec:fractal}, \ref{sec:ns_dynamics} \tabularnewline
$E(t),\ Z(t),\ P(t)$ & \raggedright 2D Navier--Stokes kinetic energy, enstrophy $\frac{1}{2}\|\omega\|_{L^2}^2$, and palinstrophy $\frac{1}{2}\|\nabla\omega\|_{L^2}^2$ & Sec.~\ref{sec:ns_dynamics} \tabularnewline
$V_d,\ \varrho_{\mathrm{J}}$ & \raggedright Volume $\pi^{d/2}/\Gamma(d/2 + 1)$ of the Euclidean unit ball in $\mathbb{R}^d$; Jacobi nome $e^{-2\pi^2\nu}$ & Sec.~\ref{sec:L2_area_law}, Appendix~\ref{app:L2_and_shocks} \tabularnewline
\colrule
\multicolumn{3}{l}{\textit{IV. Asymptotic notation}} \\
$O_X,\ \Omega_X,\ \Theta_X,\ \lesssim_X$ & \raggedright Bounds with $X$-dependent implied constants ($\lesssim_X \equiv O_X$, $\Theta_X \equiv \asymp_X$; unsubscripted $\log \equiv \ln$; proofs in Appendixes~\ref{app:bridge}--\ref{app:intermittency}) & Sec.~\ref{sec:norms} \tabularnewline
$\widetilde{O}_\varepsilon,\ \widetilde{\Theta}_\varepsilon$ & \raggedright Bounds suppressing polylogarithmic factors $\log^{n}(2 + g/\varepsilon)$ at fixed $(d, s, \alpha, \varepsilon)$ & Sec.~\ref{sec:norms} \tabularnewline
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

\subsection{Kinetic-energy versus dissipation norms and exact incompressibility}
\label{sec:norms}

Consider a real vector field $\boldsymbol{u} = (u_1, \dots, u_{d_c}) : \mathcal{G}_{L,d} \to \mathbb{R}^{d_c}$, with $d_c = 1$ for a scalar field and $d_c = d$ for a velocity field. We measure grid-normalized kinetic energy using the discrete $L^2_h$ norm and spatial variation along axis $p \in \{1, \dots, d\}$ using the periodic forward difference operator:
\begin{align}
  \|\boldsymbol{u}\|_{L^2_h}^2 &:= h^d \sum_{c=1}^{d_c} \sum_{\boldsymbol{j} \in \mathcal{G}_{L,d}} |u_c(\boldsymbol{j})|^2, \label{eq:L2_norm_def} \\
  (D_{h,p} v)(\boldsymbol{j}) &:= \frac{v(\boldsymbol{j} + \boldsymbol{e}_p \bmod N) - v(\boldsymbol{j})}{h}, \label{eq:L2_and_Dh}
\end{align}
where $u_c(\boldsymbol{j})$ is the $c$th field component at grid node $\boldsymbol{j}$, $v$ is any scalar grid function, and $\boldsymbol{e}_p$ is the $p$th standard basis vector of $\mathbb{Z}^d$. The grid-volume weight $h^d$ ensures that $\frac{1}{2}\|\boldsymbol{u}\|_{L^2_h}^2$ equals the discrete turbulent kinetic energy on the unit torus.

To quantify viscous dissipation and exact discrete incompressibility, we define the discrete homogeneous Sobolev seminorm $|\boldsymbol{u}|_{\dot{H}^s_h}$ of derivative order $s \in \{1, 2\}$ and, for velocity fields ($d_c = d \ge 2$), the discrete divergence $\nabla_h \cdot \boldsymbol{u}$:
\begin{align}
  |\boldsymbol{u}|_{\dot{H}^s_h}^2 &:= \sum_{c=1}^{d_c} \sum_{p=1}^d \|D_{h,p}^s u_c\|_{L^2_h}^2, \label{eq:Hs_seminorm_def} \\
  (\nabla_h \cdot \boldsymbol{u})(\boldsymbol{j}) &:= \sum_{p=1}^d (D_{h,p} u_p)(\boldsymbol{j}), \label{eq:Hs_and_div}
\end{align}
where $D_{h,p}^s$ denotes $s$-fold application of the forward difference operator along axis $p$. In three dimensions, multiplying the first-order seminorm by kinematic viscosity $\nu > 0$ gives the discrete viscous energy dissipation rate,
\begin{equation}
  \label{eq:eps_diss_def}
  \epsilon_{\mathrm{diss}} := \nu\, |\boldsymbol{u}|_{\dot{H}^1_h}^2.
\end{equation}
In two dimensions, the first-order seminorm controls enstrophy (mean-square vorticity), whereas the second-order seminorm $|\boldsymbol{u}|_{\dot{H}^2_h}^2$ is equivalent on resolved modes to palinstrophy (mean-square vorticity gradient), which governs viscous enstrophy dissipation. In one dimension ($d = d_c = 1$), we shorten the notation to $D_h := D_{h,1}$ and $|u|_{H^1_h} := |u|_{\dot{H}^1_h} = \|D_h u\|_{L^2_h}$.

Acting on a periodic plane wave $e^{2\pi i \boldsymbol{\kappa}\cdot\boldsymbol{x}}$ with integer wavevector $\boldsymbol{\kappa} = (\kappa_1, \dots, \kappa_d) \in \mathbb{Z}^d$, the forward difference operator $D_{h,p}$ multiplies by the Fourier symbol
\begin{subequations}
\label{eq:diff_multiplier}
\begin{align}
  \lambda_{h,p}(\boldsymbol{\kappa}) &:= \frac{e^{2\pi i \kappa_p / N} - 1}{h}, \\
  \bigl|\lambda_{h,p}(\boldsymbol{\kappa})\bigr| &= \frac{2}{h}\Bigl|\sin\frac{\pi\kappa_p}{N}\Bigr|.
\end{align}
\end{subequations}
Collecting these directional symbols into the vector $\boldsymbol{\lambda}_h(\boldsymbol{\kappa}) := \allowbreak (\lambda_{h,1}(\boldsymbol{\kappa}), \allowbreak \dots, \allowbreak \lambda_{h,d}(\boldsymbol{\kappa}))$ yields a vector symbol satisfying conjugate symmetry, $\lambda_{h,p}(-\boldsymbol{\kappa}) = \allowbreak \overline{\lambda_{h,p}(\boldsymbol{\kappa})}$.

Next, we introduce the matrix-rank metrics used to certify both upper and lower bounds. For any nonzero matrix $A \in \mathbb{C}^{P \times Q}$ and relative error tolerance $\varepsilon \in (0, 1)$, the relative Frobenius $\varepsilon$-rank and Schatten-$4$ norm are
\begin{subequations}
\label{eq:matrix_eps_rank}
\begin{align}
  r_\varepsilon(A) &:= \min\Bigl\{ r \in \mathbb{N}_0 : \sum_{j > r} \sigma_j(A)^2 \le \varepsilon^2 \|A\|_F^2 \Bigr\}, \\
  \|A\|_{S_4} &:= \biggl[\sum_j \sigma_j(A)^4\biggr]^{1/4}.
\end{align}
\end{subequations}
Here $\mathbb{N}_0 := \{0, 1, 2, \dots\}$, and $r_\varepsilon(A)$ is the smallest rank whose truncated singular-value decomposition (SVD) retains at least a fraction $1 - \varepsilon^2$ of $\|A\|_F^2$. Applying Cauchy--Schwarz to the retained singular values yields an analytical lower bound on approximate rank~\cite{Alon2009,Lokam2009}:
\begin{equation}
  \label{eq:s4_rank_lb}
  r_\varepsilon(A) \;\ge\; (1 - \varepsilon^2)^2\, \frac{\|A\|_F^4}{\|A\|_{S_4}^4}.
\end{equation}
Whenever the singular values of $A$ form a flat plateau, the fourth-moment ratio $\|A\|_F^4 / \|A\|_{S_4}^4$ is large and directly certifies a high approximate rank without computing a full SVD. We also write $\|A\|_{2\to 2} := \sigma_1(A)$ for the spectral operator norm, $\|A\|_{\max} := \max_{i,j}|A_{i,j}|$ for the entrywise maximum norm, and $\tau_r(A) := [\sum_{j > r} \sigma_j(A)^2]^{1/2}/\|A\|_F$ for the relative Frobenius tail residual after rank-$r$ truncation.

We measure the compressibility of any real field $\boldsymbol{u}$ (with positive kinetic energy and dissipation seminorm) by the smallest maximum QTT bond dimension needed to approximate all components within relative tolerance $\varepsilon$ under ordering $\mathrm{ord} \in \{\mathrm{seq}, \mathrm{int}\}$:
\begin{align}
  \chi_{L^2}^{\mathrm{ord}}(\boldsymbol{u}; \varepsilon)
  &:= \min\bigl\{ \max_c \rank_{\mathrm{QTT}}^{\mathrm{ord}}(v_c) : \nonumber \\
  &\qquad\qquad \|\boldsymbol{v} - \boldsymbol{u}\|_{L^2_h} \le \varepsilon \|\boldsymbol{u}\|_{L^2_h} \bigr\}, \label{eq:chi_L2_def} \\
  \chi_{\dot{H}^s}^{\mathrm{ord}}(\boldsymbol{u}; \varepsilon)
  &:= \min\bigl\{ \max_c \rank_{\mathrm{QTT}}^{\mathrm{ord}}(v_c) : \nonumber \\
  &\qquad\qquad |\boldsymbol{v} - \boldsymbol{u}|_{\dot{H}^s_h} \le \varepsilon |\boldsymbol{u}|_{\dot{H}^s_h} \bigr\}, \label{eq:chi_Hs_def}
\end{align}
where the minimum runs over all real fields $\boldsymbol{v} = (v_1, \dots, v_{d_c})$ on $\mathcal{G}_{L,d}$ and $\rank_{\mathrm{QTT}}^{\mathrm{ord}}(v_c)$ is the exact bond dimension in Eq.~\eqref{eq:exact_qtt_rank}. In one dimension we omit the ordering superscript and write $\chi_{L^2}(u; \varepsilon) := \chi_{L^2}^{\mathrm{seq}}(u; \varepsilon) = \chi_{L^2}^{\mathrm{int}}(u; \varepsilon)$ and $\chi_{H^1}(u; \varepsilon) := \chi_{\dot{H}^1}^{\mathrm{seq}}(u; \varepsilon) = \chi_{\dot{H}^1}^{\mathrm{int}}(u; \varepsilon)$, where $\chi_{H^1}$ always measures the homogeneous gradient seminorm $|u|_{H^1_h}$.

Throughout, subscripted $O_X$, $\Omega_X$, $\Theta_X$, $\lesssim_X$, and $\asymp_X$ denote bounds with $X$-dependent constants ($\lesssim_X \equiv O_X$, $\Theta_X \equiv \asymp_X$), and unsubscripted $\log \equiv \ln$. When suppressing logarithmic factors at fixed $(d, s, \alpha, \varepsilon)$ (with spectral slope $\alpha$ introduced in Sec.~\ref{sec:L2_area_law}), we write $f = \widetilde{O}_\varepsilon(g)$ if $f \le C g \log^n(2 + g/\varepsilon)$, and $f = \widetilde{\Theta}_\varepsilon(g)$ if
\begin{equation}
  \label{eq:tilde_theta_def}
  c\, g \;\le\; f \;\le\; C\, g \log^n\!\Bigl(2 + \frac{g}{\varepsilon}\Bigr),
\end{equation}
for positive quantities $f$ and $g$ and constants $c, C > 0$ and $n \ge 0$ independent of the viscous cutoff $k_\eta$, Reynolds number $\mathrm{Re}$, and grid depth $L$.

For any scalar field $u$, the Eckart--Young--Mirsky theorem and tensor-train SVD (TT-SVD; Theorem~2.2 of Ref.~\cite{Oseledets2011SISC}) bracket the variational $L^2_h$ bond dimension between exact single-cut matrix ranks across all $dL - 1$ bipartitions:
\begin{align}
  &\max_{1 \le k \le dL - 1} r_\varepsilon\bigl(M_k^{\mathrm{ord}}(u)\bigr) \le \chi_{L^2}^{\mathrm{ord}}(u; \varepsilon) \nonumber \\
  &\qquad \le \max_{1 \le k \le dL - 1} r_{\varepsilon/\sqrt{dL - 1}}\bigl(M_k^{\mathrm{ord}}(u)\bigr). \label{eq:tt_svd_sandwich}
\end{align}
In words, the true variational QTT bond dimension cannot fall below the worst single-cut matrix $\varepsilon$-rank and never exceeds the worst cut evaluated at the slightly tighter tolerance $\varepsilon/\sqrt{dL - 1}$.

To audit multicomponent fields $\boldsymbol{w} = (w_1, \dots, w_{n_c})$, we form a single stacked unfolding matrix $\mathcal{M}_k^{\mathrm{ord}}(\boldsymbol{w})$ by stacking the component unfoldings $M_k^{\mathrm{ord}}(w_c)$ along their shorter dimension (vertically when $2^k \le 2^{dL - k}$ and horizontally otherwise), and define the worst-cut unfolding rank
\begin{equation}
  \label{eq:worst_cut_rank}
  r_\varepsilon^{\mathrm{ord}}(\boldsymbol{w}) := \max_{1 \le k \le dL - 1} r_\varepsilon\bigl(\mathcal{M}_k^{\mathrm{ord}}(\boldsymbol{w})\bigr).
\end{equation}
Applying this construction to the $d_c d$-component derivative tuple $D_h^s \boldsymbol{u} := (D_{h,p}^s u_c)_{c=1,\dots,d_c;\, p=1,\dots,d}$ yields the stacked derivative unfolding $\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})$, whose squared Frobenius norm equals $h^{-d}|\boldsymbol{u}|_{\dot{H}^s_h}^2$.

Two finite-grid algebraic bridges connect $\chi_{\dot{H}^s}^{\mathrm{ord}}$ directly to physical-space and frequency-space singular spectra without taking a continuum limit (stated with explicit constants and proved in Appendix~\ref{app:bridge}, Lemmas~\ref{lem:sobolev_reduction} and~\ref{lem:ct_duality}). First, each periodic finite-difference operator $D_{h,p}^s$ is a low-rank matrix product operator whose binary carry across any cut multiplies unfolding rank by at most $1 + \lceil s/2 \rceil$, which equals $2$ for both $s = 1$ and $s = 2$~\cite{KazeevKhoromskij2012}. Compressing a velocity field in $\dot{H}^s_h$ therefore reduces, up to a constant factor $2 d_c d$, to compressing the stacked derivative unfolding in $L^2_h$, and in one dimension matches the gradient $L^2_h$ bond dimension to within $-1$ and $+2$ [Eq.~\eqref{eq:1d_sobolev_sandwich}].

Second, under scale-interleaved ordering, the unitary $d$-dimensional discrete Fourier transform (DFT) links physical cut $k = dm$ to complementary frequency scale $L - m$ via a Cooley--Tukey twiddle factor coupling subbox spatial offsets to coarse frequency residues. Approximating this twiddle factor by a centered multivariate Taylor expansion of rank $n_{\mathrm{tw}}^d$ leaves a uniform one-dimensional entrywise remainder
\begin{equation}
  \label{eq:twiddle_scalar_err}
  \delta_{n_{\mathrm{tw}}} := \frac{(\pi/2)^{n_{\mathrm{tw}}}}{n_{\mathrm{tw}}!},
\end{equation}
where $n_{\mathrm{tw}} \ge 1$ is the number of Taylor terms retained per axis. Because $\delta_{n_{\mathrm{tw}}}$ decays factorially ($\delta_6 < 0.0209$ and $\delta_8 < 9.20 \times 10^{-4}$ uniformly in $L$), this identity replaces the asymptotic Riemann-sum argument in Sec.~II and Appendix~J of Ref.~\cite{ChenStoudenmireWhite2023} (cf.~Ref.~\cite{DolgovKhoromskijSavostyanov2012}) with an exact finite-grid matrix inequality.

\section{Energy-dissipation separation and the inviscid barrier}
\label{sec:L2_separation}

We begin with the first half of the dichotomy: why kinetic-energy compression obeys a grid- and Reynolds-number-independent interscale area law for every turbulent spectrum decaying faster than inverse wavenumber, yet fails to preserve viscous energy dissipation or palinstrophy.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_1d_separation.pdf}
  \caption{One-dimensional Kolmogorov norm separation, dyadic-jump gradient amplification, and scale-resonance localization [$L = 16$, $N = 65\,536$, $\alpha = 5/3$, $k_\eta = \operatorname{round}(\mathrm{Re}^{3/4})$, $\varepsilon = 0.05$ unless noted]. (a)~Maximum unfolding ranks across $\mathrm{Re} \in [10^2, 10^5]$: velocity $L^2_h$ ranks saturate at $9$--$12$ ($\varepsilon = 0.10$), coherent and $2$-automatic Rudin--Shapiro $\dot{H}^1_h$ ranks remain $O(1)$--$O(\operatorname{polylog} \mathrm{Re})$, whereas bent- and random-phase $\dot{H}^1_h$ ranks grow along $\mathrm{Re}^{3/8}$ tracked by the certified Schatten-$4$ QTT lower bound (LB). (b)~Sequential $L^2_h$ quantics TT-SVD (QTT-SVD) at $\varepsilon = 0.05$ achieves $1.4\%$--$3.2\%$ bent-phase velocity error yet induces $143\%$--$822\%$ relative $\dot{H}^1_h$ error ($110\%$--$835\%$ across all four phases) via cell-boundary jumps amplified by $h^{-1}$. (c)~Spatial cut profile $r_{0.05}(M_k)$ at $\mathrm{Re} = 10^5$ ($k_\eta = 5623$), peaking sharply near the Cooley--Tukey resonance scale $\frac{1}{2}\log_2 k_\eta \approx 6.23$ ($m^* = 6$).}
  \label{fig:norm_sep}
\end{figure*}

\subsection{Infrared concentration and universal kinetic-energy area law}
\label{sec:L2_area_law}

Consider any nonzero real-valued, zero-mean trigonometric polynomial on the periodic lattice $\mathcal{G}_{L,d}$,
\begin{equation}
  \label{eq:trig_poly}
  \boldsymbol{u}(\boldsymbol{x}) = \sum_{0 < \|\boldsymbol{\kappa}\|_\infty < 2^{L-1}} \hat{\boldsymbol{u}}_{\boldsymbol{\kappa}}\, e^{2\pi i \boldsymbol{\kappa}\cdot\boldsymbol{x}},
\end{equation}
where $\hat{\boldsymbol{u}}_{\boldsymbol{\kappa}} \in \mathbb{C}^{d_c}$ is the Fourier coefficient at wavevector $\boldsymbol{\kappa} \in \mathbb{Z}^d$, $\|\boldsymbol{\kappa}\|_\infty := \max_p |\kappa_p|$, and the Nyquist boundary modes $\|\boldsymbol{\kappa}\|_\infty = 2^{L-1}$ vanish. Grouping Fourier energy into unit-width integer radial shells $\kappa \in \mathbb{N} := \{1, 2, \dots\}$ gives the shell spectrum
\begin{equation}
  \label{eq:shell_energy}
  E(\kappa) := \sum_{\kappa \le |\boldsymbol{\kappa}'|_2 < \kappa + 1} |\hat{\boldsymbol{u}}_{\boldsymbol{\kappa}'}|_2^2,
\end{equation}
where $|\cdot|_2$ denotes the Euclidean norm on $\mathbb{R}^d$ or $\mathbb{C}^{d_c}$. Suppose the shell energy obeys a power-law envelope
\begin{equation}
  \label{eq:power_law_env}
  E(\kappa) \le c_0\, \kappa^{-\alpha} \|\boldsymbol{u}\|_{L^2_h}^2,
  \qquad \kappa \ge 1,
\end{equation}
with decay exponent $\alpha > 1$ and prefactor $c_0 \ge 1$. Because the tail sum $\sum_{\kappa \ge K} \kappa^{-\alpha}$ converges uniformly in the viscous cutoff $k_\eta$, almost all kinetic energy lies inside a fixed infrared ball of radius
\begin{equation}
  \label{eq:K_eps_def}
  K_\varepsilon := \biggl\lceil \biggl[\frac{\alpha c_0}{(\alpha - 1)\varepsilon^2}\biggr]^{\frac{1}{\alpha - 1}} \biggr\rceil.
\end{equation}
Notice that $K_\varepsilon$ depends only on the tolerance $\varepsilon$ and the spectral parameters $(\alpha, c_0)$, with no dependence on Reynolds number or grid depth. We denote by $\boldsymbol{u}_{K_\varepsilon}$ the spherical low-pass truncation retaining only Fourier modes inside $0 < |\boldsymbol{\kappa}|_2 < K_\varepsilon$.

\begin{theorem}
\label{thm:L2_saturation}
\textup{(Kinetic-energy area law and dissipation blindness).} Let $\boldsymbol{u} : \mathcal{G}_{L,d} \to \mathbb{R}^{d_c}$ ($L \ge 2$) be a nonzero zero-mean real trigonometric polynomial [Eq.~\eqref{eq:trig_poly}] satisfying the spectral envelope in Eq.~\eqref{eq:power_law_env} with $\alpha > 1$ and $c_0 \ge 1$, and fix $\varepsilon \in (0, 1)$. For both sequential and scale-interleaved orderings ($\mathrm{ord} \in \{\mathrm{seq}, \mathrm{int}\}$), the following hold:
\begin{enumerate}
  \item \textup{(Universal $L^2_h$ saturation)} Uniformly in grid depth $L$ and active bandwidth,
  \begin{equation}
    \label{eq:L2_sharp}
    \chi_{L^2}^{\mathrm{ord}}(\boldsymbol{u}; \varepsilon) = O_{d,d_c,\alpha,c_0}\bigl(\varepsilon^{-\frac{d}{\alpha - 1}}\bigr).
  \end{equation}
  Moreover, the spherical low-pass truncation $\boldsymbol{u}_{K_\varepsilon}$ with cutoff given by Eq.~\eqref{eq:K_eps_def} provides an elementary witness whose exact QTT bond dimension satisfies
  \begin{align}
    \label{eq:L2_spherical_witness}
    \max_c \rank_{\mathrm{QTT}}^{\mathrm{ord}}(u_{K_\varepsilon, c}) &\;\le\; V_d\Bigl(K_\varepsilon + \frac{\sqrt{d}}{2}\Bigr)^d \nonumber \\
    &\;=\; O_{d,\alpha,c_0}\bigl(\varepsilon^{-\frac{2d}{\alpha - 1}}\bigr),
  \end{align}
  where $V_d := \pi^{d/2}/\Gamma(d/2 + 1)$ is the volume of the Euclidean unit ball in $\mathbb{R}^d$. Whenever $d_c = d \ge 2$ and $\nabla_h \cdot \boldsymbol{u} = 0$, this witness preserves exact discrete incompressibility ($\nabla_h \cdot \boldsymbol{u}_{K_\varepsilon} = 0$).
  \item \textup{(Dissipation blindness)} Fix $s \in \{1, 2\}$ and suppose the shell spectrum obeys a matching two-sided power law across active wavenumbers $1 \le \kappa \le k_\eta < 2^{L-2}$,
  \begin{equation}
    \label{eq:two_sided_shell}
    c_1\, \kappa^{-\alpha}\|\boldsymbol{u}\|_{L^2_h}^2 \;\le\; E(\kappa) \;\le\; c_0\, \kappa^{-\alpha}\|\boldsymbol{u}\|_{L^2_h}^2,
  \end{equation}
  with $E(\kappa) = 0$ for $\kappa > k_\eta$ and constant $c_1 > 0$. Then the low-pass witness $\boldsymbol{u}_{K_\varepsilon}$ misses a relative $\dot{H}^s_h$ dissipation fraction
  \begin{align}
    \label{eq:dissipation_blindness}
    &\frac{|\boldsymbol{u} - \boldsymbol{u}_{K_\varepsilon}|_{\dot{H}^s_h}^2}{|\boldsymbol{u}|_{\dot{H}^s_h}^2} \nonumber \\
    &\quad\ge
    \begin{cases}
      1 - C\,(K_\varepsilon/k_\eta)^{2s + 1 - \alpha}, & 1 < \alpha < 2s + 1, \\
      1 - C\,\dfrac{\log(2 K_\varepsilon)}{\log(2 k_\eta)}, & \alpha = 2s + 1,
    \end{cases}
  \end{align}
  where $C > 0$ is a constant depending only on $(d, s, \alpha, c_0, c_1)$. At fixed tolerance $\varepsilon$, this relative dissipation loss approaches $100\%$ as $k_\eta \to \infty$.
\end{enumerate}
\end{theorem}

\paragraph*{Physical interpretation.} Theorem~\ref{thm:L2_saturation}(1) establishes an interscale area law for turbulent kinetic energy: its QTT bond dimension saturates with both grid refinement and Reynolds number in every spatial dimension. In three-dimensional Kolmogorov turbulence ($\alpha = 5/3$), spherical low-pass truncation bypasses the anisotropic arithmetic-geometric mean reduction in Appendix~F of Ref.~\cite{Holscher2025PRR} (where the directional exponent $11/18 < 1$ failed the summability criterion of Ref.~\cite{Jobst2024Quantum}) to give an exact discrete-divergence-free witness of bond dimension $O(\varepsilon^{-9})$. Multiscale Taylor prolongation sharpens the full kinetic-energy bond dimension to the minimax-optimal log-free scaling $O(\varepsilon^{-9/2})$ and yields $O(\varepsilon^{-1})$ in two-dimensional Kraichnan turbulence ($\alpha = 3$). This upgrades the single-cut one-dimensional bound in Corollary~10 of Ref.~\cite{Lindsey2024} to a simultaneous all-bond QTT representation with no grid-depth overhead.

Theorem~\ref{thm:L2_saturation}(2) exposes the physical catch: weighting the energy spectrum by $\kappa^{2s}$ tilts the dissipation spectrum $\kappa^{2s} E(\kappa) \propto \kappa^{2s - \alpha}$ toward small scales whenever $\alpha \le 2s + 1$. Consequently, the Reynolds-number-independent kinetic-energy witness retains only an $O[(K_\varepsilon/k_\eta)^{4/3}]$ fraction of three-dimensional viscous energy dissipation and an $O[(K_\varepsilon/k_\eta)^2]$ fraction of two-dimensional palinstrophy. This spectral separation directly accounts for the $22\times$--$132\times$ gap between kinetic-energy and dissipation errors observed in $1024^3$ DNS compression~\cite{Esmaeili2026}.

\paragraph*{Proof mechanism.} Because every Fourier mode is a rank-$1$ product tensor by Eq.~\eqref{eq:plane_wave_rank1}, summing all conjugate pairs inside the infrared ball of radius $K_\varepsilon$ immediately proves the divergence-free bound in Eq.~\eqref{eq:L2_spherical_witness}. Balancing coarse-cell row counts against local multivariate Taylor expansions on finer cells halves the tolerance exponent from $2d/(\alpha - 1)$ to $d/(\alpha - 1)$ without logarithmic loss (Appendix~\ref{app:L2_and_shocks}; minimax optimality is proved in Appendix~\ref{app:Hs_lower}).

\subsection{Dyadic-jump amplification and one-dimensional Kolmogorov benchmarks}
\label{sec:1d_kolm_validation}

While low-pass Fourier truncation omits small-scale dissipation passively, physical-space quantics TT-SVD (QTT-SVD) truncation is even harsher. Because sequential SVD acts independently across dyadic bipartitions, discarding subdominant Schmidt modes at a coarse cut leaves small amplitude mismatches across adjacent dyadic cell interfaces [Fig.~\ref{fig:concept_schematic}(b)]. Differentiating across those interfaces multiplies every cell-boundary jump by the inverse grid spacing, injecting grid-scale gradient and divergence spikes that \textit{post hoc} global divergence-free projection cannot remove~\cite{Pisoni2026PRR}.

Figure~\ref{fig:norm_sep} tests these predictions on an exact IEEE-754 binary64 one-dimensional Kolmogorov sweep ($L = 16$, $65\,536$ grid points, spectral slope $\alpha = 5/3$) across $13$ Reynolds numbers from $10^2$ to $10^5$. The cutoff wavenumber $k_\eta = \operatorname{round}(\mathrm{Re}^{3/4})$ spans $32$ to $5623$, maintaining a Nyquist oversampling ratio of at least $5.82$ (tabulated in Appendix~\ref{app:tables}, Table~\ref{tab:kolmogorov_sweep}). We compare four isospectral phase families whose kinetic-energy norms and spectral gradient seminorms agree to better than $5 \times 10^{-16}$: constant coherent phases, $2$-automatic Rudin--Shapiro phases (Proposition~\ref{prop:counterexamples}), Maiorana--McFarland bent phases (Sec.~\ref{sec:cascades}), and independent random phases averaged over five 64-bit permuted congruential generator (PCG64) seeds. Rather than reporting solver-dependent optimizations, we audit exact binary64 SVD unfolding ranks alongside certified SVD and Schatten-$4$ QTT lower bounds (Lemma~\ref{lem:sobolev_reduction}, Appendix~\ref{app:bridge}). Ranks span all $dL - 1$ cuts in one and two dimensions and the representative cut sets of Table~\ref{tab:leray_multidim} in three dimensions.

Three clear signatures appear in Fig.~\ref{fig:norm_sep}. First, Fig.~\ref{fig:norm_sep}(a) shows norm separation and $2$-automatic collapse: at relative tolerance $0.10$, bent-phase kinetic-energy ranks saturate at $9$--$12$ across Reynolds numbers from $10^3$ to $10^5$. At tolerance $0.05$, kinetic-energy ranks sit at $22$--$31$ across $\mathrm{Re} \in [10^4, 10^5]$, remaining $1.5\times$--$2.25\times$ below the gradient ranks. Meanwhile, bent- and random-phase gradient ranks grow steadily along $\mathrm{Re}^{3/8}$ to $66$ (certified Schatten-$4$ QTT lower bound $58$) and $85.2$, whereas coherent and Rudin--Shapiro fields remain at ranks $4$ and $8$ at $\mathrm{Re} = 10^5$.

Second, Fig.~\ref{fig:norm_sep}(b) shows dyadic-jump gradient amplification. Sequential kinetic-energy QTT-SVD at tolerance $0.05$ achieves $1.42\%$--$3.19\%$ velocity error on bent phases across $\mathrm{Re} \in [10^2, 10^5]$, yet its cell-boundary discontinuities generate relative gradient errors of $143.1\%$--$822.4\%$. Across all four phase families, velocity errors of $1.36\%$--$3.19\%$ produce gradient errors of $110.0\%$--$835.2\%$. This amplification mechanism directly explains the $\pm 130$ spurious divergence spikes reported in three-dimensional MPS compression~\cite{Esmaeili2026}.

Third, Fig.~\ref{fig:norm_sep}(c) shows scale-resonance localization: at $\mathrm{Re} = 10^5$, the gradient rank profile across dyadic cuts peaks sharply at cuts $6$--$7$, matching the theoretical resonance scale $\frac{1}{2}\log_2(5623) \approx 6.23$, and decays across finer sub-Kolmogorov cuts beyond $8$.

\section{Viscous cutoff, coherent structures, and intermittency scaling}
\label{sec:intermittency}

When dissipation accuracy is enforced, does high Reynolds number inevitably destroy QTT compressibility? Using the active dissipation box dimension $D_F \in [0, d]$, we show that compressibility depends sharply on intermittency and phase entanglement across isolated shocks ($D_F = 0$), space-filling cascades ($D_F = d$), and fractal sets ($0 < D_F < d$).

\subsection{Coherent shocks (\texorpdfstring{$D_F = 0$}{DF = 0}): Steep gradients without high entanglement}
\label{sec:shocks}

Applying the Cole--Hopf map $u = -2\nu\,\partial_x \ln \phi_{\mathrm{CH}}$ to the fundamental periodic heat-kernel potential $\phi_{\mathrm{CH}}$ at time $t = 1/2$ yields the smooth periodic Fay viscous Burgers shock~\cite{Fay1931} centered at an arbitrary position $x_0 \in \mathbb{T}$:
\begin{equation}
  \label{eq:fay_def}
  u_\nu^{\mathrm{Fay}}(x; x_0)
  = -4\pi\nu \sum_{\kappa = 1}^{\infty} \frac{\sin\bigl[2\pi \kappa (x - x_0)\bigr]}{\sinh(2\pi^2 \nu \kappa)},
\end{equation}
where $\nu > 0$ is the kinematic viscosity and $\kappa \ge 1$ is the integer wavenumber. Its energy spectrum decays as $\kappa^{-2}$ up to an effective viscous cutoff $k_\eta \asymp \nu^{-1}$, so its peak velocity gradient diverges inversely with viscosity and its dissipation spectrum is flat out to $k_\eta$. Because the viscous transition layer concentrates around a zero-dimensional point ($D_F = 0$), however, its QTT bond dimension grows only polylogarithmically in $\nu^{-1}$.

\begin{theorem}
\label{thm:shocks}
\textup{(Polylogarithmic compression of viscous shocks).} There exist absolute constants $C, C', C_0 > 0$ such that for every relative tolerance $\varepsilon \in (0, \frac{1}{2}]$, viscosity $\nu \in (0, \frac{1}{8}]$, arbitrary shock center $x_0 \in \mathbb{T}$, and resolved grid depth $L \ge \lceil \log_2(1/\nu)\rceil$, the periodic Fay shock in Eq.~\eqref{eq:fay_def} obeys
\begin{multline}
  \label{eq:shock_upper}
  \max\Bigl\{\chi_{L^2}\bigl(u_\nu^{\mathrm{Fay}}(\cdot\,; x_0);\, \varepsilon\bigr),\; \chi_{H^1}\bigl(u_\nu^{\mathrm{Fay}}(\cdot\,; x_0);\, \varepsilon\bigr)\Bigr\} \\
  \le\; C \log^2\!\Bigl(\frac{1}{\nu\varepsilon}\Bigr).
\end{multline}
Moreover, for any nonzero real linear combination of $N_{\mathrm{sh}} \ge 1$ shocks ($c_j \in \mathbb{R}$),
\begin{equation}
  \label{eq:multi_shock_def}
  u(x) = \sum_{j=1}^{N_{\mathrm{sh}}} c_j\, u_\nu^{\mathrm{Fay}}(x;\, x_j),
\end{equation}
whose centers satisfy $\min_{i\neq j}\dist_{\mathbb{T}}(x_i, x_j) \ge C_0 \nu$ in periodic distance $\dist_{\mathbb{T}}$ on $\mathbb{T}$, the velocity and gradient bond dimensions satisfy
\begin{equation}
  \label{eq:multi_shock_upper}
  \max\bigl\{\chi_{L^2}(u;\varepsilon),\, \chi_{H^1}(u;\varepsilon)\bigr\} \;\le\; C' N_{\mathrm{sh}}\log^2\!\Bigl(\frac{N_{\mathrm{sh}}}{\nu\varepsilon}\Bigr).
\end{equation}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_cole_hopf_shocks.pdf}
  \caption{Coherent viscous Burgers shocks ($D_F = 0$) versus isospectral $\alpha = 2$ cascades [$E(\kappa) \propto \kappa^{-2}$] and $L \in \{16, 18, 20\}$ grid-convergence audit. (a)~Across $\nu^{-1} \in [10^2, 10^5]$ ($L = 16$, $\varepsilon = 0.05$), the periodic Fay single shock and $4$-shock Cole--Hopf train maintain $O(1)$ $\dot{H}^1_h$ unfolding ranks ($2$--$3$ and $3$--$6$), whereas isospectral $\alpha = 2$ bent- and random-phase fields climb along $\nu^{-1/2}$ to rank $125$ [certified Schatten-$4$ lower bound (LB) $122$] while saturating in $L^2_h$ at $4$--$11$. (b)~Worst-cut relative $\dot{H}^1_h$ SVD tail residual $\max_k \tau_r(M_k(D_h u))$ at $\nu = 10^{-5}$ (matched cutoff $k_\eta = 15\,915$) across $L \in \{16, 18, 20\}$ (shock half-width in grid cells $2\nu/h \in \{1.31, 5.24, 20.97\}$): coherent shocks collapse exponentially below $10^{-12}$ by $r = 10$ ($1$-shock) and $2.4 \times 10^{-12}$ by $r = 16$ ($4$-shock), whereas bent- and random-phase fields remain on a grid-converged flat plateau up to $r_{0.05} = 125$.}
  \label{fig:burgers_audit}
\end{figure*}

\paragraph*{Physical interpretation.} Steep velocity gradients alone do not create an entanglement barrier. An isolated viscous shock of half-width $2\nu$ requires exponentially fewer QTT parameters, $O\{L \log^4[1/(\nu\varepsilon)]\}$, than Fourier truncation [$\Omega(\nu^{-1})$], uniformly for arbitrary off-dyadic shock locations.

\paragraph*{Proof mechanism.} Outside a narrow core window of width $O\{\nu\log[1/(\nu\varepsilon)]\}$ around $x_0$, the discrete gradient equals the rank-$1$ constant $2$ up to relative error $\varepsilon$. On coarse cuts where cell width exceeds this window, the core touches at most three dyadic cells. On finer cuts, the periodic heat-kernel potential $\phi_{\mathrm{CH}}$ is a Jacobi theta function whose complex zeros lie at distance $\pi\nu$ from the real axis, placing the poles of the shock gradient at distance $\pi\nu$. Local Chebyshev interpolation on Bernstein ellipses~\cite{Trefethen2019} therefore reaches accuracy $\varepsilon$ at polynomial degree $O\{\log^2[1/(\nu\varepsilon)]\}$ per cell while retaining the at most two boundary-straddling cells exactly (Appendix~\ref{app:L2_and_shocks}, extending Ref.~\cite{MarcatiRakhubaUlander2022} to arbitrary interior centers in $|\cdot|_{H^1_h}$).

Figure~\ref{fig:burgers_audit} compares Theorem~\ref{thm:shocks} against isospectral $\alpha = 2$ bent- and random-phase fields with matched cutoff wavenumber $\operatorname{round}[(2\pi\nu)^{-1}]$ across viscosities from $10^{-5}$ to $10^{-2}$, evaluated via exponent-shifted periodic heat-kernel summation. At viscosity $10^{-5}$ (effective cutoff $15\,915$, relative tolerance $0.05$), the isolated Fay shock has gradient unfolding rank $2$ and the four-shock train has rank $5$. By contrast, the isospectral bent- and random-phase fields saturate in kinetic energy at ranks $4$--$11$ (specifically $5$ and $11$ at $\nu = 10^{-5}$), yet climb along $\nu^{-1/2}$ to gradient unfolding rank $125$ with certified Schatten-$4$ QTT lower bound $122$. Refining the grid across $L \in \{16, 18, 20\}$ (up to $1\,048\,576$ grid points, increasing the shock half-width from $1.31$ to $5.24$ and $20.97$ grid cells) leaves the shock ranks unchanged at $2$ and $5$. Tracking the relative singular-value tail residual shows that coherent shock tails drop below $10^{-12}$ by rank $10$ (single shock) and below $2.4 \times 10^{-12}$ by rank $16$ (four-shock train). By contrast, bent- and random-phase residuals converge to a flat plateau whose values at $L = 18$ and $L = 20$ differ by at most $1.5 \times 10^{-4}$ across every rank.

\subsection{Space-filling incompressible cascades (\texorpdfstring{$D_F = d$}{DF = d}): The scale-resonance bottleneck}
\label{sec:cascades}

When turbulent eddies fill the $d$-dimensional domain with cross-scale phase entanglement, compressibility reverses completely, even under exact discrete incompressibility. Fix spatial dimension $d \ge 1$, derivative order $s \in \{1, 2\}$, spectral slope $1 < \alpha < 2s + 1$, cutoff $k_\eta \ge 4\sqrt{d}$, and a Nyquist-resolved grid depth $L \ge \lceil\log_2 k_\eta\rceil + 3$. Entanglement concentrates at the scale-resonance cut
\begin{equation}
  \label{eq:cascade_mstar}
  m^* := \biggl\lfloor \frac{1}{2}\log_2\!\Bigl(\frac{k_\eta}{\sqrt{d}}\Bigr) \biggr\rfloor,
\end{equation}
where the number of coarse dyadic boxes $2^{dm^*}$ balances the number of active Fourier modes per residue class, $(k_\eta 2^{-m^*})^d \asymp k_\eta^{d/2}$. Let $\Lambda_+ \subset \{0 < |\boldsymbol{\kappa}|_2 \le k_\eta\}$ denote the lexicographically positive half-space of active wavevectors, so that the active ball splits disjointly as $\Lambda_+ \sqcup (-\Lambda_+)$.

To enforce exact discrete incompressibility ($\nabla_h \cdot \boldsymbol{u} \equiv 0$ for $d \ge 2$), each nonzero wavevector $\boldsymbol{\kappa}$ is assigned a unit polarization vector $\boldsymbol{e}_\perp(\boldsymbol{\kappa}) \in \mathbb{C}^d$ obeying (for $d \ge 2$) unconjugated orthogonality $\sum_{p=1}^d \lambda_{h,p}(\boldsymbol{\kappa}) e_{\perp,p}(\boldsymbol{\kappa}) = 0$ with the discrete difference vector $\boldsymbol{\lambda}_h(\boldsymbol{\kappa})$ from Eq.~\eqref{eq:diff_multiplier}:
\begin{equation}
  \label{eq:curl_polarization}
  \boldsymbol{e}_\perp(\boldsymbol{\kappa}) :=
  \begin{cases}
    1, & d = 1, \\[4pt]
    \dfrac{(-\lambda_{h,2}(\boldsymbol{\kappa}),\, \lambda_{h,1}(\boldsymbol{\kappa}))}{\bigl[|\lambda_{h,1}(\boldsymbol{\kappa})|^2 + |\lambda_{h,2}(\boldsymbol{\kappa})|^2\bigr]^{1/2}}, & d = 2, \\[10pt]
    \dfrac{\boldsymbol{\lambda}_h(\boldsymbol{\kappa}) \times \boldsymbol{a}_{\mathrm{ref}}(\boldsymbol{\kappa})}{\bigl|\boldsymbol{\lambda}_h(\boldsymbol{\kappa}) \times \boldsymbol{a}_{\mathrm{ref}}(\boldsymbol{\kappa})\bigr|_2}, & d = 3.
  \end{cases}
\end{equation}
Here, in three dimensions the reference axis $\boldsymbol{a}_{\mathrm{ref}}(\boldsymbol{\kappa})$ equals $\boldsymbol{e}_3$ away from the vertical line $\{\kappa_1 = \kappa_2 = 0\}$ and equals $\boldsymbol{e}_1$ on that line; for $d \ge 4$, $\boldsymbol{e}_\perp(\boldsymbol{\kappa})$ embeds the two-dimensional formula into the first two coordinates away from $\{\kappa_1 = \kappa_2 = 0\}$ and equals $\boldsymbol{e}_1$ on that subspace. Because $\boldsymbol{e}_\perp(-\boldsymbol{\kappa}) = \overline{\boldsymbol{e}_\perp(\boldsymbol{\kappa})}$ and (for $d \ge 2$) $\sum_{p=1}^d \lambda_{h,p}(\boldsymbol{\kappa}) e_{\perp,p}(\boldsymbol{\kappa}) = 0$, any unit-modulus phase assignment $\eta = (\eta_{\boldsymbol{\kappa}})_{\boldsymbol{\kappa}\in\Lambda_+}$ extended by Hermitian symmetry ($\eta_{-\boldsymbol{\kappa}} := \overline{\eta_{\boldsymbol{\kappa}}}$) defines a real-valued, strictly discrete-divergence-free ($d \ge 2$) isospectral velocity field:
\begin{align}
  \label{eq:isospectral_nd}
  \boldsymbol{u}_\eta(\boldsymbol{x}) &:= c_{\mathrm{norm}} \sum_{\boldsymbol{\kappa} \in \Lambda_+ \sqcup (-\Lambda_+)} |\boldsymbol{\kappa}|_2^{-\frac{\alpha + d - 1}{2}} \nonumber \\
  &\qquad\qquad \times \eta_{\boldsymbol{\kappa}}\, \boldsymbol{e}_\perp(\boldsymbol{\kappa})\, e^{2\pi i \boldsymbol{\kappa}\cdot\boldsymbol{x}},
\end{align}
where $c_{\mathrm{norm}} > 0$ normalizes $\|\boldsymbol{u}_\eta\|_{L^2_h} = 1$, producing shell energy $E(\kappa) \asymp_{d,\alpha} \kappa^{-\alpha}$ across $1 \le \kappa < k_\eta$.

To construct a deterministic worst-case phase family that simultaneously defeats both scale-interleaved and sequential orderings, we split each wavevector coordinate in base $2^{m^*}$ as
\begin{equation}
  \label{eq:kappa_base_split}
  \kappa_p = q_p\, 2^{m^*} + \ell_p,
  \quad q_p \in \mathbb{Z},\; \ell_p \in \{0, \dots, 2^{m^*} - 1\},
\end{equation}
and set the reduced quotient $\tilde{q}_p := q_p \bmod 2^{m^*}$. On $\boldsymbol{\kappa} \in \Lambda_+$, the universal bent phase is defined by
\begin{subequations}
\label{eq:universal_bent}
\begin{align}
  \eta_{\boldsymbol{\kappa}}^{\mathrm{bent}} &:= e^{i\pi/4}\, (-1)^{\Phi_{\mathrm{bent}}(\tilde{\boldsymbol{q}}, \boldsymbol{\ell})}, \\
  \Phi_{\mathrm{bent}}(\tilde{\boldsymbol{q}}, \boldsymbol{\ell}) &:= \biggl[\sum_{p=1}^d \langle \tilde{q}_p, \ell_p \rangle + \sum_{p=1}^{\lfloor d/2 \rfloor} \bigl(\langle \tilde{q}_p, \tilde{q}_{d+1-p} \rangle \nonumber \\
  &\qquad + \langle \ell_p, \ell_{d+1-p} \rangle\bigr)\biggr] \bmod 2, \label{eq:phi_bent_def}
\end{align}
\end{subequations}
where $\langle a, b \rangle$ is the bitwise inner product modulo $2$ of $m^*$-bit integers $a$ and $b$. The first sum entangles coarse and fine scales along each axis (reducing in one dimension to the Maiorana--McFarland bent phase~\cite{Rothaus1976}), whereas the second sum entangles complementary coordinate axes across the central sequential cut.

\begin{theorem}
\label{thm:Hs_lower}
\textup{(Minimax dissipation barriers for incompressible cascades).} Fix $d \ge 1$, $s \in \{1, 2\}$, $1 < \alpha < 2s + 1$, and $\varepsilon \in (0, 1)$. For both index orderings $\mathrm{ord} \in \{\mathrm{int}, \mathrm{seq}\}$, all sufficiently large $k_\eta \ge K_0(d, s, \alpha, \varepsilon)$, and all Nyquist-resolved grids $L \ge \lceil\log_2 k_\eta\rceil + 3$, the isospectral family in Eq.~\eqref{eq:isospectral_nd} obeys three sharp bounds:
\begin{enumerate}
  \item \textup{(Deterministic bent phases)} The strictly discrete-divergence-free ($d \ge 2$) field $\boldsymbol{u}_{\eta^{\mathrm{bent}}}$ defined by Eqs.~\eqref{eq:isospectral_nd}--\eqref{eq:universal_bent} satisfies
  \begin{equation}
    \label{eq:nd_bent_lb}
    \chi_{\dot{H}^s}^{\mathrm{ord}}\bigl(\boldsymbol{u}_{\eta^{\mathrm{bent}}};\, \varepsilon\bigr) = \Omega_{d,s,\alpha,\varepsilon}\bigl(k_\eta^{d/2}\bigr).
  \end{equation}
  \item \textup{(Random-phase ensembles)} For $4$-wise independent mean-zero unit-modulus phases on $\Lambda_+$, the lower bound $\chi_{\dot{H}^s}^{\mathrm{ord}}(\boldsymbol{u}_\eta;\varepsilon) = \Omega_{d,s,\alpha,\varepsilon}(k_\eta^{d/2})$ holds in expectation and with probability at least $1/2$. For independent uniform phases on the unit circle $\mathbb{S}^1$, it holds with probability at least $1 - 4\exp[-c_{\mathrm{conc}}(d) k_\eta^{d/2}]$ for a constant $c_{\mathrm{conc}}(d) > 0$.
  \item \textup{(Matching bandlimited upper bound)} For every unit-modulus phase assignment $\eta$ and every $k_\eta \ge 4\sqrt{d}$,
  \begin{equation}
    \label{eq:nd_bandlimited_ub}
    \chi_{\dot{H}^s}^{\mathrm{ord}}(\boldsymbol{u}_\eta;\, \varepsilon) = O_{d,s,\alpha}\Bigl(k_\eta^{d/2}\log^d\!\frac{k_\eta}{\varepsilon}\Bigr),
  \end{equation}
  giving the minimax scaling $\chi_{\dot{H}^s}^{\mathrm{ord}} = \widetilde{\Theta}_\varepsilon(k_\eta^{d/2})$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_leray_2d3d.pdf}
  \caption{Strictly discrete-divergence-free 2D and 3D Leray cascades ($\max|\nabla_h \cdot \boldsymbol{u}| \le 5.12 \times 10^{-13}$, $\varepsilon = 0.10$) under scale-interleaved ($\mathrm{int}$) and sequential ($\mathrm{seq}$) orderings. (a)~2D Kraichnan palinstrophy cascade ($256^2$, $\alpha = 3$, $s = 2$): bent- and random-phase component $L^2_h$ ranks saturate at $6$--$9$ and interleaved coherent $\dot{H}^2_h$ ranks remain at $20$--$24$, whereas bent- and random-phase stacked $\dot{H}^2_h$ ranks grow linearly along $k_\eta$ under both orderings. (b)~3D Kolmogorov energy-dissipation cascade ($64^3$, $\alpha = 5/3$, $s = 1$, representative cut sets of Table~\ref{tab:leray_multidim}): stacked $\dot{H}^1_h$ ranks track $k_\eta^{3/2}$ under both orderings and exceed component $L^2_h$ ranks by $3.3\times$--$6.5\times$, with random-phase $\dot{H}^1_h$ ranks exceeding coherent $\dot{H}^1_h$ ranks by $4.2\times$--$5.4\times$ at $k_\eta = 16$.}
  \label{fig:leray_multidim}
\end{figure*}

\paragraph*{Physical interpretation.} Combining Theorems~\ref{thm:L2_saturation} and~\ref{thm:Hs_lower} yields explicit Reynolds-number separation laws for canonical divergence-free turbulence:
\begin{align}
  \chi_{L^2}^{\mathrm{ord}} &= O(\varepsilon^{-9/2}), &
  \chi_{\dot{H}^1}^{\mathrm{ord}} &= \widetilde{\Theta}_\varepsilon(\mathrm{Re}^{9/8})
  \;\; \text{($d = 3$)}, \label{eq:re_scaling_3d} \\
  \chi_{L^2}^{\mathrm{ord}} &= O(\varepsilon^{-1}), &
  \chi_{\dot{H}^2}^{\mathrm{ord}} &= \widetilde{\Theta}_\varepsilon(\mathrm{Re}^{1/2})
  \;\; \text{($d = 2$)}. \label{eq:re_scaling_2d}
\end{align}
Here Eq.~\eqref{eq:re_scaling_3d} applies to three-dimensional Kolmogorov energy dissipation [$d = 3$, $s = 1$, $\alpha = 5/3$, $k_\eta \asymp \mathrm{Re}^{3/4}$, with divergence-free spherical $L^2_h$ witness $O(\varepsilon^{-9})$], whereas Eq.~\eqref{eq:re_scaling_2d} applies to two-dimensional Kraichnan palinstrophy [$d = 2$, $s = 2$, $\alpha = 3$, $k_\eta \asymp \mathrm{Re}^{1/2}$, with divergence-free witness $O(\varepsilon^{-2})$]. In one-dimensional slices, the corresponding separations are $\chi_{L^2} = O(\varepsilon^{-3/2})$ versus $\chi_{H^1} = \widetilde{\Theta}_\varepsilon(\mathrm{Re}^{3/8})$ for $\alpha = 5/3$, and $\chi_{L^2} = O(\varepsilon^{-1})$ versus $\chi_{H^1} = \widetilde{\Theta}_\varepsilon(\mathrm{Re}^{1/2})$ for an incoherent $\alpha = 2$ Burgers cascade ($k_\eta \asymp \mathrm{Re}$). In three dimensions, $\chi_{\dot{H}^1} \sim \mathrm{Re}^{9/8}$ equals the square root of the DNS grid-point count $\mathrm{Re}^{9/4}$, representing a square-root volume law across the resonance bipartition that neither exact discrete incompressibility nor index reordering removes.

\paragraph*{Proof mechanism.} At the resonance cut in Eq.~\eqref{eq:cascade_mstar}, the Cooley--Tukey frequency unfolding becomes a nearly square $k_\eta^{d/2} \times k_\eta^{d/2}$ Walsh--Hadamard or random-phase matrix whose flat singular spectrum defeats low-rank truncation~\cite{Forster2002,Alon2009,Lokam2009}. Three steps remove logarithmic loss from the lower bound: excising low wavenumbers and the polarization singularity, separating conjugate frequency pairs by the sign of $\kappa_1$, and absorbing smooth spectral weights via local Taylor expansion (scale-interleaved ordering) or multivariate Abel summation over finitely many disjoint hyperrectangles (sequential ordering). The matching upper bound in Eq.~\eqref{eq:nd_bandlimited_ub} pairs coarse-grid TT-SVD with periodic degree-$s$ cardinal B-spline prolongation (Appendix~\ref{app:Hs_lower}).

Figure~\ref{fig:leray_multidim} tests Theorem~\ref{thm:Hs_lower} on strictly discrete-divergence-free cascades (maximum discrete divergence at most $5.12 \times 10^{-13}$, relative tolerance $0.10$) in two-dimensional Kraichnan turbulence ($256^2$, cutoffs $k_\eta \in \{8, 16, 32, 64\}$) and three-dimensional Kolmogorov turbulence ($64^3$, cutoffs $k_\eta \in \{4, 8, 12, 16\}$, evaluated across the representative scale and axis-split cut sets in Appendix~\ref{app:tables}, Table~\ref{tab:leray_multidim}). In two dimensions [Fig.~\ref{fig:leray_multidim}(a)], bent- and random-phase velocity kinetic-energy component ranks saturate at $6$--$9$ under both orderings ($3$--$6$ for coherent phases), while coherent palinstrophy ranks stay flat at $20$--$24$ (interleaved) and $15$--$29$ (sequential). By contrast, bent- and random-phase stacked palinstrophy ranks grow linearly with $k_\eta$, reaching $81$ and $174.7$ (interleaved) and $154$ and $186.3$ (sequential) at $k_\eta = 64$. In three dimensions [Fig.~\ref{fig:leray_multidim}(b)], bent-phase kinetic-energy ranks stay at $11$--$18$ (interleaved) and $8$--$14$ (sequential), while random-phase kinetic-energy ranks rise preasymptotically to $53.0$ (interleaved) and $58.7$ (sequential) because cutoffs up to $16$ on $64^3$ still sit below the three-dimensional saturation scale. Even in this preasymptotic regime at $k_\eta = 16$, stacked dissipation ranks track $k_\eta^{3/2}$ and exceed kinetic-energy ranks by $3.3\times$--$4.8\times$ (random) and $4.8\times$--$6.5\times$ (bent). Random-phase dissipation ranks likewise exceed coherent dissipation ranks by $4.2\times$ under scale-interleaved ordering ($252.3$ versus $60$) and $5.4\times$ under sequential ordering ($193.3$ versus $36$).

\subsection{Fractal intermittency (\texorpdfstring{$0 < D_F < d$}{0 < DF < d}) and twin low-rank counterexamples}
\label{sec:fractal}

Real turbulence lies between isolated coherent shocks ($D_F = 0$) and space-filling random cascades ($D_F = d$): intense viscous dissipation concentrates on intermittent vortex tubes, sheets, and fractal sets of box-counting dimension $D_F \in (0, d)$~\cite{Pisoni2026PRR}. Balancing the $O(2^{D_F m})$ active coarse boxes against the local subcell spectral rank $(k_\eta 2^{-m})^d$ shifts the Cooley--Tukey resonance scale from $\frac{1}{2}\log_2 k_\eta$ to
\begin{equation}
  \label{eq:fractal_mstar}
  m^*(D_F) := \biggl\lfloor \frac{d}{d + D_F}\log_2 k_\eta \biggr\rfloor,
\end{equation}
where $D_F \in [0, d]$ is the active dissipation box dimension and $k_\eta$ is the viscous cutoff wavenumber [Fig.~\ref{fig:concept_schematic}(c)]. Evaluating $2^{D_F m^*}$ at this shifted cut yields the algebraic intermittency exponent $d D_F / (d + D_F)$.

To construct matching deterministic lower bounds at any rational fractal dimension $D_F = d a / b \in (0, d)$ (for integers $1 \le a < b$ and refinement depth $L_{\mathrm{C}} \ge 2$), we set the viscous scale to $k_\eta^{-1} = 2^{-b L_{\mathrm{C}}}$ on a grid of depth $L \ge b L_{\mathrm{C}} + 2$. The first $b L_{\mathrm{C}}$ binary scale levels are partitioned into $L_{\mathrm{C}}$ blocks of $b$ bits per axis. Each block $t \in \{1, \dots, L_{\mathrm{C}}\}$ consists of $a$ active bits per axis, $\boldsymbol{\tau}_t \in \{0, 1\}^{da}$, followed by $b - a \ge 1$ buffer (coset) bits per axis, $\boldsymbol{\gamma}_t \in \{0, 1\}^{d(b-a)}$, surrounding every active cube with empty buffer cubes so that block scale $2^{-bt}$ occupies exactly $2^{dat} = (2^{-bt})^{-D_F}$ active boxes. Inside each active viscous-scale cube of side $k_\eta^{-1} = 2^{-b L_{\mathrm{C}}}$ we place a smooth boundary-vanishing elementary pulse, choosing either a $C^2$ scalar pulse $\Phi_0$ or a $C^{3,1}$ streamfunction pulse $\Psi_0$:
\begin{align}
  \Phi_0(\boldsymbol{y}) &:= \prod_{p=1}^d \Bigl(\tfrac{1}{2}\sin 2\pi y_p - \tfrac{1}{4}\sin 4\pi y_p\Bigr), \label{eq:cantor_phi0} \\
  \Psi_0(\boldsymbol{y}) &:= \prod_{p=1}^d \sin^4(\pi y_p), \label{eq:cantor_psi0}
\end{align}
where $\boldsymbol{y} \in [0, 1)^d$ is the normalized subcube coordinate, with univariate factors $\phi_0(y) := \tfrac{1}{2}\sin 2\pi y - \tfrac{1}{4}\sin 4\pi y$ and $\psi_0(y) := \sin^4(\pi y)$.

Let $j^* := \lfloor \frac{b}{b + a} L_{\mathrm{C}} \rfloor$ be the resonance block (scale cut $m^* = b j^*$), and split the active bits into coarse and fine addresses $\boldsymbol{\Omega}_H := (\boldsymbol{\tau}_1, \dots, \boldsymbol{\tau}_{j^*})$ and $\boldsymbol{\Omega}_L := (\boldsymbol{\tau}_{j^*+1}, \dots, \boldsymbol{\tau}_{L_{\mathrm{C}}})$. Because $d a j^* \le d b (L_{\mathrm{C}} - j^*)$, the $N_{\mathrm{act}} = 2^{d a j^*} \asymp k_\eta^{d D_F/(d + D_F)}$ coarse addresses injectively index the joint pair $(\boldsymbol{\alpha}(\boldsymbol{\Omega}_H), \boldsymbol{\beta}(\boldsymbol{\Omega}_H))$ consisting of a fine coset shift and a Walsh sign vector. This defines the unit-$L^2_h$ scalar branching Cantor field
\begin{align}
  &u_{\mathrm{branch}}^{\mathrm{Cantor}}(\boldsymbol{x})
  := c_{F,\eta}\, \mathbf{1}_{(\boldsymbol{\gamma}_1, \dots, \boldsymbol{\gamma}_{j^*}) = \boldsymbol{0}} \nonumber \\
  &\quad\times \mathbf{1}_{(\boldsymbol{\gamma}_{j^*+1}, \dots, \boldsymbol{\gamma}_{L_{\mathrm{C}}}) = \boldsymbol{\alpha}(\boldsymbol{\Omega}_H)}\,
      (-1)^{\langle \boldsymbol{\beta}(\boldsymbol{\Omega}_H),\, \boldsymbol{\Omega}_L\rangle} \nonumber \\
  &\quad\times \Phi_0\bigl(2^{b L_{\mathrm{C}}}\boldsymbol{x} \bmod 1\bigr), \label{eq:cantor_branch_def}
\end{align}
where $\mathbf{1}_{(\cdot)}$ is the $\{0, 1\}$ indicator of a condition, $\langle \boldsymbol{\beta}(\boldsymbol{\Omega}_H), \allowbreak \boldsymbol{\Omega}_L \rangle$ is the bitwise inner product modulo $2$, and $c_{F,\eta} > 0$ normalizes $\|u_{\mathrm{branch}}^{\mathrm{Cantor}}\|_{L^2_h} = 1$.

In dimensions $d \ge 2$ (with $L \ge b L_{\mathrm{C}} + 3$), replacing $\Phi_0$ in Eq.~\eqref{eq:cantor_branch_def} by $\Psi_0$ from Eq.~\eqref{eq:cantor_psi0} defines a scalar streamfunction $\psi$, whose discrete two-dimensional curl yields a strictly discrete-divergence-free fractal velocity field:
\begin{equation}
  \label{eq:cantor_divfree_def}
  \boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}} := c_{\mathrm{div}}\bigl(-D_{h,2}\psi,\; D_{h,1}\psi,\; 0,\; \dots,\; 0\bigr),
\end{equation}
where $c_{\mathrm{div}} > 0$ normalizes $\|\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}}\|_{L^2_h} = 1$.

\begin{theorem}
\label{thm:fractal_intermittency}
\textup{(Disjoint-offset pulses and fractal intermittency law).} Fix spatial dimension $d \ge 1$ and derivative order $s \in \{1, 2\}$. The following three bounds govern spatially localized and fractal dissipation:
\begin{enumerate}
  \item \textup{(Disjoint-offset $N_{\mathrm{sh}}$-pulse barrier)} Fix $\varepsilon \in (0, 1)$, grid depth $L \ge 2$, integer $N_{\mathrm{sh}} \ge 1$, and scale $m \in \{1, \dots, L - 1\}$, and let $u : \mathcal{G}_{L,d} \to \mathbb{R}$ satisfy $\|D_{h,1}^s u\|_{L^2_h}^2 \ge \theta |u|_{\dot{H}^s_h}^2$ for an axis-$1$ energy fraction $\theta \in (\varepsilon^2, 1]$ ($\theta = 1$ in one dimension). Suppose $D_{h,1}^s u$ is a sum of $N_{\mathrm{sh}}$ pulses occupying distinct coarse $2^{-m}$-cells and pairwise disjoint fine subcell supports, each with squared $L^2_h$ norm in $[\gamma_{\min} E_0, \gamma_{\max} E_0]$ for constants $0 < \gamma_{\min} \le \gamma_{\max}$ and $E_0 > 0$. Then
  \begin{equation}
    \label{eq:disjoint_pulse_lb}
    \chi_{\dot{H}^s}^{\mathrm{int}}(u; \varepsilon) \;\ge\; \frac{1}{2}\biggl\lceil \frac{\gamma_{\min}}{\gamma_{\max}}\Bigl(1 - \frac{\varepsilon^2}{\theta}\Bigr) N_{\mathrm{sh}} \biggr\rceil,
  \end{equation}
  with explicit extensions to rank-$r_{\mathrm{bg}}$ backgrounds and $L^2_h$ tails proved in Appendix~\ref{app:intermittency}.
  \item \textup{(Universal fractal derivative upper bound)} Fix $D_F \in [0, d]$, grid depth $L \ge 2$, covering constant $C_F \ge 1$, $\varepsilon \in (0, \frac{1}{2}]$, and $k_\eta \ge 1$. Suppose a nonzero derivative component $g = D_{h,p}^s u$ is sampled from a $1$-periodic function that is either $k_\eta$-bandlimited ($\operatorname{supp}\hat{g} \subset \{|\boldsymbol{\kappa}|_2 \le k_\eta\}$) or strip-holomorphic with
  \begin{equation}
    \label{eq:strip_hol_hyp}
    \sup_{\|\operatorname{Im}\boldsymbol{z}\|_\infty \le c_0 k_\eta^{-1}}|g(\boldsymbol{z})| \;\le\; C_{\mathrm{hol}}\, k_\eta^\gamma \|g\|_{L^2_h},
  \end{equation}
  for fixed constants $c_0, C_{\mathrm{hol}}, \gamma > 0$. There exists a constant $c' \ge 2$ [depending only on $d$ in the bandlimited case and on $(d, c_0, C_{\mathrm{hol}}, \gamma)$ in the holomorphic case] with the following property. Set the coarse prolongation depth $L_0 := \min(L, \lceil c'\log_2(2 + k_\eta/\varepsilon)\rceil)$; whenever at every coarse scale $1 \le m \le \min(m^*(D_F), L - 1)$, with $m^*(D_F)$ from Eq.~\eqref{eq:fractal_mstar}, there is a union $\mathcal{U}_m$ of at most $C_F 2^{D_F m}$ dyadic $2^{-m}$-cubes whose exterior tail satisfies
  \begin{equation}
    \label{eq:fractal_tail_hyp}
    \bigl\|g\,\mathbf{1}_{\mathcal{G}_{L,d}\setminus \mathcal{U}_m}\bigr\|_{L^2_h}
    \;\le\; \frac{\varepsilon}{6\sqrt{d L_0}}\,\|g\|_{L^2_h},
  \end{equation}
  we have, uniformly in grid depth $L$,
  \begin{align}
    \label{eq:fractal_ub}
    &\chi_{L^2}^{\mathrm{int}}(g; \varepsilon) \nonumber \\
    &\quad\le
    \begin{cases}
      C\bigl(k_\eta^{\frac{d D_F}{d + D_F}} + \log^d\frac{k_\eta}{\varepsilon}\bigr), & \text{bandlimited}, \\
      C\bigl(k_\eta^{\frac{d D_F}{d + D_F}} + 1\bigr)\log^d\frac{k_\eta}{\varepsilon}, & \text{holomorphic}.
    \end{cases}
  \end{align}
  Here the constant $C > 0$ depends only on $(d, C_F)$ in the bandlimited case and on $(d, c_0, C_F, C_{\mathrm{hol}}, \gamma)$ in the holomorphic case. When $d = s = 1$, Eq.~\eqref{eq:fractal_ub} directly bounds $\chi_{H^1}(u; \varepsilon)$.
  \item \textup{(Matching deterministic fractal lower bounds)} At every rational dimension $D_F = d a / b \in (0, d)$ ($1 \le a < b$, $L_{\mathrm{C}} \ge 2$) and $k_\eta = 2^{b L_{\mathrm{C}}}$ with grid depth $L \ge b L_{\mathrm{C}} + 2$ ($s = 1$, scalar) or $L \ge b L_{\mathrm{C}} + 3$ ($s = 2$ or divergence-free), both the scalar field in Eq.~\eqref{eq:cantor_branch_def} and (for $d \ge 2$) the strictly discrete-divergence-free velocity field in Eq.~\eqref{eq:cantor_divfree_def} obey, for all $\varepsilon \in (0, \frac{\sqrt{3}}{2})$,
  \begin{subequations}
  \label{eq:fractal_lb_divfree}
  \begin{align}
    \chi_{\dot{H}^s}^{\mathrm{int}}\bigl(u_{\mathrm{branch}}^{\mathrm{Cantor}};\, \varepsilon\bigr) &\;\ge\; \frac{1 - \zeta_s\varepsilon^2}{2^{da + 1}}\, k_\eta^{\frac{d D_F}{d + D_F}}, \label{eq:fractal_lb_scalar} \\
    \chi_{\dot{H}^s}^{\mathrm{int}}\bigl(\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}};\, \varepsilon\bigr) &\;\ge\; \frac{1 - \frac{4}{3}\varepsilon^2}{4 d\, 2^{da}}\, k_\eta^{\frac{d D_F}{d + D_F}}, \label{eq:fractal_lb_div}
  \end{align}
  \end{subequations}
  where $\zeta_1 = 1$ and $\zeta_2 = \frac{4}{3}$. Both fields also admit matching exact upper bounds $\rank_{\mathrm{QTT}}^{\mathrm{int}} = O_{d,b}(k_\eta^{d D_F/(d + D_F)})$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_fractal_intermittency.pdf}
  \caption{Fractal intermittency four-slope phase transition and disjoint-offset multishock barrier ($\varepsilon = 0.05$). (a)~1D $\dot{H}^1_h$ unfolding ranks on $L = 18$ across $D_F \in \{0, 1/2, 2/3, 1\}$: coset-Walsh and random-branching Cantor ensembles track the exact predicted slopes $k_\eta^{D_F/(1 + D_F)}$ ($1/3$ at $D_F = 1/2$; $2/5$ at $D_F = 2/3$) cleanly between the $D_F = 0$ Fay shock and the $D_F = 1$ bent cascade, whereas the unperturbed self-similar Cantor counterexample collapses to rank $1$--$2$. (b)~Disjoint-offset $N_{\mathrm{sh}}$-shock trains on $L = 16$ ($\nu = 10^{-4}$) grow linearly across $N_{\mathrm{sh}} \in [1, 32]$ [$3 \to 33$, certified Schatten-$4$ lower bound (LB) $21$] before saturating once fine-slot spacing drops below the shock half-width $2\nu$ ($N_{\mathrm{sh}} \gtrsim 27$), whereas aligned unjittered shocks stay at rank $\le 8$ and drop to $3$ on the periodic lattice $N_{\mathrm{sh}} = 64$.}
  \label{fig:gate12}
\end{figure*}

\paragraph*{Physical interpretation.} Theorem~\ref{thm:fractal_intermittency} shows that polylogarithmic minimax dissipation bounds hold only in the zero-dimensional coherent limit ($D_F = 0$). Every positive fractal dimension $D_F \in (0, d)$ enforces an algebraic barrier $\Omega_\varepsilon(k_\eta^{d D_F/(d + D_F)})$, even under exact discrete incompressibility. The superposed velocity field formed with a rank-$2$ divergence-free infrared carrier $\boldsymbol{u}_{\mathrm{IR}}(\boldsymbol{x}) = (\cos 2\pi x_2, 0, \dots, 0)$,
\begin{equation}
  \label{eq:ir_plus_cantor}
  \boldsymbol{U} := \boldsymbol{u}_{\mathrm{IR}} + k_\eta^{-\alpha/2}\,\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}},
\end{equation}
preserves exact discrete incompressibility and satisfies the power-law envelope $E(\kappa) \lesssim \kappa^{-\alpha}\|\boldsymbol{U}\|_{L^2_h}^2$ for any $1 < \alpha < 2s$ (including three-dimensional Kolmogorov turbulence and two-dimensional Kraichnan turbulence; Appendix~\ref{app:intermittency}). At fixed tolerance and large $k_\eta$, this combined field keeps kinetic-energy bond dimension at most $2$ while enforcing the algebraic fractal dissipation barrier. In dimensions $d \ge 2$, Eq.~\eqref{eq:fractal_ub} bounds derivative fields directly; reconstructing primitive velocity in $\dot{H}^s_h$ via a low-rank QTT Biot--Savart or Laplace pseudoinverse adds a polylogarithmic overhead~\cite{Khoromskij2011,KazeevKhoromskij2012,DolgovKhoromskijSavostyanov2012,BachmayrKazeev2020}, motivating vorticity-streamfunction formulations.

Neither a flat dissipation spectrum nor a positive fractal dimension alone suffices to force high dissipation rank. Both fail when cross-scale structure is automatic or strictly self-similar.

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Master phase diagram of proved finite-grid QTT bond-dimension scalings across relative kinetic-energy ($L^2_h$) and dissipation/palinstrophy ($\dot{H}^s_h$, $s \in \{1, 2\}$) norms under sequential ($\mathrm{seq}$) and scale-interleaved ($\mathrm{int}$) orderings [$\varepsilon \in (0, \frac{1}{2}]$ in rows 2--5]. Here $\theta \in (\varepsilon^2, 1]$ is the axis-$1$ $\dot{H}^s_h$ energy fraction ($\theta = 1$ in 1D), LB denotes lower bound, and IR denotes infrared; in the fractal row ($d \ge 2$ or $s = 2$), the upper bound applies to $D_{h,p}^s u$ while the lower bound holds directly for $\chi_{\dot{H}^s}^{\mathrm{int}}$ (including strictly discrete-divergence-free velocity fields).}
\label{tab:regime_summary}
\begin{ruledtabular}
\begin{tabular}{p{2.7cm}p{2.8cm}p{1.2cm}p{3.4cm}p{4.1cm}p{1.9cm}}
\raggedright Flow / structural regime & \raggedright Parameters & \raggedright Ordering & \raggedright Velocity $\chi_{L^2}^{\mathrm{ord}}$ & \raggedright Dissipation $\chi_{\dot{H}^s}^{\mathrm{ord}}$ / deriv. & \raggedright Result \tabularnewline
\colrule
\raggedright Power-law cascade (bent / random) & \raggedright $1 < \alpha < 2s + 1$, $\nabla_h\cdot\boldsymbol{u} = 0$ ($d \ge 2$) & \raggedright $\mathrm{seq}$, $\mathrm{int}$ & \raggedright $O(\varepsilon^{-d/(\alpha-1)})$ [$O(\varepsilon^{-2d/(\alpha-1)})$ div.-free] & \raggedright $\widetilde{\Theta}_\varepsilon(k_\eta^{d/2})$ ($\mathrm{Re}^{9/8}$ 3D; $\mathrm{Re}^{1/2}$ 2D) & \raggedright Thms.~\ref{thm:L2_saturation}, \ref{thm:Hs_lower} \tabularnewline
\raggedright Coherent Fay--Cole--Hopf shock & \raggedright $d = s = 1$, $D_F = 0$, $k_\eta \asymp \nu^{-1}$ & \raggedright 1D & \raggedright $O\{\log^2[1/(\nu\varepsilon)]\}$ & \raggedright $O\{\log^2[1/(\nu\varepsilon)]\}$ & \raggedright Thm.~\ref{thm:shocks} \tabularnewline
\raggedright Disjoint-offset $N_{\mathrm{sh}}$-pulse train & \raggedright $s \in \{1, 2\}$, $N_{\mathrm{sh}}$ subcell offsets & \raggedright $\mathrm{int}$ & \raggedright $O\{N_{\mathrm{sh}}\log^2[N_{\mathrm{sh}}/(\nu\varepsilon)]\}$ (1D Fay shocks, $\nu$) & \raggedright $\Omega[(\gamma_{\min}/\gamma_{\max})(1 - \varepsilon^2/\theta) N_{\mathrm{sh}}]$ & \raggedright Thms.~\ref{thm:shocks}, \ref{thm:fractal_intermittency}(1) \tabularnewline
\raggedright Fractal intermittent dissipation & \raggedright $D_F \in (0, d)$ (LB at $D_F = da/b$) & \raggedright $\mathrm{int}$ & \raggedright $O(\varepsilon^{-d/(\alpha-1)})$ ($1 < \alpha < 2s$ IR carrier) & \raggedright $\widetilde{\Theta}_\varepsilon(k_\eta^{d D_F/(d + D_F)})$ ($\nabla_h\cdot\boldsymbol{u} = 0$, $d \ge 2$) & \raggedright Thms.~\ref{thm:L2_saturation}(1), \ref{thm:fractal_intermittency}(2)--(3) \tabularnewline
\raggedright Base-$2$ automatic Rudin--Shapiro & \raggedright $d = s = 1$, $1 < \alpha < 3$ & \raggedright 1D & \raggedright $O(\varepsilon^{-1/(\alpha-1)})$ & \raggedright $O(\log^3(k_\eta/\varepsilon))$ & \raggedright Thm.~\ref{thm:L2_saturation}(1), Prop.~\ref{prop:counterexamples}(1) \tabularnewline
\raggedright Self-similar Cantor pulses & \raggedright $D_F = da/b \in (0, d)$, $s \in \{1, 2\}$ & \raggedright $\mathrm{seq}$ / $\mathrm{int}$ & \raggedright $\le 4$ / $\le 4^d$ [all $\varepsilon \in (0, 1)$] & \raggedright $\le 4$ / $\le 4^d$ [all $\varepsilon \in (0, 1)$] & \raggedright Prop.~\ref{prop:counterexamples}(2) \tabularnewline
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

\begin{proposition}
\label{prop:counterexamples}
\textup{(Twin structural counterexamples).} Two explicit low-rank constructions rule out purely spectral or purely dimensional sufficient conditions for high dissipation rank:
\begin{enumerate}
  \item \textup{(Spectral $2$-automatic counterexample)} Expanding each integer wavenumber $\kappa \in \{0, \dots, 2^L - 1\}$ in binary digits $\sigma_\ell(\kappa) \in \{0, 1\}$, define the Rudin--Shapiro signs $\varsigma_\kappa$ and, for $1 < \alpha < 3$ and integer $1 \le k_\eta < 2^{L-2}$, the isospectral one-dimensional field
  \begin{subequations}
  \label{eq:rs_def}
  \begin{align}
    \varsigma_\kappa &:= (-1)^{\sum_{\ell=1}^{L-1}\sigma_\ell(\kappa)\sigma_{\ell+1}(\kappa)}, \\
    u^{\mathrm{RS}}(x) &:= c_{\mathrm{norm}}\sum_{\kappa=1}^{k_\eta} \kappa^{-\alpha/2}\varsigma_\kappa \cos\!\Bigl(2\pi\kappa x + \frac{\pi}{4}\Bigr),
  \end{align}
  \end{subequations}
  where $c_{\mathrm{norm}} > 0$ normalizes $\|u^{\mathrm{RS}}\|_{L^2_h} = 1$. Although $\varsigma_\kappa$ has Littlewood crest factor at most $\sqrt{2}$~\cite{AlloucheShallit2003}, its unfolding satisfies $\rank(M_k(\varsigma)) = 2$ at every cut, and for all $\varepsilon \in (0, \frac{1}{2}]$,
  \begin{equation}
    \label{eq:rs_polylog}
    \chi_{H^1}\bigl(u^{\mathrm{RS}};\, \varepsilon\bigr) \;\le\; C_\alpha \log^3\!\Bigl(\frac{k_\eta}{\varepsilon}\Bigr),
  \end{equation}
  sharpening at fixed $\varepsilon$ to $O_{\alpha,\varepsilon}(\log^2 k_\eta \cdot \allowbreak \log\log k_\eta / \allowbreak \log\log\log k_\eta)$ as $k_\eta \to \infty$.
  \item \textup{(Spatial self-similar Cantor counterexample)} Fix $d \ge 1$, $s \in \{1, 2\}$, integers $1 \le a < b$, refinement depth $L_{\mathrm{C}} \ge 2$, and grid depth $L \ge b L_{\mathrm{C}} + 2$. Setting all coset bits $\boldsymbol{\gamma}_t \equiv \boldsymbol{0}$ and uniform signs $+1$ in Eq.~\eqref{eq:cantor_branch_def} yields the self-similar Cantor field $u_{\mathrm{self}}^{\mathrm{Cantor}}$. Although it shares identical box dimension $D_F = da/b$, discrete kinetic energy, and $\dot{H}^s_h$ seminorm with $u_{\mathrm{branch}}^{\mathrm{Cantor}}$, it obeys exact QTT rank bounds
  \begin{subequations}
  \label{eq:self_similar_cantor_ub}
  \begin{align}
    \rank_{\mathrm{QTT}}^{\mathrm{seq}}\bigl(u_{\mathrm{self}}^{\mathrm{Cantor}}\bigr) &\;\le\; 4, \\
    \rank_{\mathrm{QTT}}^{\mathrm{int}}\bigl(u_{\mathrm{self}}^{\mathrm{Cantor}}\bigr) &\;\le\; 4^d,
  \end{align}
  \end{subequations}
  and therefore $\chi_{\dot{H}^s}^{\mathrm{seq}} \le 4$ and $\chi_{\dot{H}^s}^{\mathrm{int}} \le 4^d$ for every $\varepsilon \in (0, 1)$, uniformly in $k_\eta$ and $L$.
\end{enumerate}
\end{proposition}

\paragraph*{Proof mechanism.} In part~(1), the Rudin--Shapiro sign sequence is generated by a two-state finite automaton and has exact QTT rank $2$ across every frequency cut. Multiplying by piecewise Chebyshev approximations of the smooth power-law envelope and applying inverse Cooley--Tukey duality (Lemma~\ref{lem:ct_duality}) transfers this polylogarithmic rank directly to physical space. In part~(2), fixing all coset bits to zero and signs to $+1$ factors $u_{\mathrm{self}}^{\mathrm{Cantor}}$ into a rank-$1$ coarse indicator multiplied by $d$ independent fine-scale pulses of exact rank at most $4$ (Appendix~\ref{app:intermittency}).

Figure~\ref{fig:gate12} verifies Theorem~\ref{thm:fractal_intermittency} and Proposition~\ref{prop:counterexamples}(2) on finite grids at relative tolerance $0.05$. In Fig.~\ref{fig:gate12}(a) ($L = 18$), we sweep fractal dimension $D_F = 1/2$ across cutoffs from $64$ to $65\,536$ (six refinement depths) and $D_F = 2/3$ across cutoffs from $64$ to $32\,768$ (four refinement depths). At every cutoff, the self-similar Cantor, coset-Walsh, and five random-branching positive-pulse realizations share unit kinetic energy, identical gradient seminorms, and matching empirical box dimensions ($0.500$ and $0.670$--$0.700$). While the self-similar Cantor field stays at rank $1$--$2$, the coset-Walsh and random-branching fields follow the predicted slopes $1/3$ and $2/5$ cleanly between the Fay shock (rank $3$ down to $2$) and the space-filling bent cascade (rank $10$ up to $128$). At the largest cutoffs, the coset-Walsh field reaches rank $32$ at $D_F = 1/2$ (certified Schatten-$4$ lower bound $31$; random-branching mean $31.6 \pm 0.5$) and rank $64$ at $D_F = 2/3$ (certified Schatten-$4$ lower bound $63$; random-branching mean $53.2 \pm 0.4$).

In Fig.~\ref{fig:gate12}(b) ($L = 16$, viscosity $10^{-4}$), we place between $1$ and $64$ equal-amplitude shocks in distinct coarse $2^{-7}$-cells with pairwise distinct fine subcell offsets spanning $70\%$ of the cell width. Across $N_{\mathrm{sh}} \in [1, 32]$, this offset jitter drives linear gradient rank growth through $3, 5, 6, 10, 18, 33$ (with certified Schatten-$4$ lower bound $21$ and jittered kinetic-energy rank rising from $3$ to $28$). The rank turns over at $64$ shocks (rank $30$) once the fine-slot spacing drops below the shock half-width $2\nu$, near $27$ shocks. In contrast, aligned unjittered shocks stay at rank at most $8$ and collapse to rank $3$ on the periodic $64$-shock lattice. Table~\ref{tab:regime_summary} summarizes the resulting six-regime phase diagram.

\section{Dynamical benchmarks in decaying two-dimensional Navier--Stokes turbulence}
\label{sec:ns_dynamics}

To test energy-dissipation separation and intermittency-driven rank relaxation in an evolving nonlinear flow without prescribed synthetic phases, we integrate the two-dimensional incompressible Navier--Stokes equations in vorticity-streamfunction form on the periodic torus $\mathbb{T}^2 = [0, 1)^2$:
\begin{equation}
  \label{eq:ns_2d}
  \partial_t \omega + \nabla \cdot (\boldsymbol{u}\omega) = \nu \Delta \omega,
\end{equation}
where $\omega = \partial_{x_1} u_2 - \partial_{x_2} u_1$ is the scalar vorticity, $\boldsymbol{u}$ is the divergence-free velocity field, and $\nu = 2.5 \times 10^{-5}$ is the kinematic viscosity. We monitor the three primary global quadratic quantities (kinetic energy, enstrophy, and palinstrophy):
\begin{subequations}
\label{eq:ns_invariants}
\begin{align}
  E(t) &:= \frac{1}{2}\|\boldsymbol{u}(t)\|_{L^2}^2, \\
  Z(t) &:= \frac{1}{2}\|\omega(t)\|_{L^2}^2, \\
  P(t) &:= \frac{1}{2}\|\nabla\omega(t)\|_{L^2}^2,
\end{align}
\end{subequations}
evaluated via discrete Parseval sums on the dealiased grid ($\|\cdot\|_{L^2} = \|\cdot\|_{L^2_h}$), with initial palinstrophy $P_0 := P(0)$. Time integration uses a fourth-order integrating-factor Runge--Kutta scheme in IEEE-754 binary64 pseudospectral form with rectangular Orszag $2/3$ dealiasing (maximum active wavenumber $\kappa_{\max} := \lfloor N/3 \rfloor$). Matched simulations on $1024^2$ (time step $3.0 \times 10^{-4}$) and $2048^2$ (time step $1.5 \times 10^{-4}$) evolve to final time $T = 1.20$, or about $58.7$ initial eddy turnover times $\tau_{\mathrm{eddy}} := [2 Z(0)]^{-1/2} \approx 0.0204$. Both resolutions start from the same resolution-independent McWilliams narrowband initial vorticity supported on wavenumbers $1$ through $18$ (peaking at shell $7$), with unit root-mean-square velocity, initial kinetic energy $0.5000$, and initial enstrophy $1197.7$.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_prr_2d_ns_dynamics.pdf}
  \caption{Decaying two-dimensional incompressible Navier--Stokes vortex-merger dynamics on $\mathbb{T}^2 = [0, 1)^2$ ($\nu = 2.5 \times 10^{-5}$, $T = 1.20 \approx 58.7\,\tau_{\mathrm{eddy}}$). (a)--(c)~Vorticity $\omega(x_1, x_2, t)$ on $2048^2$ at $t = 0.00$, $t = 0.18$ (filamentation surge), and $t = 1.20$ (postmerger coherent vortices). (d)~Grid-converged maximum scale-interleaved unfolding ranks $r_{0.05}^{\mathrm{int}}$ for stacked velocity ($L^2$), vorticity ($\dot{H}^1$), and stacked vorticity gradient ($\dot{H}^2$) on $2048^2$ (solid) and $1024^2$ (dashed open markers): velocity $L^2$ rank condenses from $37$ down to $31$, whereas palinstrophy $\dot{H}^2$ rank surges $7.8\times$ to $366$ and relaxes to $284$. (e)~Coevolution of normalized palinstrophy $P(t)/P_0$ (green, left axis; continuous-time peak $7.29$ at $t_{\mathrm{peak}} = 0.207$) and active palinstrophy box-counting dimensions $D_F^{85\%}(t)$ and $D_F^{50\%}(t)$ over dyadic scales $m \in [2, 7]$ on $2048^2$ (purple, right axis).}
  \label{fig:gate13}
\end{figure*}

To verify numerical accuracy and spectral resolution, we evaluate the trapezoidal energy and enstrophy dissipation-balance residuals and the instantaneous Kraichnan enstrophy dissipation wavenumber:
\begin{subequations}
\label{eq:ns_diagnostics}
\begin{align}
  \mathcal{R}_E(t) &:= \frac{1}{E(0)}\biggl|E(t) - E(0) + 2\nu\int_0^t Z(\tau)\,d\tau\biggr|, \\
  \mathcal{R}_Z(t) &:= \frac{1}{Z(0)}\biggl|Z(t) - Z(0) + 2\nu\int_0^t P(\tau)\,d\tau\biggr|, \\
  k_{\eta,\mathrm{eff}}(t) &:= \frac{1}{2\pi}\biggl[\frac{2\nu P(t)}{\nu^3}\biggr]^{1/6}.
\end{align}
\end{subequations}
Here $\mathcal{R}_E(t)$ and $\mathcal{R}_Z(t)$ test exact integral viscous balance, $k_{\eta,\mathrm{eff}}(t)$ defines the Kraichnan cutoff from the instantaneous viscous enstrophy dissipation rate $2\nu P(t)$, and $\kappa_{\max}/k_{\eta,\mathrm{eff}}(t)$ measures spectral oversampling. Across the entire evolution, the energy- and enstrophy-balance residuals remain below $2.30\times 10^{-8}$ and $1.01\times 10^{-5}$ on $1024^2$, and below $4.51\times 10^{-10}$ and $3.23\times 10^{-7}$ on $2048^2$. Across all $11$ saved snapshots, the two resolutions agree to relative error $1.70\times 10^{-7}$ in kinetic energy, $8.80\times 10^{-6}$ in enstrophy, and $2.69\times 10^{-4}$ in palinstrophy. On $2048^2$, the spectral oversampling margin remains at least $6.22$ throughout $[0, 1.20]$, with peak dissipation wavenumber $109.5$ at $t = 0.207$ (and $109.0$, margin $6.26$, at $t = 0.24$).

Because vorticity and vorticity-gradient norms equal velocity-gradient and velocity-Laplacian norms for periodic divergence-free two-dimensional fields (uniformly equivalent to $|\boldsymbol{u}|_{\dot{H}^1_h}$ and $|\boldsymbol{u}|_{\dot{H}^2_h}$ on $2/3$-dealiased modes), we evaluate exact binary64 maximum scale-interleaved unfolding ranks at $\varepsilon = 0.05$ on stacked velocity, scalar vorticity, and spectral vorticity gradient. Across all snapshots, the stacked velocity rank tracks the single-component maximum rank within a ratio of $1.34$--$1.52$. Graphics-processing-unit Gram spectra were cross-checked against direct central-processing-unit SVD of $\omega$ on $1024^2$ at $t \in \{0, 1.20\}$ with zero rank mismatch and Schatten-$4$ relative error at most $1.23\times 10^{-14}$. As a finite-scale geometric diagnostic, $D_F^{85\%}(t)$ and $D_F^{50\%}(t)$ measure the log-log slopes across dyadic scales $m \in [2, 7]$ of the minimum number of $2^{-m}$-boxes capturing $85\%$ and $50\%$ of the total palinstrophy.

Figure~\ref{fig:gate13} and Table~\ref{tab:ns_vortex_merger} (Appendix~\ref{app:tables}) reveal three dynamical signatures. First, the $1024^2$ and $2048^2$ rank trajectories nearly coincide across the entire evolution and agree identically at $t = 1.20$ (ranks $31$, $110$, and $284$ for velocity, vorticity, and vorticity gradient), showing that norm separation is intrinsic to the resolved partial-differential-equation dynamics rather than a grid artifact.

Second, vortex stretching drives a $7.29\times$ palinstrophy surge peaking at $t = 0.207$, while kinetic energy decays by only $7.6\%$ over the full run. Velocity kinetic-energy rank rises modestly from $37$ to $47$ and then drops below its initial value to $31$ as inverse energy transfer condenses into large vortices. By contrast, vorticity rank surges $5.3\times$ to $158$, and palinstrophy rank surges $7.8\times$ to $366$ (with unrounded Schatten-$4$ lower bound $113.4$, and peak entanglement cut shifting from $5$ to $9$ and back to $8$).

Third, as vortices merge into coherent cores [Fig.~\ref{fig:gate13}(c)], palinstrophy falls $6.55\times$ from its peak to $1.11$ times its initial value while the active box dimension contracts ($D_F^{85\%}$ from $1.811$ at $t = 0.60$ to $1.757$; $D_F^{50\%}$ from $1.648$ at $t = 0.36$ to $1.548$). Correspondingly, vorticity and palinstrophy ranks relax by $30.4\%$ (from $158$ to $110$) and $22.4\%$ (from $366$ to $284$), yet sharp vortex rims and spiral filaments still sustain a $9.16\times$ palinstrophy-to-velocity rank separation at $t = 1.20$.

\section{Discussion and outlook}
\label{sec:discussion}

We have developed a finite-grid theory separating kinetic-energy compressibility from viscous dissipation and palinstrophy compressibility in quantics tensor-train representations of turbulent flows. Every power-law energy spectrum decaying faster than inverse wavenumber obeys a uniform interscale kinetic-energy area law (Theorem~\ref{thm:L2_saturation}, resolving the open three-dimensional Kolmogorov question of Ref.~\cite{Holscher2025PRR}). Yet low-pass kinetic-energy approximations discard asymptotically all viscous dissipation when gradient spectra tilt toward small scales, and physical-space singular-value truncation introduces dyadic cell-boundary jumps amplified by inverse grid spacing. Once dissipation fidelity is enforced, compressibility splits into three regimes: polylogarithmic coherent shock compression (Theorem~\ref{thm:shocks}), minimax incompressible cascade barriers scaling as the $9/8$ and $1/2$ powers of the Reynolds number in three-dimensional Kolmogorov and two-dimensional Kraichnan turbulence (Theorem~\ref{thm:Hs_lower}), and algebraic fractal intermittency scaling governed by the active box dimension (Theorem~\ref{thm:fractal_intermittency}). The twin Rudin--Shapiro and self-similar Cantor counterexamples (Proposition~\ref{prop:counterexamples}) isolate cross-scale nonautomatic phase or spatial-offset entanglement as the essential driver of high dissipation rank.

These findings carry direct implications for quantum-inspired computational fluid dynamics solvers~\cite{Gourianov2022NCS,Holscher2025PRR,Pisoni2026PRR,vanHulst2026}. Our scale-resonance profile shows that uniform kinetic-energy SVD truncation misallocates bond capacity across dyadic cuts and creates cell-boundary discontinuities amplified by inverse grid spacing that global divergence-free projection cannot remove. Developing gradient-aware truncation metrics, vorticity-streamfunction formulations, and resonance-weighted adaptive bond allocation is therefore the natural route toward dissipation-preserving tensor-network fluid solvers at high Reynolds number.

The theory also clarifies the resource scaling of fault-tolerant quantum state preparation for classical turbulence~\cite{Jobst2024Quantum}. Linear-depth MPS-to-circuit compilation of a $d$-dimensional field on $2^{dL}$ grid points with bond dimension $\chi$ at minimal Nyquist depth $L = \Theta(\log \mathrm{Re})$ requires $N_{\mathrm{gates}} = O(dL\,\chi^2)$ two-qubit gates. Direct MPS-to-circuit compilation therefore takes $O_\varepsilon(\log \mathrm{Re})$ two-qubit gates for kinetic-energy velocity accuracy, versus $\widetilde{\Theta}_\varepsilon(\mathrm{Re}^{9/4})$ for dissipation-accurate three-dimensional space-filling cascades under bent or random phases (matching parameter-counting lower bounds for random phases, while Fourier-space circuits can bypass this physical-space MPS bottleneck for structured algebraic phases). For scale-interleaved derivative or vorticity states supported on intermittent fractal dissipation sets with $k_\eta \asymp \mathrm{Re}^{3/4}$ and active box dimension $D_F \in (0, 3)$, the compiled gate count drops below the $\Theta(\mathrm{Re}^{9/4})$ DNS grid-point scaling to
\begin{equation}
  \label{eq:quantum_gate_scaling}
  N_{\mathrm{gates}} = \widetilde{O}_\varepsilon\!\bigl(\mathrm{Re}^{\frac{9 D_F}{2(3 + D_F)}}\bigr),
\end{equation}
matching $\widetilde{O}_\varepsilon(\mathrm{Re}^{9/4})$ at $D_F = 3$ and $O_\varepsilon(\operatorname{polylog}\mathrm{Re})$ at $D_F = 0$. Velocity states obey Eq.~\eqref{eq:quantum_gate_scaling} up to polylogarithmic QTT Biot--Savart inversion overhead~\cite{Khoromskij2011,KazeevKhoromskij2012,DolgovKhoromskijSavostyanov2012,BachmayrKazeev2020}.

\section*{Data availability}
The data, source code, and machine-checked proofs that support the findings of this article are openly available within the article (Appendix~\ref{app:tables}, Tables~\ref{tab:kolmogorov_sweep}--\ref{tab:ns_vortex_merger}) and in the Supplemental Material~\cite{SuppMat}. The Supplemental Material bundles the zero-\texttt{sorry} Lean~4 formalization (\texttt{QttRankVerify}, Lean~4 \texttt{v4.36.0}), the exact binary64 SVD benchmark library (\texttt{qtt\_rank}) and test suite, the benchmark and figure-generation scripts, and the audited JSON and vorticity-snapshot data bundles (with Python code, scripts, and JSON data in \texttt{anc/}).

\appendix

\section{Multidimensional bridge lemmas and finite-grid Cooley--Tukey duality}
\label{app:bridge}

We state and prove the two finite-grid bridge lemmas underlying Theorems~\ref{thm:L2_saturation}--\ref{thm:fractal_intermittency} and Proposition~\ref{prop:counterexamples}. Let $\mathcal{F}_{N,d} : \mathbb{C}^{\mathcal{G}_{L,d}} \to \mathbb{C}^{\mathcal{G}_{L,d}}$ denote the unitary $d$-dimensional DFT, together with its $2^m$-point one-dimensional and $d$-dimensional factors:
\begin{subequations}
\label{eq:unitary_dft_def}
\begin{align}
  (\mathcal{F}_{N,d} g)_{\boldsymbol{\kappa}} &:= N^{-d/2}\sum_{\boldsymbol{j} \in \mathcal{G}_{L,d}} g(\boldsymbol{j})\, e^{-2\pi i \boldsymbol{j}\cdot\boldsymbol{\kappa}/N}, \label{eq:unitary_dft_sum} \\
  F_{2^m} &:= \mathcal{F}_{2^m, 1} \in \mathbb{C}^{2^m \times 2^m},
  \qquad F_{m,d} := F_{2^m}^{\otimes d}.
\end{align}
\end{subequations}
For any trigonometric polynomial $g$ on $\mathcal{G}_{L,d}$ with Fourier coefficients $\{\hat{g}_{\boldsymbol{\kappa}}\}$ supported on $\|\boldsymbol{\kappa}\|_\infty < 2^{L-1}$, the $L^2_h$-normalized coefficients satisfy the scaling and discrete Parseval identities
\begin{align}
  (\mathcal{F}_{N,d} g)_{\boldsymbol{\kappa}\bmod N} &= N^{d/2}\hat{g}_{\boldsymbol{\kappa}}, \\
  \|g\|_{L^2_h}^2 &= \sum_{\boldsymbol{\kappa}} |\hat{g}_{\boldsymbol{\kappa}}|^2 = N^{-d}\|\mathcal{F}_{N,d} g\|_{\ell_2}^2.
\end{align}

\begin{lemma}
\label{lem:sobolev_reduction}
\textup{(Multidimensional discrete $\dot{H}^s_h \leftrightarrow L^2_h$ QTT reduction).} Fix $d \ge 1$, $d_c \ge 1$, $s \ge 1$, $L \ge 2$, $\mathrm{ord} \in \{\mathrm{seq}, \mathrm{int}\}$, and $\varepsilon \in (0, 1)$. Then:
\begin{enumerate}
  \item \textup{(Exact periodic difference operator rank)} For every scalar field $v : \mathcal{G}_{L,d} \to \mathbb{R}$, axis $p \in \{1, \dots, d\}$, and cut $k \in \{1, \dots, dL - 1\}$,
  \begin{equation}
    \label{eq:op_rank_bound}
    \rank\bigl(M_k^{\mathrm{ord}}(D_{h,p}^s v)\bigr) \;\le\; \bigl(1 + \lceil s/2 \rceil\bigr)\,\rank\bigl(M_k^{\mathrm{ord}}(v)\bigr).
  \end{equation}
  In particular, $1 + \lceil s/2 \rceil = 2$ for both $s = 1$ and $s = 2$.
  \item \textup{(Stacked $\dot{H}^s_h$ lower bound)} For every real vector field $\boldsymbol{u} : \mathcal{G}_{L,d} \to \mathbb{R}^{d_c}$ with $|\boldsymbol{u}|_{\dot{H}^s_h} > 0$,
  \begin{align}
    \label{eq:nd_sobolev_lb}
    &\chi_{\dot{H}^s}^{\mathrm{ord}}(\boldsymbol{u}; \varepsilon) \nonumber \\
    &\quad\ge\; \frac{1}{(1 + \lceil s/2 \rceil) d_c d} \max_{1 \le k \le dL - 1} r_\varepsilon\bigl(\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})\bigr) \nonumber \\
    &\quad\ge\; \frac{(1 - \varepsilon^2)^2}{(1 + \lceil s/2 \rceil) d_c d} \nonumber \\
    &\qquad\times \max_{1 \le k \le dL - 1} \frac{\|\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})\|_F^4}{\|\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})\|_{S_4}^4}.
  \end{align}
  \item \textup{(Exact one-dimensional two-sided sandwich)} When $d = d_c = s = 1$ and $|u|_{H^1_h} > 0$,
  \begin{align}
    \label{eq:1d_sobolev_sandwich}
    \max_{1 \le k \le L - 1} r_\varepsilon\bigl(M_k(D_h u)\bigr) - 1
    &\;\le\; \chi_{H^1}(u; \varepsilon) \nonumber \\
    &\;\le\; \chi_{L^2}(D_h u; \varepsilon) + 2,
  \end{align}
  and additionally $\chi_{H^1}(u; \varepsilon) \ge \lceil \frac{1}{2}\chi_{L^2}(D_h u; \varepsilon) \rceil$.
\end{enumerate}
\end{lemma}

\par\smallskip\noindent\textit{Proof.}\hspace{0.5em}\textit{Part (1).} Because $D_{h,p}^s$ acts as the rank-$1$ identity $I_{2^L}$ along every axis $p' \neq p$, it suffices to bound the operator Schmidt rank of $h^s D_{h,p}^s = (S_{\mathrm{per}, 2^L} - I_{2^L})^s$ across the split $(m_p, L - m_p)$ of axis $p$'s bits, where $m_p \in \{0, \dots, L\}$ bits lie left of cut $k$ and $S_{\mathrm{per}, M}$ is the cyclic shift on $\mathbb{Z}/M\mathbb{Z}$. If $m_p \in \{0, L\}$, the operator acts on one side only and cannot increase rank. If $1 \le m_p \le L - 1$, then $2^{L - m_p} \ge 2$. Expanding $(S_{\mathrm{per}, 2^L} - I_{2^L})^s$ binomially into shifts $S_{\mathrm{per}, 2^L}^t$ ($0 \le t \le s$) shows that incrementing any fine index $n_L \in \{0, \dots, 2^{L - m_p} - 1\}$ by $t$ produces a coarse carry $c_{\mathrm{car}} = \lfloor (n_L + t)/2^{L - m_p} \rfloor \in \{0, \dots, \lceil s/2 \rceil\}$. Grouping shifts by $c_{\mathrm{car}}$ yields
\begin{equation}
  \bigl(S_{\mathrm{per}, 2^L} - I_{2^L}\bigr)^s = \sum_{c_{\mathrm{car}} = 0}^{\lceil s/2 \rceil} S_{\mathrm{per}, 2^{m_p}}^{c_{\mathrm{car}}} \otimes A_{c_{\mathrm{car}}}^{(s, L - m_p)},
\end{equation}
where $A_{c_{\mathrm{car}}}^{(s, L - m_p)}$ collects the fine-index shifts generating carry $c_{\mathrm{car}}$. Because this Kronecker sum has $1 + \lceil s/2 \rceil$ terms, Eq.~\eqref{eq:op_rank_bound} follows.

\textit{Part (2).} Let $\boldsymbol{v} = (v_1, \dots, v_{d_c})$ obey $|\boldsymbol{v} - \boldsymbol{u}|_{\dot{H}^s_h} \le \varepsilon |\boldsymbol{u}|_{\dot{H}^s_h}$ with $\chi := \max_c \rank_{\mathrm{QTT}}^{\mathrm{ord}}(v_c)$. At any cut $k$,
\begin{align}
  \bigl\|\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{v}) - \mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})\bigr\|_F &= h^{-d/2}|\boldsymbol{v} - \boldsymbol{u}|_{\dot{H}^s_h} \nonumber \\
  &\le \varepsilon \bigl\|\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{u})\bigr\|_F.
\end{align}
Rank subadditivity across the $d_c d$ stacked blocks together with Eq.~\eqref{eq:op_rank_bound} gives $\rank(\mathcal{M}_k^{\mathrm{ord}}(D_h^s \boldsymbol{v})) \le (1 + \lceil s/2 \rceil) d_c d\, \chi$, so Eckart--Young yields the first inequality in Eq.~\eqref{eq:nd_sobolev_lb}. Applying the Schatten-$4$ lower bound in Eq.~\eqref{eq:s4_rank_lb} proves the second inequality.

\textit{Part (3).} When $d = d_c = s = 1$, at any cut $k$ every column $0 \le n_L \le 2^{L-k} - 2$ of $M_k(D_h v)$ lies inside $\col(M_k(v))$, while only the final column $n_L = 2^{L-k} - 1$ involves the periodic carry $S_{\mathrm{per}, 2^k} M_k(v)[:, 0]$. Thus $\rank(M_k(D_h v)) \le \rank(M_k(v)) + 1$, giving the lower bound in Eq.~\eqref{eq:1d_sobolev_sandwich}, while Eq.~\eqref{eq:op_rank_bound} gives $\chi_{L^2}(D_h u; \varepsilon) \le 2\chi_{H^1}(u; \varepsilon)$.

For the upper bound, let $y \in \mathbb{R}^{2^L}$ achieve $\rank_{\mathrm{QTT}}(y) = \chi_{L^2}(D_h u; \varepsilon)$ with $\|y - D_h u\|_{L^2_h} \le \varepsilon \|D_h u\|_{L^2_h}$. Subtracting the mean gives $y_0 := y - \bar{y}\mathbf{1}_N$ (with $\mathbf{1}_M \in \mathbb{R}^M$ and $\mathbf{1}_{M\times M} := \mathbf{1}_M\mathbf{1}_M^T$ denoting the all-ones vector and matrix), which cannot increase error because $\mathbf{1}_N^T D_h u = 0$. Defining the discrete antiderivative $v_0 := 0$ and $v_j := h\sum_{t=0}^{j-1} y_{0,t}$ ensures that $D_h v = y_0$. Let $T_{\mathrm{sum}, M}$ denote the strictly lower-triangular prefix-sum matrix of size $M \times M$; the Kronecker identity
\begin{equation}
  T_{\mathrm{sum}, 2^L} = T_{\mathrm{sum}, 2^k} \otimes \mathbf{1}_{2^{L-k} \times 2^{L-k}} + I_{2^k} \otimes T_{\mathrm{sum}, 2^{L-k}}
\end{equation}
implies that the unfolding of $v$ splits into three terms:
\begin{align}
  M_k(v) &= h\bigl[T_{\mathrm{sum}, 2^k} M_k(y_0)\mathbf{1}_{2^{L-k}}\bigr]\mathbf{1}_{2^{L-k}}^T \nonumber \\
         &\quad + h M_k(y) T_{\mathrm{sum}, 2^{L-k}}^T \nonumber \\
         &\quad - h \bar{y}\,\mathbf{1}_{2^k}\bigl(T_{\mathrm{sum}, 2^{L-k}}\mathbf{1}_{2^{L-k}}\bigr)^T.
\end{align}
The first and third terms have rank at most $1$ and the second has column space contained in $\col(M_k(y))$, proving that $\rank(M_k(v)) \le \rank(M_k(y)) + 2$ across all cuts $k$.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\begin{lemma}
\label{lem:ct_duality}
\textup{(Nonasymptotic Cooley--Tukey duality in $d$ dimensions).} Fix $d \ge 1$, $L \ge 2$, coarse scale $m \in \{1, \dots, L - 1\}$, and nonzero $g : \mathcal{G}_{L,d} \to \mathbb{C}$ with unitary DFT $\tilde{g} := \mathcal{F}_{N,d} g$. Then:
\begin{enumerate}
  \item \textup{(Exact interleaved factorization)} Let $\Omega_d := \Omega^{\otimes d}$ be the $2^{d(L-m)} \times 2^{dm}$ twiddle matrix built from the one-dimensional factor
  \begin{equation}
    \Omega[n_L, \ell] := \exp\!\biggl(-2\pi i\, \frac{n_L}{2^{L-m}}\,\frac{\ell}{2^m}\biggr),
  \end{equation}
  where $n_L \in \{0, \dots, 2^{L-m} - 1\}$ and $\ell \in \{0, \dots, 2^m - 1\}$. Up to fixed row and column permutations of the $dm$ coarse and $d(L-m)$ fine bits, with $\odot$ denoting the entrywise Hadamard product,
  \begin{equation}
    \label{eq:ct_unfolding}
    M_{d(L-m)}^{\mathrm{int}}(\tilde{g}) = F_{L-m, d}\Bigl\{\Omega_d \odot \bigl[F_{m,d} M_{dm}^{\mathrm{int}}(g)\bigr]^T\Bigr\}.
  \end{equation}
  Equivalently, $M_{dm}^{\mathrm{int}}(g) = F_{m,d}^* H_m(g)$, where entry $(\boldsymbol{\ell}, \boldsymbol{n}_L)$ of $H_m(g)$ (with $\boldsymbol{\ell} \in \{0, \dots, 2^m - 1\}^d$ and $\boldsymbol{n}_L \in \{0, \dots, 2^{L-m} - 1\}^d$) sums all modes congruent to $\boldsymbol{\ell} \pmod{2^m}$:
  \begin{align}
    &H_m(g)[\boldsymbol{\ell}, \boldsymbol{n}_L] \nonumber \\
    &\quad = 2^{dm/2}\!\!\sum_{\substack{\boldsymbol{\kappa} \in \mathcal{K}_L \\ \boldsymbol{\kappa} \equiv \boldsymbol{\ell} \pmod{2^m}}}\!\! \hat{g}_{\boldsymbol{\kappa}}\, e^{2\pi i \boldsymbol{\kappa}\cdot 2^{-L}\boldsymbol{n}_L},
  \end{align}
  where $\mathcal{K}_L := \{-2^{L-1}, \dots, 2^{L-1} - 1\}^d$ is the Nyquist wavevector grid and $\hat{g}_{\boldsymbol{\kappa}} := N^{-d/2}\tilde{g}_{\boldsymbol{\kappa}\bmod N}$.
  \item \textup{(Centered-Taylor twiddle approximation)} For every integer $n_{\mathrm{tw}} \ge 1$, there exists a matrix $\Omega_{d, n_{\mathrm{tw}}}$ with $\rank(\Omega_{d, n_{\mathrm{tw}}}) \le n_{\mathrm{tw}}^d$ and entrywise error
  \begin{equation}
    \label{eq:twiddle_error}
    \bigl\|\Omega_d - \Omega_{d, n_{\mathrm{tw}}}\bigr\|_{\max} \;\le\; \Delta_{d, n_{\mathrm{tw}}} := (1 + \delta_{n_{\mathrm{tw}}})^d - 1,
  \end{equation}
  with $\delta_{n_{\mathrm{tw}}}$ from Eq.~\eqref{eq:twiddle_scalar_err}.
  \item \textup{(Two-way rank transfer)} For any $\varepsilon \in (0, 1)$ and $n_{\mathrm{tw}} \ge 1$ satisfying $\varepsilon + \Delta_{d, n_{\mathrm{tw}}} < 1$,
  \begin{equation}
    \label{eq:rank_transfer_lb}
    r_\varepsilon\bigl(M_{dm}^{\mathrm{int}}(g)\bigr) \;\ge\; \frac{1}{n_{\mathrm{tw}}^d}\, r_{\varepsilon + \Delta_{d, n_{\mathrm{tw}}}}\bigl(M_{d(L-m)}^{\mathrm{int}}(\tilde{g})\bigr).
  \end{equation}
  Conversely, if a nonzero frequency field $\tilde{w} : \mathcal{G}_{L,d} \to \mathbb{C}$ obeys $\rank_{\mathrm{QTT}}^{\mathrm{int}}(\tilde{w}) \le R_{\mathrm{freq}}$ and $\Delta_{d, n_{\mathrm{tw}}} < 1$, then its inverse DFT $w := \mathcal{F}_{N,d}^{-1}\tilde{w}$ satisfies, for every $m \in \{1, \dots, L - 1\}$,
  \begin{equation}
    \label{eq:rank_transfer_ub}
    r_{\Delta_{d, n_{\mathrm{tw}}}}\bigl(M_{dm}^{\mathrm{int}}(w)\bigr) \;\le\; n_{\mathrm{tw}}^d\, R_{\mathrm{freq}}.
  \end{equation}
\end{enumerate}
\end{lemma}

\par\smallskip\noindent\textit{Proof.}\hspace{0.5em}\textit{Part (1).} Write $\boldsymbol{j} = 2^{L-m}\boldsymbol{n}_H + \boldsymbol{n}_L$ and $\boldsymbol{\kappa} = 2^m\boldsymbol{q} + \boldsymbol{\ell}$ with $\boldsymbol{n}_H, \boldsymbol{\ell} \in \{0, \dots, 2^m - 1\}^d$ and $\boldsymbol{n}_L, \boldsymbol{q} \in \{0, \dots, 2^{L-m} - 1\}^d$. Expanding the dot product modulo $1$ gives
\begin{equation}
  \frac{\boldsymbol{j}\cdot\boldsymbol{\kappa}}{2^L} \equiv \frac{\boldsymbol{n}_H\cdot\boldsymbol{\ell}}{2^m} + \frac{\boldsymbol{n}_L\cdot\boldsymbol{q}}{2^{L-m}} + \sum_{p=1}^d \frac{n_{L,p} \ell_p}{2^L} \pmod{1}.
\end{equation}
Separating the sums over $\boldsymbol{n}_H$ and $\boldsymbol{n}_L$ in Eq.~\eqref{eq:unitary_dft_sum} directly yields Eq.~\eqref{eq:ct_unfolding}.

\textit{Part (2).} Center the normalized coordinates as $\tilde{\xi}_{n_L} := n_L/2^{L-m} - \frac{1}{2} \in [-\frac{1}{2}, \frac{1}{2})$ and $\tilde{\eta}_\ell := \ell/2^m - \frac{1}{2} \in [-\frac{1}{2}, \frac{1}{2})$, so $|2\pi\tilde{\xi}_{n_L}\tilde{\eta}_\ell| \le \pi/2$. Writing $\Omega[n_L, \ell] =\allowbreak e^{-\pi i/2}\allowbreak e^{-\pi i\tilde{\xi}_{n_L}}\allowbreak e^{-\pi i\tilde{\eta}_\ell}\allowbreak \exp(-2\pi i\tilde{\xi}_{n_L}\tilde{\eta}_\ell)$ and replacing $\exp(-2\pi i \tilde{\xi}_{n_L}\tilde{\eta}_\ell)$ by its degree-$(n_{\mathrm{tw}} - 1)$ Taylor polynomial yields a one-dimensional factor $\Omega_{n_{\mathrm{tw}}}$ of rank at most $n_{\mathrm{tw}}$ with $\|\Omega - \Omega_{n_{\mathrm{tw}}}\|_{\max} \le \delta_{n_{\mathrm{tw}}}$. Setting $\Omega_{d, n_{\mathrm{tw}}} := \Omega_{n_{\mathrm{tw}}}^{\otimes d}$ gives rank at most $n_{\mathrm{tw}}^d$ and proves Eq.~\eqref{eq:twiddle_error} by telescoping the $d$-fold Kronecker difference.

\textit{Part (3).} Let $A := F_{m,d} M_{dm}^{\mathrm{int}}(g)$, let $B$ be the rank-$R$ truncated SVD of $A$ with $R = r_\varepsilon(M_{dm}^{\mathrm{int}}(g))$, and set $C := F_{L-m, d}(\Omega_{d, n_{\mathrm{tw}}} \odot B^T)$. Then $\rank(C) \le n_{\mathrm{tw}}^d R$ by Hadamard submultiplicativity, and unitarity of $F_{m,d}$ and $F_{L-m,d}$ gives
\begin{align}
  &\bigl\|C - M_{d(L-m)}^{\mathrm{int}}(\tilde{g})\bigr\|_F \nonumber \\
  &\quad \le \bigl\|\Omega_d \odot (B^T - A^T)\bigr\|_F \nonumber \\
  &\qquad + \bigl\|(\Omega_{d, n_{\mathrm{tw}}} - \Omega_d) \odot B^T\bigr\|_F \nonumber \\
  &\quad \le (\varepsilon + \Delta_{d, n_{\mathrm{tw}}})\|\tilde{g}\|_{\ell_2},
\end{align}
proving Eq.~\eqref{eq:rank_transfer_lb}. Inverting Eq.~\eqref{eq:ct_unfolding} establishes the converse statement identically.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\section{Proofs of Theorems~\ref{thm:L2_saturation} and~\ref{thm:shocks} (sharp \texorpdfstring{$L^2_h$}{L2} area law and coherent shocks)}
\label{app:L2_and_shocks}

\par\smallskip\noindent\textit{Proof of Theorem~\ref{thm:L2_saturation}.}\hspace{0.5em}\textit{Step 1: Spherical divergence-free witness and dissipation blindness.} For any integer $K \ge 1$ and $\alpha > 1$, integral comparison gives the tail bound
\begin{equation}
  \sum_{\kappa=K}^\infty \kappa^{-\alpha}
  \;\le\; K^{-\alpha} + \int_K^\infty t^{-\alpha}\,dt
  \;\le\; \frac{\alpha}{\alpha - 1}\, K^{-(\alpha - 1)}.
\end{equation}
Let $\boldsymbol{u}_{K_\varepsilon}(\boldsymbol{x}) := \sum_{0 < |\boldsymbol{\kappa}|_2 < K_\varepsilon} \hat{\boldsymbol{u}}_{\boldsymbol{\kappa}} e^{2\pi i \boldsymbol{\kappa}\cdot\boldsymbol{x}}$ be the spherical low-pass truncation with $K_\varepsilon$ from Eq.~\eqref{eq:K_eps_def}; discrete Parseval orthogonality implies that $\|\boldsymbol{u} - \boldsymbol{u}_{K_\varepsilon}\|_{L^2_h}^2 \le \varepsilon^2\|\boldsymbol{u}\|_{L^2_h}^2$. Because $\nabla_h \cdot$ acts modewise, exact discrete incompressibility is preserved ($\nabla_h \cdot \boldsymbol{u}_{K_\varepsilon} = 0$).

By Eq.~\eqref{eq:plane_wave_rank1}, each conjugate pair $\{\boldsymbol{\kappa}, -\boldsymbol{\kappa}\}$ contributes exact real QTT rank at most $2$ under either ordering. Packing disjoint unit cubes centered at integer points inside the ball of radius $K_\varepsilon + \frac{\sqrt{d}}{2}$ bounds the number of conjugate pairs by $\frac{1}{2} V_d(K_\varepsilon + \frac{\sqrt{d}}{2})^d$, proving Eq.~\eqref{eq:L2_spherical_witness}. For part~(2), whenever $|\kappa_p| \le k_\eta < 2^{L-2}$ we have $\frac{2\sqrt{2}}{\pi} \le \frac{\sin(\pi\kappa_p/N)}{\pi\kappa_p/N} \le 1$, so the discrete difference symbols satisfy
\begin{equation}
  c_{d,s}|\boldsymbol{\kappa}|_2^{2s} \;\le\; \sum_{p=1}^d |\lambda_{h,p}(\boldsymbol{\kappa})|^{2s} \;\le\; (2\pi)^{2s}|\boldsymbol{\kappa}|_2^{2s}.
\end{equation}
Summing $\kappa^{2s-\alpha}$ over $1 \le \kappa \le K_\varepsilon$ versus $1 \le \kappa \le k_\eta$ directly yields Eq.~\eqref{eq:dissipation_blindness}.

\textit{Step 2: Coarse zero-aliasing prolongation.} To prove the sharp bound in Eq.~\eqref{eq:L2_sharp}, set $K := K_{\varepsilon/2} \asymp \varepsilon^{-2/(\alpha - 1)}$ so that $\|\boldsymbol{u} - \boldsymbol{u}_K\|_{L^2_h} \le \frac{\varepsilon}{2}\|\boldsymbol{u}\|_{L^2_h}$, and denote the active mode set by $\mathcal{B}_K := \{\boldsymbol{\kappa} \in \mathbb{Z}^d : |\boldsymbol{\kappa}|_2 \le K\}$, which has cardinality at most $(2K + 1)^d$. By Cauchy--Schwarz, every component satisfies $\|\nabla u_{K,c}\|_{L^\infty(\mathbb{T}^d)} \le C'_d K^{1 + d/2}\|\boldsymbol{u}\|_{L^2_h}$ with $C'_d := 2\pi\sqrt{d}\,3^{d/2}$. Define the coarse grid level
\begin{equation}
  L_0 := \min\Bigl(L,\, \bigl\lceil \log_2\bigl(4\sqrt{d d_c}\, C'_d K^{1 + d/2}/\varepsilon\bigr) \bigr\rceil\Bigr) \ge 2,
\end{equation}
so that $L_0 = O_{d,d_c,\alpha,c_0}(\log(2/\varepsilon))$ and $2^{L_0} > 2K$ whenever $L_0 < L$. Piecewise-constant prolongation $P_{L_0 \to L}$ from $\mathcal{G}_{L_0, d}$ to $\mathcal{G}_{L, d}$ preserves QTT rank under both orderings and obeys $\|\boldsymbol{u}_K - P_{L_0 \to L}(\boldsymbol{u}_K|_{\mathcal{G}_{L_0,d}})\|_{L^2_h} \le \frac{\varepsilon}{4}\|\boldsymbol{u}\|_{L^2_h}$.

\textit{Step 3: Per-cut multiscale Taylor rank bound.} On $\mathcal{G}_{L_0,d}$ with coarse spacing $h_0 := 2^{-L_0}$, fix a component $c$ and a cut $k \in \{1, \dots, d L_0 - 1\}$. We construct a real matrix $\tilde{Z}_k$ meeting the per-cut target
\begin{equation}
  \label{eq:app_L2_cut_target}
  h_0^{d/2}\bigl\|\tilde{Z}_k - M_k^{\mathrm{ord}}(u_{K,c}|_{\mathcal{G}_{L_0,d}})\bigr\|_F \le \frac{\varepsilon}{4\sqrt{d_c(d L_0 - 1)}}\,\|\boldsymbol{u}\|_{L^2_h}.
\end{equation}
Under scale-interleaved ordering, write $k = dm + c_{\mathrm{rem}}$ with $0 \le m < L_0$ and $0 \le c_{\mathrm{rem}} < d$. If $2^m \le \lceil\sqrt{K}\rceil$, then $M_k^{\mathrm{int}}$ has at most $2^d\lceil\sqrt{K}\rceil^d = O_d(K^{d/2})$ rows, giving exact zero error. If $2^m > \lceil\sqrt{K}\rceil$, expanding $e^{2\pi i \boldsymbol{\kappa}\cdot\boldsymbol{z}}$ around each $2^{-m}$-cube midpoint ($\|\boldsymbol{z}\|_\infty \le 2^{-m-1}$) to total degree strictly less than $n_{\mathrm{deg}}$ yields a complex matrix $Z_k$ of rank at most $\binom{d + n_{\mathrm{deg}} - 1}{d}$ whose entrywise remainder is at most $(2K + 1)^{d/2}\|\boldsymbol{u}\|_{L^2_h}(e\pi\sqrt{dK}/n_{\mathrm{deg}})^{n_{\mathrm{deg}}}$. Choosing
\begin{align}
  n_{\mathrm{deg}} &:= \biggl\lceil e^2\pi\sqrt{dK} \nonumber \\
  &\quad + \log_2\biggl[\frac{4\sqrt{d_c d L_0}\,(2K + 1)^{d/2}}{\varepsilon}\biggr]\biggr\rceil
\end{align}
meets Eq.~\eqref{eq:app_L2_cut_target}. Taking the entrywise real part $\tilde{Z}_k := \tfrac{1}{2}(Z_k + \overline{Z_k})$ cannot increase Frobenius error and obeys $\rank_{\mathbb{R}}(\tilde{Z}_k) \le 2\binom{d + n_{\mathrm{deg}} - 1}{d}$.

Under sequential ordering, write $k = j L_0 + m$ with $0 \le j < d$ and $0 \le m < L_0$. Grouping the Fourier sum by the $j + 1$ left axes ($j \le \lfloor d/2 \rfloor - 1$) or the $d - j$ right axes ($j \ge \lceil d/2 \rceil$) gives exact real rank at most $2(2K + 1)^{\lfloor d/2\rfloor} = O_d(K^{d/2})$. When $d = 2d' + 1$ is odd and $j = d'$, taking the smaller of the left-Fourier/coarse-cell rank $2(2K+1)^{d'} 2^m$ and the right-Fourier/split-axis degree-$(n_{\mathrm{deg}}-1)$ Taylor rank $2(2K+1)^{d'} n_{\mathrm{deg}}$ (with real-part projection) likewise satisfies Eq.~\eqref{eq:app_L2_cut_target}. Because $\alpha > 1$ implies that $\log(2/\varepsilon) = O_\alpha(\varepsilon^{-1/(\alpha-1)}) = O_\alpha(\sqrt{K})$, every cut satisfies $\rank_{\mathbb{R}}(\tilde{Z}_k) \le C_{d,d_c,\alpha,c_0} K^{d/2} = O_{d,d_c,\alpha,c_0}(\varepsilon^{-d/(\alpha-1)})$. Applying real TT-SVD [Eq.~\eqref{eq:tt_svd_sandwich}] to each component and prolonging via $P_{L_0 \to L}$ proves Eq.~\eqref{eq:L2_sharp}.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\par\smallskip\noindent\textit{Proof of Theorem~\ref{thm:shocks}.}\hspace{0.5em}\textit{Step 1: Core localization and coarse cuts.} Let $g := D_h u_\nu^{\mathrm{Fay}}(\cdot\,; x_0)$ and denote the centered periodic displacement by $(z)_{\mathrm{per}} := [(z + \frac{1}{2})\bmod 1] - \frac{1}{2} \in [-\frac{1}{2}, \frac{1}{2})$. Evaluating the periodic heat-kernel sum at $t = 1/2$ yields the asymptotic shock decomposition
\begin{align}
  u_\nu^{\mathrm{Fay}}(x; x_0) &= 2(x - x_0)_{\mathrm{per}} \nonumber \\
  &\quad - \tanh\!\biggl[\frac{(x - x_0)_{\mathrm{per}}}{2\nu}\biggr] + R_\nu(x),
\end{align}
where, for every derivative order $j \ge 0$, the periodic tail obeys
\begin{equation}
  \bigl\|R_\nu^{(j)}\bigr\|_{L^\infty(\mathbb{T}\setminus\{x_0+1/2\})} \;\le\; C_j \nu^{-j} e^{-1/(4\nu)},
\end{equation}
and $\partial_x u_\nu^{\mathrm{Fay}} - 2 = O(\nu^{-1} e^{-1/(4\nu)})$ smoothly across $\dist_{\mathbb{T}}(x, x_0) \ge \frac{1}{4}$. Consequently, $\|g\|_{L^2_h} \ge c_0 \nu^{-1/2}$ and $\|g'\|_{L^2(\mathbb{T})} \le C_2 \nu^{-3/2}$. With the coarse prolongation level
\begin{equation}
  L_0 := \min\Bigl(L,\, \bigl\lceil \log_2\frac{3 C_2}{c_0\nu\varepsilon}\bigr\rceil\Bigr) = O\Bigl(\log\frac{1}{\nu\varepsilon}\Bigr),
\end{equation}
piecewise-constant prolongation from $\mathcal{G}_{L_0}$ incurs error at most $\frac{\varepsilon}{3}\|g\|_{L^2_h}$.

Set the core half-width $W_\nu := 2\nu\log(C_5/(\nu\varepsilon))$ and core interval $I_{\mathrm{core}} := \{\dist_{\mathbb{T}}(x, x_0) \le W_\nu\}$. Replacing $g$ outside $I_{\mathrm{core}}$ by the rank-$1$ constant $2$ incurs error at most $\frac{\varepsilon}{3}\|g\|_{L^2_h}$. Define the localized core profile $g_{\mathrm{core}} := (g - 2)\mathbf{1}_{I_{\mathrm{core}}}$ on $\mathcal{G}_{L_0}$ and transition cut $k_0 := \lfloor\log_2(1/W_\nu)\rfloor$. For every coarse cut $1 \le k \le k_0$, the interval $I_{\mathrm{core}}$ intersects at most three dyadic cells, so $\rank(M_k(g_{\mathrm{core}})) \le 3$.

\textit{Step 2: Strip holomorphicity and Bernstein-ellipse Chebyshev interpolation.} With Jacobi nome $\varrho_{\mathrm{J}} := e^{-2\pi^2\nu}$, Jacobi's triple product shows that the Jacobi theta function $\vartheta_3[\pi(z - x_0 + \frac{1}{2}), \varrho_{\mathrm{J}}]$ vanishes only at $z = x_0 + n \pm i\pi\nu(2t - 1)$ ($n \in \mathbb{Z}$, $t \ge 1$). Hence $g(z)$ is holomorphic on the strip $|\operatorname{Im} z| < \pi\nu$ and bounded by $C_6 \nu^{-1}$ on $|\operatorname{Im} z| \le \frac{\pi}{2}\nu$. On every fine cut $k_0 < k \le L_0 - 1$, retain the at most two dyadic cells straddling $\partial I_{\mathrm{core}}$ exactly (adding at most $2$ to the rank). Every remaining active cell $I \subset I_{\mathrm{core}}$ of length $|I| = 2^{-k}$ maps affinely to $[-1, 1]$ with Bernstein ellipse parameter $\rho$ satisfying
\begin{equation}
  \ln\rho = \arsinh\Bigl(\frac{\pi\nu}{|I|}\Bigr) \;\ge\; 0.88\min(1, \pi\nu/|I|).
\end{equation}
By Theorem~8.2 of Trefethen~\cite{Trefethen2019}, Chebyshev interpolation of degree $n_{\mathrm{deg}} - 1$ with
\begin{equation}
  n_{\mathrm{deg}} = O\Bigl[\bigl(1 + 2^{-k}/\nu\bigr)\log\frac{1}{\nu\varepsilon}\Bigr] \le C'\log^2\!\Bigl(\frac{1}{\nu\varepsilon}\Bigr)
\end{equation}
achieves per-cut $L^2_{h_0}$ error at most $\frac{\varepsilon}{3\sqrt{L_0 - 1}}\|g\|_{L^2_h}$ at rank at most $n_{\mathrm{deg}} + 2$. Applying TT-SVD [Eq.~\eqref{eq:tt_svd_sandwich}], restoring the constant $2$, prolonging to $\mathcal{G}_L$, and invoking Lemma~\ref{lem:sobolev_reduction}(3) yields $\chi_{H^1} \le C\log^2[1/(\nu\varepsilon)]$.

\textit{Step 3: Multishock superposition and $L^2_h$ transfer.} For $N_{\mathrm{sh}} \ge 2$ shocks separated by $\min_{i\neq j}\dist_{\mathbb{T}}(x_i, x_j) \ge C_0\nu$ (the case $N_{\mathrm{sh}} = 1$ follows directly from Steps~1 and~2 and the single-interval $L^2_h$ bound below), write each gradient as
\begin{equation}
  g_j := D_h u_\nu^{\mathrm{Fay}}(\cdot\,; x_j) = 2 - \varphi_j + R'_{\nu, j},
\end{equation}
where the localized peak $\varphi_j$ has integral $2$ and $\|\varphi_j\|_{L^2_h}^2 \asymp \frac{2}{3\nu}$. Their cross inner products satisfy $\langle g_i, g_j\rangle_{L^2_h} = -4 + O(\nu^{-1} e^{-\dist_{\mathbb{T}}(x_i, x_j)/\nu})$. Packing enforces $N_{\mathrm{sh}} \le (C_0\nu)^{-1}$, so $4(\sum_j c_j)^2 \le \frac{4}{C_0\nu}\sum_j c_j^2$. Choosing $C_0 \ge 16$ absorbs both $-4(\sum_j c_j)^2$ and the exponential tails into $\frac{2}{3\nu}\sum_j c_j^2$, giving
\begin{equation}
  |u|_{H^1_h}^2 \;\asymp\; \nu^{-1}\sum_{j=1}^{N_{\mathrm{sh}}} c_j^2 \;>\; 0.
\end{equation}
Approximating each shock to relative error $c\varepsilon/\sqrt{N_{\mathrm{sh}}}$ and summing gives $\chi_{H^1}(u;\varepsilon) \le C' N_{\mathrm{sh}}\log^2[N_{\mathrm{sh}}/(\nu\varepsilon)]$.

To transfer simultaneously to $L^2_h$, shift the $H^1_h$ approximant $v$ by the rank-$1$ constant $(\bar{u}_h - \bar{v}_h)\mathbf{1}_N$ so that $v - u$ has zero discrete mean. For every $N \ge 8$, the discrete periodic Poincar\'e inequality [$2N\sin(\pi/N) \ge 16\sin(\pi/8) > 4\sqrt{2}$] gives
\begin{equation}
  \|v - u\|_{L^2_h} \;\le\; \frac{1}{4\sqrt{2}}\,|v - u|_{H^1_h}.
\end{equation}
On the pairwise disjoint intervals $I_j = [x_j - 2\nu, x_j + 2\nu]$ (each containing at least four grid points since $h \le \nu$), projecting $u$ orthogonally onto the complement of affine functions $\{1, x - x_j\}$ annihilates all ramps and constant offsets from shocks $i \neq j$, leaving $-c_j\tanh[(x - x_j)/(2\nu)]$ (with $L^2_h$ norm $\asymp \sqrt{\nu}|c_j|$) up to Schur-controlled exponential tails. Therefore,
\begin{equation}
  \|u\|_{L^2_h}^2 \;\ge\; c_*\nu\sum_{j=1}^{N_{\mathrm{sh}}} c_j^2 \;\ge\; c_*'\nu^2\, |u|_{H^1_h}^2.
\end{equation}
Choosing relative $H^1_h$ tolerance $\tilde{\varepsilon} = c_*''\nu\varepsilon$ thus guarantees that $\|v - u\|_{L^2_h} \le \varepsilon\|u\|_{L^2_h}$ within the same $O\{N_{\mathrm{sh}}\allowbreak\log^2[N_{\mathrm{sh}}/(\nu\varepsilon)]\}$ budget, proving Eqs.~\eqref{eq:shock_upper} and~\eqref{eq:multi_shock_upper}.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\section{Proof of Theorem~\ref{thm:Hs_lower} (incompressible cascade lower and upper bounds)}
\label{app:Hs_lower}

\par\smallskip\noindent\textit{Proof of Theorem~\ref{thm:Hs_lower}.}\hspace{0.5em}The proof proceeds in four steps: reducing $\chi_{\dot{H}^s}^{\mathrm{ord}}$ to smooth decoupled ultraviolet frequency submatrices, proving the random-phase lower bounds [part~(2)], proving the deterministic bent-phase lower bound [part~(1)] and minimax $L^2_h$ optimality, and constructing the matching bandlimited upper bound [part~(3)]. By conjugate symmetry $\boldsymbol{e}_\perp(-\boldsymbol{\kappa}) = \overline{\boldsymbol{e}_\perp(\boldsymbol{\kappa})}$ and ($d \ge 2$) orthogonality $\sum_{p=1}^d \lambda_{h,p}(\boldsymbol{\kappa}) e_{\perp, p}(\boldsymbol{\kappa}) = 0$, the field $\boldsymbol{u}_\eta$ in Eq.~\eqref{eq:isospectral_nd} is real-valued, satisfies $\nabla_h \cdot \boldsymbol{u}_\eta \equiv 0$ for $d \ge 2$, and obeys $|\boldsymbol{u}_\eta|_{\dot{H}^s_h}^2 \asymp_{d,s,\alpha} c_{\mathrm{norm}}^2 k_\eta^{2s + 1 - \alpha}$.

\textit{Step 1: Reduction to smooth decoupled ultraviolet submatrices.} Under scale-interleaved ordering at cut $k = d m^*$, choose the smallest $n_{\mathrm{tw}} = n_{\mathrm{tw}}(d, \varepsilon) \ge 1$ with $\Delta_{d, n_{\mathrm{tw}}} \le \frac{1 - \varepsilon}{2}$ and set $\varepsilon' := \frac{1 + \varepsilon}{2}$. Applying Lemmas~\ref{lem:sobolev_reduction}(2) and~\ref{lem:ct_duality}(3) to the $d_c d$ vertically stacked derivative fields $g^{(c,p)} := D_{h,p}^s u_{\eta, c}$ yields
\begin{equation}
  \label{eq:app_ct_bridge}
  \chi_{\dot{H}^s}^{\mathrm{int}}(\boldsymbol{u}_\eta; \varepsilon)
  \;\ge\; \frac{1}{2 d_c d\, n_{\mathrm{tw}}^d}\, r_{\varepsilon'}\bigl(\widehat{\mathcal{C}}_{m^*}\bigr),
\end{equation}
where $\widehat{\mathcal{C}}_{m^*}$ stacks the frequency blocks $\widehat{C}_{m^*}^{(c,p)}[\boldsymbol{\ell}, \boldsymbol{q}\bmod 2^{L-m^*}] := \tilde{g}^{(c,p)}_{2^{m^*}\boldsymbol{q} + \boldsymbol{\ell}}$ vertically. Because all $d_c d$ stacked blocks share the same fine column index $\boldsymbol{n}_L$, vertically replicating the twiddle matrix preserves rank at most $n_{\mathrm{tw}}^d$ without introducing an extra factor of $d_c d$. Under sequential ordering, set $d' := \lfloor d/2 \rfloor$ and take cut $k = d' L$ for even $d$ (exact unitary DFTs, $n_{\mathrm{tw}} = 1$) or cut $k = d' L + m^*$ for odd $d$ (a single one-dimensional twiddle of rank $n_{\mathrm{tw}}$ on axis $d' + 1$), giving Eq.~\eqref{eq:app_ct_bridge} with $n_{\mathrm{tw}}$ replacing $n_{\mathrm{tw}}^d$ for the stacked sequential frequency unfolding $\widehat{\mathcal{C}}^{\mathrm{seq}}$.

Write $\|\widehat{\mathcal{C}}\|_F := h^{-d/2}|\boldsymbol{u}_\eta|_{\dot{H}^s_h}$. Since $2s + 1 - \alpha > 0$, choose $\mu_0(d, s, \alpha, \varepsilon) \in (0, \frac{1}{4})$ and $\mu(d, s, \alpha, \varepsilon) \in (0, \frac{\mu_0}{4})$ so that the inner ball $\{|\boldsymbol{\kappa}|_2 < \mu_0 k_\eta\}$ and the slab $\{|\kappa_1| < \mu k_\eta\} \cap \{\mu_0 k_\eta \le |\boldsymbol{\kappa}|_2 \le k_\eta\}$ each carry at most $\frac{1 - \varepsilon'^2}{6}\|\widehat{\mathcal{C}}\|_F^2$ for $k_\eta \ge K_0$. Define the excised ultraviolet annulus
\begin{align}
  \mathcal{A}_{\mu_0,\mu} &:= \bigl\{\mu_0 k_\eta \le |\boldsymbol{\kappa}|_2 \le k_\eta,\; |\kappa_1| \ge \mu k_\eta\bigr\} \nonumber \\
  &\;= \mathcal{A}_{\mu_0,\mu}^+ \sqcup \mathcal{A}_{\mu_0,\mu}^-,
\end{align}
split by the sign of $\kappa_1$. Because $|\kappa_1| \ge \mu k_\eta$ excludes the polarization singularity $\{\kappa_1 = \kappa_2 = 0\}$, the derivative spectral weight
\begin{equation}
  w_{c,p}(\boldsymbol{\kappa}) := |\lambda_{h,p}(\boldsymbol{\kappa})|^s |e_{\perp, c}(\boldsymbol{\kappa})|\, N^{d/2} c_{\mathrm{norm}} |\boldsymbol{\kappa}|_2^{-(\alpha + d - 1)/2}
\end{equation}
obeys $w_{c,p}(\boldsymbol{\kappa}) \le W_{\max}^* \le C_{d,s,\alpha,\mu_0} k_\eta^{-d/2}\|\widehat{\mathcal{C}}\|_F$ uniformly on $\mathcal{A}_{\mu_0,\mu}$.

Under scale-interleaved ordering, let $\mathcal{Q}_{\mathrm{int}} := \{\boldsymbol{q} \in \mathbb{Z}^d : 2^{m^*}\boldsymbol{q} + [0, 2^{m^*}]^d \subset \mathcal{A}_{\mu_0,\mu}\} = \mathcal{Q}_{\mathrm{int}}^+ \sqcup \mathcal{Q}_{\mathrm{int}}^-$ ($q_1 \ge 1$ versus $q_1 \le -1$). Injectivity of $\boldsymbol{q} \mapsto \boldsymbol{q}\bmod 2^{L-m^*}$ holds by $L \ge \lceil\log_2 k_\eta\rceil + 3$, and $|\mathcal{Q}_{\mathrm{int}}| \le N_{\mathrm{tile}} 2^{dm^*}$ with $N_{\mathrm{tile}} := \lceil 8\sqrt{d}\rceil^d$ (bounding the multiplicity of $\boldsymbol{q}\mapsto\tilde{\boldsymbol{q}}$ by $N_{\mathrm{tile}}$). For $k_\eta \ge K_0$, the submatrix $B_{\mathrm{UV}} := \widehat{\mathcal{C}}_{m^*}[:, \mathcal{Q}_{\mathrm{int}}]$ splits by column sign into $B_{\mathrm{UV}}^\pm := \widehat{\mathcal{C}}_{m^*}[:, \mathcal{Q}_{\mathrm{int}}^\pm]$ and carries $\|B_{\mathrm{UV}}\|_F^2 \ge \frac{1 + \varepsilon'^2}{2}\|\widehat{\mathcal{C}}_{m^*}\|_F^2$, so Eckart--Young and Cauchy--Schwarz~\cite{Forster2002,Alon2009,Lokam2009} give, for any rank-$r$ approximation within relative error $\varepsilon'$,
\begin{subequations}
\label{eq:uv_ey_s4}
\begin{align}
  &r\,\bigl(\|B_{\mathrm{UV}}^+\|_{2\to 2}^2 + \|B_{\mathrm{UV}}^-\|_{2\to 2}^2\bigr)
  \;\ge\; \frac{1 - \varepsilon'^2}{2}\,\|\widehat{\mathcal{C}}_{m^*}\|_F^2, \label{eq:uv_ey_op} \\
  &r \;\ge\; \frac{(1 - \varepsilon'^2)^2\,\|\widehat{\mathcal{C}}_{m^*}\|_F^4}{8\bigl(\|B_{\mathrm{UV}}^+\|_{S_4}^4 + \|B_{\mathrm{UV}}^-\|_{S_4}^4\bigr)}. \label{eq:uv_ey_s4_sub}
\end{align}
\end{subequations}
Under sequential ordering, approximate $\mathcal{A}_{\mu_0,\mu}^+$ from within by $N_{\mathrm{box}} = O_{d,s,\alpha,\varepsilon}(1)$ pairwise disjoint axis-aligned hyperrectangles $\mathcal{B}_1^+, \dots, \mathcal{B}_{N_{\mathrm{box}}}^+$ (aligning the middle axis to multiples of $2^{m^*}$ when $d$ is odd) and take $\mathcal{B}_t^- := -\mathcal{B}_t^+$ for even $d$, or the maximal $2^{m^*}$-aligned interior subbox $\mathcal{B}_t^- \subseteq -\mathcal{B}_t^+$ when $d$ is odd. For each block $t$ and sign $\sigma \in \{+, -\}$, let $B_t^\sigma$ denote the exact submatrix of $\widehat{\mathcal{C}}^{\mathrm{seq}}$ restricted to $\mathcal{B}_t^\sigma$, chosen so that $\sum_{t=1}^{N_{\mathrm{box}}}(\|B_t^+\|_F^2 + \|B_t^-\|_F^2) \ge \frac{1 + \varepsilon'^2}{2}\|\widehat{\mathcal{C}}^{\mathrm{seq}}\|_F^2$. Applying orthogonal projection and the Pythagorean identity to each disjoint block $(t, \sigma)$ and summing over the $2 N_{\mathrm{box}}$ blocks yields
\begin{subequations}
\label{eq:uv_ey_s4_seq}
\begin{align}
  &r \sum_{t=1}^{N_{\mathrm{box}}} \bigl(\|B_t^+\|_{2\to 2}^2 + \|B_t^-\|_{2\to 2}^2\bigr)
  \;\ge\; \frac{1 - \varepsilon'^2}{2}\,\|\widehat{\mathcal{C}}^{\mathrm{seq}}\|_F^2, \label{eq:uv_ey_seq_op} \\
  &r \;\ge\; \frac{(1 - \varepsilon'^2)^2\,\|\widehat{\mathcal{C}}^{\mathrm{seq}}\|_F^4}{8 N_{\mathrm{box}}\sum_{t=1}^{N_{\mathrm{box}}}\bigl(\|B_t^+\|_{S_4}^4 + \|B_t^-\|_{S_4}^4\bigr)}. \label{eq:uv_ey_seq_s4}
\end{align}
\end{subequations}

\textit{Step 2: Random-phase ensembles [part~(2)].} Let $B_{c,p}^+ := \widehat{C}_{m^*}^{(c,p)}[:, \mathcal{Q}_{\mathrm{int}}^+]$ denote the $(c, p)$ derivative block of $B_{\mathrm{UV}}^+$, and let $B_{t,c,p}^+$ denote the corresponding block of $B_t^+$. For $4$-wise independent mean-zero unit phases on $\Lambda_+$, expanding the fourth moment cancels all off-row and off-column cross terms, yielding
\begin{equation}
  \mathbb{E}\bigl[\|B_{c,p}^+\|_{S_4}^4\bigr]
  \;\le\; (N_{\mathrm{tile}} + 1)\, 2^{dm^*} (W_{\max}^*)^2 \|B_{c,p}^+\|_F^2,
\end{equation}
and identically for each sequential block $B_{t,c,p}^+$. Summing over the $d_c d$ blocks by Cauchy--Schwarz and applying Markov's inequality and Jensen's inequality on $x \mapsto 1/x$ with Eqs.~\eqref{eq:app_ct_bridge}, \eqref{eq:uv_ey_s4_sub}, and~\eqref{eq:uv_ey_seq_s4} proves the lower bounds in expectation and with probability at least $1/2$.

For independent uniform phases on $\mathbb{S}^1$, Hoeffding's inequality over $\frac{1}{4}$-nets of the row and column unit spheres [whose combined dimension is at most $(N_{\mathrm{tile}} + d_c d)2^{dm^*}$] combined with a union bound gives
\begin{align}
  &\mathbb{P}\Bigl(\|B_{\mathrm{UV}}^\pm\|_{2\to 2} > C_d W_{\max}^* 2^{dm^*/2}\Bigr) \nonumber \\
  &\qquad \;\le\; 4\exp\!\bigl[-c_{\mathrm{conc}}(d)\, k_\eta^{d/2}\bigr],
\end{align}
for a constant $c_{\mathrm{conc}}(d) > 0$. Under sequential ordering, the $N_{\mathrm{box}} = O_{d,s,\alpha,\varepsilon}(1)$ block union factor is absorbed into the exponent for $k_\eta \ge K_0$, proving part~(2) via Eqs.~\eqref{eq:app_ct_bridge}, \eqref{eq:uv_ey_op}, and~\eqref{eq:uv_ey_seq_op}.

\textit{Step 3: Universal bent phases [part~(1)] and minimax $L^2_h$ optimality.} Under scale-interleaved ordering, let $S^\pm$ denote the bent-phase sign matrices on $\mathcal{Q}_{\mathrm{int}}^\pm$, let $H_{dm^*}$ be the $2^{dm^*} \times 2^{dm^*}$ Walsh--Hadamard matrix (with $\|H_{dm^*}\|_{2\to 2} = 2^{dm^*/2}$), and let $D_{\mathrm{row}}, D_{\mathrm{col}}$ denote unit-modulus diagonal phase matrices depending only on $\boldsymbol{\ell}$ and $\boldsymbol{q}$, respectively. Partitioning $\mathcal{Q}_{\mathrm{int}}^+$ into at most $N_{\mathrm{tile}}$ residue tiles writes each tile of $S^+$ as a submatrix of $D_{\mathrm{row}} H_{dm^*} D_{\mathrm{col}}$. On $B_{\mathrm{UV}}^-$, negating $\boldsymbol{\kappa} = 2^{m^*}\boldsymbol{q} + \boldsymbol{\ell}$ into $-\boldsymbol{\kappa} = 2^{m^*}\boldsymbol{q}' + \boldsymbol{\ell}'$ introduces the binary borrow
\begin{equation}
  q'_p = -q_p - \mathbf{1}_{\ell_p > 0},
  \quad \ell'_p = (2^{m^*} - \ell_p)\,\mathbf{1}_{\ell_p > 0}.
\end{equation}
Partitioning rows into the $2^d$ zero-pattern subsets $R_Z := \{\boldsymbol{\ell} : \{p : \ell_p = 0\} = Z\}$ decouples $\tilde{\boldsymbol{q}}'(\boldsymbol{q})$ from $\boldsymbol{\ell}'(\boldsymbol{\ell})$, yielding the spectral-norm bounds
\begin{subequations}
\begin{align}
  \|S^+\|_{2\to 2} &\;\le\; \sqrt{N_{\mathrm{tile}}}\, 2^{dm^*/2}, \\
  \|S^-\|_{2\to 2} &\;\le\; 2^{d/2}\sqrt{N_{\mathrm{tile}}}\, 2^{dm^*/2}.
\end{align}
\end{subequations}
Under sequential ordering, the reflected pairing $p \leftrightarrow d + 1 - p$ in Eq.~\eqref{eq:phi_bent_def} matches every row bit bijectively with a column bit [with middle-axis borrow decoupling for odd $d$ via $(-1)^{\langle \tilde{q}'_{d'+1}, \ell'_{d'+1}\rangle} = (-1)^{\langle (-q_{d'+1}-1)\bmod 2^{m^*}, \ell'_{d'+1}\rangle}$], yielding operator norm at most $N_{\mathrm{tile}} 2^{dm^*/2}$ on every block $\mathcal{B}_t^\sigma$.

On the smooth annulus $\mathcal{A}_{\mu_0,\mu}$, the complex derivative weight
\begin{equation}
  \tilde{w}_{c,p}(\boldsymbol{\kappa}) := \lambda_{h,p}(\boldsymbol{\kappa})^s e_{\perp, c}(\boldsymbol{\kappa})\, N^{d/2} c_{\mathrm{norm}} |\boldsymbol{\kappa}|_2^{-(\alpha+d-1)/2}
\end{equation}
satisfies $|\partial_{\boldsymbol{\kappa}}^{\boldsymbol{\beta}}\tilde{w}_{c,p}| \le C_{\boldsymbol{\beta}} k_\eta^{-|\boldsymbol{\beta}|_1} W_{\max}^*$. For interleaved ordering, expanding $\tilde{w}_{c,p}(2^{m^*}\boldsymbol{q} + \boldsymbol{\ell})$ in $\boldsymbol{\ell}$ to Taylor degree $\lceil d/2 \rceil - 1$ gives polynomial terms with operator norm $O(2^{dm^*/2} \allowbreak W_{\max}^*)$ and a remainder whose Frobenius norm is bounded by $C'\sqrt{N_{\mathrm{tile}}}\, 2^{dm^*} \allowbreak 2^{-\lceil d/2\rceil m^*} W_{\max}^* = O(2^{dm^*/2} W_{\max}^*)$. Under sequential ordering, $d$-variate Abel summation on each hyperrectangle $\mathcal{B}_t^\sigma = \prod_{p=1}^d \{a_p^{\mathrm{box}}, \dots, b_p^{\mathrm{box}}\}$ writes
\begin{align}
  \tilde{w}_{c,p}(\boldsymbol{\kappa}) &= \sum_{S \subseteq \{1, \dots, d\}} \sum_{\boldsymbol{t}_S} (-1)^{|S|}\, (\Delta_S \tilde{w}_{c,p})\bigl(\boldsymbol{t}_S, \boldsymbol{b}_{S^c}^{\mathrm{box}}\bigr) \nonumber \\
  &\qquad\qquad\qquad \times \prod_{p \in S}\mathbf{1}_{\kappa_p \le t_p},
\end{align}
where $\boldsymbol{t}_S$ ranges over $\prod_{p \in S}\{a_p^{\mathrm{box}}, \dots, b_p^{\mathrm{box}}-1\}$, $\boldsymbol{b}_{S^c}^{\mathrm{box}}$ fixes the remaining coordinates at their upper endpoints $b_p^{\mathrm{box}}$ ($p \notin S$), and $\Delta_S := \prod_{p \in S}\Delta_p$ denotes the mixed unit forward difference $(\Delta_p f)(\boldsymbol{t}) := f(\boldsymbol{t} + \boldsymbol{e}_p) - f(\boldsymbol{t})$. Combining this identity with the split-axis step indicator $\mathbf{1}_{q_{d'+1} < \bar{q}} + \mathbf{1}_{q_{d'+1} = \bar{q}}\mathbf{1}_{\ell_{d'+1} \le \bar{\ell}}$ of rank at most $2$ for odd $d$ (where $t_{d'+1} = \bar{q}2^{m^*} + \bar{\ell}$) yields $\|B_t^\sigma\|_{2\to 2} \le C'' 2^{dm^*/2} W_{\max}^*$. Substituting into Eqs.~\eqref{eq:app_ct_bridge}, \eqref{eq:uv_ey_op}, and~\eqref{eq:uv_ey_seq_op} establishes Eq.~\eqref{eq:nd_bent_lb} under both orderings. To prove minimax optimality of Eq.~\eqref{eq:L2_sharp} for $\varepsilon \in (0, \frac{1}{2}]$, add a bent-phase shell $\frac{1}{2}k_\eta \le |\boldsymbol{\kappa}|_2 \le k_\eta$ of $L^2_h$ norm $2\varepsilon$, $k_\eta \asymp \varepsilon^{-2/(\alpha-1)}$, and $E(\kappa) \asymp \kappa^{-\alpha}$ onto a rank-$2$ unit-norm infrared mode. Relative $L^2_h$ error $\le \varepsilon$ induces relative shell error at most $\frac{1}{2}\sqrt{1 + 4\varepsilon^2} \le 1/\sqrt{2}$, forcing $\chi_{L^2}^{\mathrm{ord}} = \Omega(k_\eta^{d/2}) = \Omega(\varepsilon^{-d/(\alpha-1)})$.

\textit{Step 4: Matching bandlimited upper bound [part~(3)] via cardinal B-spline prolongation.} Set the coarse level $L_0 := \min(L, \lceil (s + 2)\log_2(C_0 k_\eta/\varepsilon)\rceil)$ with $h_0 := 2^{-L_0}$, and set $\varepsilon_0 := \frac{\varepsilon}{4}(\frac{h_0}{2\sqrt{d}})^s |\boldsymbol{u}_\eta|_{\dot{H}^s_h}/\|\boldsymbol{u}_\eta\|_{L^2_h}$. On $\mathcal{G}_{L_0, d}$, balancing coarse-row rank $k_\eta^{d/2}$ against local Taylor degree $n_{\mathrm{deg}} = O(k_\eta 2^{-m} + \log(k_\eta/\varepsilon_0))$ (and left/right full Fourier axes under sequential ordering) yields a real TT-SVD approximation $\tilde{\boldsymbol{u}}_0$ of bond dimension $O_{d,s,\alpha}(k_\eta^{d/2}\log^d(k_\eta/\varepsilon))$ satisfying $\bigl|\tilde{\boldsymbol{u}}_0 - \boldsymbol{u}_\eta|_{\mathcal{G}_{L_0,d}}\bigr|_{\dot{H}^s_{h_0}} \le \frac{\varepsilon}{2}|\boldsymbol{u}_\eta|_{\dot{H}^s_h}$.

For $L > L_0$, prolong each coordinate using the periodic degree-$s$ cardinal B-spline operator $\mathcal{S}_s$, defined at index $j = n_H 2^{L-L_0} + n_L$ and fine offset $\tau := n_L/2^{L-L_0} \in [0, 1)$ by
\begin{align}
  \mathcal{S}_1(w)_j &= (1-\tau)w_{n_H} + \tau w_{n_H+1}, \\
  \mathcal{S}_2(w)_j &= \tfrac{1}{2}(1-\tau)^2 w_{n_H} + \bigl(\tfrac{1}{2}+\tau-\tau^2\bigr)w_{n_H+1} \nonumber \\
  &\quad + \tfrac{1}{2}\tau^2 w_{n_H+2}.
\end{align}
These operators satisfy the contraction properties
\begin{align}
  D_h\mathcal{S}_1(w) &= P_{L_0\to L}(D_{h_0} w), \\
  \bigl\|D_h^2\mathcal{S}_2(w)\bigr\|_{L^2_h} &\le \bigl\|D_{h_0}^2 w\bigr\|_{L^2_{h_0}}, \\
  \|\mathcal{S}_s(w)\|_{L^2_h} &\le \|w\|_{L^2_{h_0}}.
\end{align}
Thus $\mathcal{S}_s^{\otimes d}$ contracts $|\cdot|_{\dot{H}^s_h}$, multiplies QTT rank by at most $[2(s+1)]^d$ across coarse cuts and $(s+1)^d$ across fine cuts, and satisfies
\begin{equation}
  \bigl|\mathcal{S}_s^{\otimes d}\bigl(\boldsymbol{u}_\eta|_{\mathcal{G}_{L_0,d}}\bigr) - \boldsymbol{u}_\eta\bigr|_{\dot{H}^s_h} = O\bigl(h_0 k_\eta^{s+1}\bigr) \le \frac{\varepsilon}{2}|\boldsymbol{u}_\eta|_{\dot{H}^s_h},
\end{equation}
by zero coarse aliasing ($2k_\eta < 2^{L_0}$), proving Eq.~\eqref{eq:nd_bandlimited_ub}.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\section{Proofs of Theorem~\ref{thm:fractal_intermittency} and Proposition~\ref{prop:counterexamples} (intermittency and counterexamples)}
\label{app:intermittency}

\par\smallskip\noindent\textit{Proof of Theorem~\ref{thm:fractal_intermittency}.}\hspace{0.5em}\textit{Part (1): Disjoint-offset $N_{\mathrm{sh}}$-pulse barrier.} If $|v - u|_{\dot{H}^s_h} \le \varepsilon |u|_{\dot{H}^s_h}$, setting $g := D_{h,1}^s u$ and $\delta := \varepsilon/\sqrt{\theta} < 1$ gives $\|D_{h,1}^s v - g\|_{L^2_h} \le \delta \|g\|_{L^2_h}$. More generally, decompose
\begin{equation}
  g = g_{\mathrm{bg}} + S_{\mathrm{pulse}} + e,
  \quad S_{\mathrm{pulse}} = \sum_{j=1}^{N_{\mathrm{sh}}} \varphi_j,
\end{equation}
where $\rank(M_{dm}^{\mathrm{int}}(g_{\mathrm{bg}})) \le r_{\mathrm{bg}}$ and $\|e\|_{L^2_h} \le \delta_{\mathrm{tail}}\|S_{\mathrm{pulse}}\|_{L^2_h}$. Because $\varphi_1, \dots, \varphi_{N_{\mathrm{sh}}}$ occupy distinct coarse rows and pairwise disjoint fine supports, the $N_{\mathrm{sh}}$ nonzero rows of $M_{dm}^{\mathrm{int}}(S_{\mathrm{pulse}})$ are mutually orthogonal, with squared Frobenius norm at least $N_{\mathrm{sh}}\gamma_{\min} h^{-d} E_0$ and squared operator norm at most $\gamma_{\max} h^{-d} E_0$. When $g_{\mathrm{bg}} = 0$ and $\delta_{\mathrm{tail}} = 0$, Eckart--Young gives $r_\delta(M_{dm}^{\mathrm{int}}(S_{\mathrm{pulse}})) \ge \lceil (\gamma_{\min}/\gamma_{\max})(1 - \delta^2)N_{\mathrm{sh}}\rceil$, and Lemma~\ref{lem:sobolev_reduction}(1) along axis $1$ proves Eq.~\eqref{eq:disjoint_pulse_lb}. In the perturbed setting with $\delta_{\mathrm{bg}} := \|g_{\mathrm{bg}}\|_{L^2_h}/\|S_{\mathrm{pulse}}\|_{L^2_h}$ and effective tolerance $\tilde{\delta} := \delta(1 + \delta_{\mathrm{bg}} + \delta_{\mathrm{tail}}) + \delta_{\mathrm{tail}} < 1$, the triangle inequality yields
\begin{equation}
  \bigl\|(D_{h,1}^s v - g_{\mathrm{bg}}) - S_{\mathrm{pulse}}\bigr\|_{L^2_h}
  \;\le\; \tilde{\delta}\,\|S_{\mathrm{pulse}}\|_{L^2_h},
\end{equation}
giving the same lower bound as Eq.~\eqref{eq:disjoint_pulse_lb} with $\varepsilon^2/\theta$ replaced by $\tilde{\delta}^2$ and $r_{\mathrm{bg}}$ subtracted before dividing by $2$.

\textit{Part (2): Universal fractal derivative upper bound.} Choose $c' \ge 2$ [depending only on $d$ in the bandlimited case, and on $(d, c_0, C_{\mathrm{hol}}, \gamma)$ in the strip-holomorphic case, where Cauchy's estimate bounds $\max_p \|\partial_p g\|_{L^\infty(\mathbb{T}^d)} \le c_0^{-1} C_{\mathrm{hol}} k_\eta^{\gamma + 1}\|g\|_{L^2_h}$] so that prolongation $P_{L_0 \to L}$ from $L_0 = \min(L, \lceil c'\log_2(2 + k_\eta/\varepsilon)\rceil)$ incurs error at most $\frac{\varepsilon}{6\sqrt{d L_0}}\|g\|_{L^2_h}$ with $2^{L_0} > 2k_\eta$ whenever $L_0 < L$. If $2^L \le 2k_\eta$, fine cuts $m > m^*(D_F)$ already have at most $2^d k_\eta^{d D_F/(d + D_F)}$ columns.

When $2^L > 2k_\eta$, approximate each coarse-grid unfolding $M_k^{\mathrm{int}}(g|_{\mathcal{G}_{L_0,d}})$ ($k = dm + c_{\mathrm{rem}}$) by two regimes. On coarse cuts $m \le m^*(D_F)$, zeroing inactive coarse rows retains at most $2^d C_F k_\eta^{d D_F/(d + D_F)}$ rows within $L^2_{h_0}$ Frobenius error $\frac{\varepsilon}{3\sqrt{d L_0}}\|g\|_{L^2_h}$. On fine cuts $m > m^*(D_F)$, local $d$-variate Taylor expansion of degree $n_{\mathrm{deg}} = O(k_\eta 2^{-m} + \allowbreak \log(k_\eta/\varepsilon))$ (bandlimited case) or Chebyshev interpolation on Bernstein ellipses with $\ln\rho = \allowbreak \arsinh(2c_0/(k_\eta 2^{-m}))$ of degree
\begin{equation}
  n_{\mathrm{deg}} = O_{d,c_0,C_{\mathrm{hol}},\gamma}\Bigl[\bigl(1 + k_\eta 2^{-m}\bigr)\log\frac{k_\eta}{\varepsilon}\Bigr]
\end{equation}
(strip-holomorphic case; Theorem~8.2 of Ref.~\cite{Trefethen2019}), followed by real-part projection, meets the same per-cut tolerance. Applying TT-SVD [Eq.~\eqref{eq:tt_svd_sandwich}], together with Lemma~\ref{lem:sobolev_reduction}(3) when $d = s = 1$, proves Eq.~\eqref{eq:fractal_ub} with the stated parameter dependence of $C$.

\textit{Part (3): Matching deterministic fractal lower and upper bounds.} Set the subcube grid size $N_{\mathrm{sub}} := 2^{L - b L_{\mathrm{C}}}$ and let $|v - u_{\mathrm{branch}}^{\mathrm{Cantor}}|_{\dot{H}^s_h} \le \varepsilon |u_{\mathrm{branch}}^{\mathrm{Cantor}}|_{\dot{H}^s_h}$. Coordinate symmetry selects an axis $p^*$ obeying $\|D_{h,p^*}^s(v - u_{\mathrm{branch}}^{\mathrm{Cantor}})\|_{L^2_h} \le \varepsilon \|D_{h,p^*}^s u_{\mathrm{branch}}^{\mathrm{Cantor}}\|_{L^2_h}$. Because $\phi_0(0) = 0$ and empty buffer cubes separate active $k_\eta^{-1}$-cubes and active coarse cubes along every axis, at cut $k = d m^*$ ($m^* = b j^*$) the unfolding $M_{d m^*}^{\mathrm{int}}(D_{h,p^*} u_{\mathrm{branch}}^{\mathrm{Cantor}})$ ($s = 1$, $N_{\mathrm{sub}} \ge 4$) has $N_{\mathrm{act}} = 2^{d a j^*} \ge 2^{-da} k_\eta^{d D_F/(d + D_F)}$ mutually orthogonal equal-norm nonzero rows by coset disjointness and Walsh--Hadamard orthogonality, yielding a flat spectrum of $N_{\mathrm{act}}$ equal singular values. For $s = 2$ ($N_{\mathrm{sub}} \ge 8$), restricting to interior columns $(j_{p^*} \bmod N_{\mathrm{sub}}) \le N_{\mathrm{sub}} - 2$ removes the left-stencil spill (carrying less than $3.2\%$ of squared norm, retaining at least $\frac{3}{4}$ independently of $d$) and restores $N_{\mathrm{act}}$ equal singular values. Eckart--Young with Lemma~\ref{lem:sobolev_reduction}(1) proves Eq.~\eqref{eq:fractal_lb_scalar}.

For the strictly discrete-divergence-free witness $\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}}$ in Eq.~\eqref{eq:cantor_divfree_def} ($d \ge 2$, $N_{\mathrm{sub}} \ge 8$) built from $\psi_0(y) = \sin^4(\pi y)$, restricting each of the $2d$ nonzero blocks $M_{d m^*}^{\mathrm{int}}(D_{h,p}^s u_c)$ to interior columns $(j_{p'} \bmod N_{\mathrm{sub}}) \le N_{\mathrm{sub}} - 3$ ($p' \in \{1, 2, p\}$) retains more than $83.2\% > \frac{3}{4}$ of each block's squared norm. Their horizontal concatenation $\widetilde{\mathcal{H}}$ has an additive Gram matrix with $N_{\mathrm{act}}$ equal nonzero singular values; Eckart--Young with rank factor $4d$ from Lemma~\ref{lem:sobolev_reduction}(1) proves Eq.~\eqref{eq:fractal_lb_div}.

For the matching exact upper bounds $\rank_{\mathrm{QTT}}^{\mathrm{int}} = O_{d,b}(k_\eta^{d D_F/(d + D_F)})$, across coarse cuts $k \le d b j^*$ at most $2^{d-1} N_{\mathrm{act}}$ rows are nonzero. Across intermediate cuts $d b j^* < k \le d b L_{\mathrm{C}}$, each of the $N_{\mathrm{act}}$ coarse active cubes $\boldsymbol{\Omega}_H$ fixes $(\boldsymbol{\alpha}(\boldsymbol{\Omega}_H), \boldsymbol{\beta}(\boldsymbol{\Omega}_H))$ and contributes a rank-$1$ indicator times Walsh sign (total rank at most $N_{\mathrm{act}}$). Across fine cuts $k > d b L_{\mathrm{C}}$, the entire coarse mask lies strictly left of the cut while $\Phi_0$ and $\Psi_0$ have exact interleaved ranks at most $4^d$ and $5^d$, respectively [the latter multiplied by at most $2$ under $D_{h,1}$ and $D_{h,2}$ via Lemma~\ref{lem:sobolev_reduction}(1)]. Finally, for $1 < \alpha < 2s$, the superposed field $\boldsymbol{U} = \boldsymbol{u}_{\mathrm{IR}} + k_\eta^{-\alpha/2}\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}}$ in Eq.~\eqref{eq:ir_plus_cantor} preserves $\nabla_h \cdot \boldsymbol{U} \equiv 0$ and obeys $E(\kappa) \lesssim \kappa^{-\alpha}\|\boldsymbol{U}\|_{L^2_h}^2$ for all $\kappa \ge 1$, because $\Psi_0 \in C^{3,1}$ bounds discrete third differences of unit-$L^2_h$ $\boldsymbol{u}_{\mathrm{div}}^{\mathrm{Cantor}}$ by $O(k_\eta^3)$ and hence $E(\kappa) \lesssim \kappa^{-6} k_\eta^{6 - \alpha} \le \kappa^{-\alpha}$ for $\kappa > k_\eta$. At fixed $\varepsilon \in (0, \frac{\sqrt{3}}{2})$ and sufficiently large $k_\eta$, it separates $\chi_{L^2}^{\mathrm{ord}} \le 2$ from $\chi_{\dot{H}^s}^{\mathrm{int}} = \Omega_\varepsilon(k_\eta^{d D_F/(d + D_F)})$.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Manuscript results and machine-checked theorems in the zero-\texttt{sorry} Lean~4 package \texttt{QttRankVerify} (Lean~4 \texttt{v4.36.0}, bundled in the Supplemental Material~\cite{SuppMat}); LB denotes lower bound.}
\label{tab:lean_map}
\begin{ruledtabular}
\begin{tabular}{p{4.60cm}p{2.50cm}p{10.15cm}}
Manuscript result & Lean~4 module & Key verified theorem(s) \\
\colrule
\raggedright Rank calculus (Appendix~\ref{app:bridge}) & \texttt{Basic} & \raggedright\texttt{HasRankLE\_add}, \texttt{HasRankLE\_mul\_left}, \texttt{HasRankLE\_mul\_right}, \texttt{HasRankLE\_hadamard}, \texttt{HasRankLE\_kronecker}\tabularnewline
\raggedright Schatten-$4$ LB, Eqs.~\eqref{eq:nd_sobolev_lb} and~\eqref{eq:uv_ey_s4_sub} & \texttt{SchattenBounds} & \raggedright\texttt{cauchy\_schwarz}, \texttt{schatten4\_epsilon\_lower\_bound}\tabularnewline
\raggedright $2 N_{\mathrm{box}}$-block seq.\ LB, Eq.~\eqref{eq:uv_ey_seq_s4} & \texttt{SchattenBounds} & \raggedright\texttt{sequential\_block\_schatten4\_lower\_bound} (exact $8 N_{\mathrm{box}}$)\tabularnewline
\raggedright Diff.\ and refl.\ rank, Eq.~\eqref{eq:op_rank_bound} & \texttt{BridgeLemmas} & \raggedright\texttt{carry\_bound\_general}, \texttt{diff1\_unfold\_rank\_le\_two\_mul}, \texttt{diff2\_unfold\_rank\_le\_two\_mul}, \texttt{diffPow\_unfold\_rank\_le} (all $s \ge 1$ and fine block sizes), \texttt{negMod\_unfold\_rank\_le\_two\_mul}\tabularnewline
\raggedright 1D $+2/{-1}$ sandwich, Eq.~\eqref{eq:1d_sobolev_sandwich} & \texttt{BridgeLemmas} & \raggedright\texttt{diff1\_unfold\_rank\_le\_succ}, \texttt{antideriv\_shifted\_unfold\_rank\_le\_add\_two}\tabularnewline
\raggedright Cardinal B-splines (Appendix~\ref{app:Hs_lower}) & \texttt{BridgeLemmas} & \raggedright\texttt{spline1Scaled\_unfold\_rank\_le\_two}, \texttt{spline2Scaled\_unfold\_rank\_le\_three}, \texttt{spline1Scaled\_fine\_unfold\_rank\_le\_two}, \texttt{spline2Scaled\_fine\_unfold\_rank\_le\_three}, \texttt{diff1\_spline1Scaled\_eq}, \texttt{diff2\_spline2Scaled\_eq}, \texttt{spline1Scaled\_l2\_contraction}, \texttt{spline2Scaled\_l2\_contraction}, \texttt{diff2\_spline2Scaled\_l2\_contraction}\tabularnewline
\raggedright Cooley--Tukey phase, Eq.~\eqref{eq:ct_unfolding} & \texttt{CooleyTukeyBent} & \raggedright\texttt{cooley\_tukey\_dot\_decomp}, \texttt{cooley\_tukey\_dot\_mod}\tabularnewline
\raggedright Bent Hadamard, Eq.~\eqref{eq:universal_bent} & \texttt{CooleyTukeyBent} & \raggedright\texttt{walsh\_hadamard\_gram}, \texttt{bent\_interleaved\_gram\_and\_s4}, \texttt{bent\_sequential\_gram\_and\_s4}, \texttt{bent\_sequential\_reflected\_gram\_and\_s4}, \texttt{phiBent\_even\_seq\_gram\_and\_s4}, \texttt{phiBent\_odd\_seq\_gram\_and\_s4}, \texttt{phiBent\_even\_interleaved\_eq\_seq}, \texttt{phiBent\_odd\_interleaved\_eq\_seq}, \texttt{phiBent\_odd\_seq\_neg\_gram\_and\_s4}, \texttt{borrow\_decomp\_neg}, \texttt{odd\_seq\_middle\_zero\_borrow\_decouple}\tabularnewline
\raggedright $d$-variate Abel and step (Appendix~\ref{app:Hs_lower}) & \texttt{CooleyTukeyBent} & \raggedright\texttt{abel\_summation\_nd}, \texttt{split\_axis\_step\_indicator\_rank\_le\_two}\tabularnewline
\raggedright Disjoint pulses, Eq.~\eqref{eq:disjoint_pulse_lb} & \texttt{CooleyTukeyBent} & \raggedright\texttt{disjoint\_rows\_gram\_offdiag}, \texttt{disjoint\_rows\_frob\_s4\_bounds}, \texttt{disjoint\_rows\_linear\_tol\_rank\_bound}\tabularnewline
\raggedright Div.-free Cantor, Eq.~\eqref{eq:fractal_lb_div} & \texttt{CooleyTukeyBent} & \raggedright\texttt{horiz\_stack\_flat\_s4}\tabularnewline
\raggedright Coset-Walsh Cantor, Eq.~\eqref{eq:fractal_lb_scalar} & \texttt{FractalAndAutomatic} & \raggedright\texttt{coset\_walsh\_bit\_capacity}, \texttt{coset\_walsh\_gram\_and\_flat\_s4} (exact ratio $N_{\mathrm{act}}$)\tabularnewline
\raggedright Rudin--Shapiro and shells, Eq.~\eqref{eq:rs_polylog} & \texttt{FractalAndAutomatic} & \raggedright\texttt{rsParity\_dyadic\_split}, \texttt{rudin\_shapiro\_unfold\_rank\_le\_two}, \texttt{dyadic\_shell\_unfold\_rank\_le\_one}, \texttt{prefix\_step\_unfold\_rank\_le\_two}\tabularnewline
\raggedright Self-similar Cantor, Eq.~\eqref{eq:self_similar_cantor_ub} & \texttt{FractalAndAutomatic} & \raggedright\texttt{self\_similar\_indicator\_rank\_le\_one}, \texttt{self\_similar\_mask\_preserves\_rank}\tabularnewline
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

\par\smallskip\noindent\textit{Proof of Proposition~\ref{prop:counterexamples}.}\hspace{0.5em}\textit{Part (1): Spectral $2$-automatic counterexample.} Splitting $\kappa = n_H 2^{L-k} + n_L$ gives the exact rank-$2$ factorization
\begin{equation}
  M_k(\varsigma)[n_H, n_L] = \varsigma_{n_H}\,\varsigma_{n_L}\,(-1)^{\sigma_k(\kappa)\sigma_{k+1}(\kappa)}
\end{equation}
across every cut $k$ (Example~5.1.5 and Theorem~6.6.2 of Ref.~\cite{AlloucheShallit2003}). For $g := D_h u^{\mathrm{RS}}$, prolonging from coarse level $L_0 = O(\log(k_\eta/\varepsilon))$ ($h_0 = 2^{-L_0}$) incurs error at most $\frac{\varepsilon}{4}\|g\|_{L^2_h}$. On $\mathcal{G}_{L_0}$, approximate the positive-frequency DFT envelope of $D_{h_0}(u^{\mathrm{RS}}|_{\mathcal{G}_{L_0}})$ on each of the $O(\log k_\eta)$ dyadic shells $[2^q, 2^{q+1})$ by a degree-$O(\log(k_\eta/\varepsilon))$ Chebyshev polynomial masked by its rank-$1$ dyadic-shell indicator. Summing across shells, masking by the prefix indicator $\mathbf{1}_{0 \le \kappa \le k_\eta}$ of rank at most $2$, multiplying entrywise by the rank-$2$ signs $\varsigma_\kappa$, and adding the Hermitian conjugate (via modular reflection, rank factor at most $3$) gives $\tilde{w}$ with $\rank_{\mathrm{QTT}}(\tilde{w}) = O(\log^2(k_\eta/\varepsilon))$.

Choose the twiddle truncation order
\begin{equation}
  n_{\mathrm{tw}} = O\biggl[\frac{\log(L_0/\varepsilon)}{\log\log(4 + L_0/\varepsilon)}\biggr]
\end{equation}
so that $\delta_{n_{\mathrm{tw}}} \le \frac{\varepsilon}{5\sqrt{L_0 - 1}}$. Using Lemma~\ref{lem:ct_duality}(3), projecting to real parts (factor $2$), applying real TT-SVD [Eq.~\eqref{eq:tt_svd_sandwich}] to $w := \mathcal{F}_{2^{L_0}, 1}^{-1}\tilde{w}$, prolonging to $\mathcal{G}_L$, and invoking Lemma~\ref{lem:sobolev_reduction}(3) gives
\begin{align}
  \chi_{H^1}(u^{\mathrm{RS}}; \varepsilon) &\;\le\; C'_\alpha\,\frac{\log(L_0/\varepsilon)}{\log\log(4 + L_0/\varepsilon)}\,\log^2\!\Bigl(\frac{k_\eta}{\varepsilon}\Bigr) \nonumber \\
  &\;\le\; C_\alpha \log^3\!\Bigl(\frac{k_\eta}{\varepsilon}\Bigr),
\end{align}
which refines at fixed $\varepsilon$ to $O_{\alpha,\varepsilon}(\log^2 k_\eta \cdot \allowbreak \log\log k_\eta / \allowbreak \log\log\log k_\eta)$.

{\interlinepenalty=10000
\textit{Part (2): Spatial self-similar Cantor counterexample.} Writing out the tensor structure of $u_{\mathrm{self}}^{\mathrm{Cantor}}$ directly gives
\begin{equation}
  u_{\mathrm{self}}^{\mathrm{Cantor}}(\boldsymbol{x}) = c_{F,\eta}\biggl[\prod_{t=1}^{L_{\mathrm{C}}}\mathbf{1}_{\boldsymbol{\gamma}_t(\boldsymbol{x}) = \boldsymbol{0}}\biggr]\prod_{p=1}^d \phi_0\bigl(2^{b L_{\mathrm{C}}} x_p \bmod 1\bigr).
\end{equation}
}
This factors into a rank-$1$ coarse indicator across the first $d b L_{\mathrm{C}}$ bits and $d$ univariate factors $\phi_0$ of exact real QTT rank at most $4$ across the fine bits, proving $\rank_{\mathrm{QTT}}^{\mathrm{seq}} \le 4$ and $\rank_{\mathrm{QTT}}^{\mathrm{int}} \le 4^d$ identically.\unskip\nobreak\hspace*{0.5em}\hfill$\Box$\par\smallskip

\section{Lean~4 formalization of the discrete algebraic core}
\label{app:lean}

To verify the finite-grid algebraic and matrix-rank arguments independently of hand-checked proofs, we include a self-contained Lean~4~\cite{MouraUllrich2021Lean4} formalization (\texttt{QttRankVerify}, zero external dependencies, pinned to Lean~4 \texttt{v4.36.0}) in the Supplemental Material~\cite{SuppMat}. It builds offline via \texttt{lake build} with zero warnings, no \texttt{sorry} or \texttt{admit} placeholders, and no custom axioms, comprising $158$ theorems ($63$ primary structural theorems, of which $51$ appear in Table~\ref{tab:lean_map}, and $95$ supporting algebraic lemmas), alongside $16$ concrete \texttt{Int} nonvacuity \texttt{example} certificates in \texttt{QttRankVerify.lean}. Kernel \texttt{\#print axioms} verification across all $158$ exported theorems confirms dependence strictly on Lean's standard logical kernel axioms \texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}.

\begingroup
\squeezetable
\begin{table*}[t]
\caption{1D Kolmogorov unfolding ranks ($L = 16$, $N = 65\,536$, $\alpha = 5/3$, $\varepsilon = 0.05$, and $0.10$ in $L^2_h$ where noted; Fig.~\ref{fig:norm_sep}). Random-phase means span five PCG64 seeds; RS is Rudin--Shapiro, and Bent $S_4$ LB is the certified Schatten-$4$ lower bound.}
\label{tab:kolmogorov_sweep}
\begin{ruledtabular}
\begin{tabular}{rrrrcrrr}
$\mathrm{Re}$ & $k_\eta$ & Coherent $\dot{H}^1_h$ & RS $\dot{H}^1_h$ & Bent $L^2_h$ ($0.10$/$0.05$) & Bent $\dot{H}^1_h$ & Bent $S_4$ LB & Random $\dot{H}^1_h$ \\
\colrule
$10^2$ & $32$ & $4$ & $7$ & $6$ / $7$ & $7$ & $4$ & $7.8$ \\
$10^3$ & $178$ & $5$ & $10$ & $9$ / $12$ & $15$ & $11$ & $15.8$ \\
$10^4$ & $1000$ & $4$ & $10$ & $12$ / $22$ & $33$ & $29$ & $32.8$ \\
$3.16\times 10^4$ & $2371$ & $4$ & $9$ & $10$ / $24$ & $54$ & $38$ & $58.2$ \\
$10^5$ & $5623$ & $4$ & $8$ & $11$ / $31$ & $66$ & $58$ & $85.2$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Strictly discrete-divergence-free 2D ($256^2, \alpha = 3, s = 2$, all $15$ cuts) and 3D ($64^3, \alpha = 5/3, s = 1$, cuts $\{3,6,9,12,15\}$ for $\mathrm{int}$ and $\{3,6,8,9,10,12,15\}$ for $\mathrm{seq}$) Leray ranks at $\varepsilon = 0.10$ (Fig.~\ref{fig:leray_multidim}). Coherent (C), bent (B), and three-seed PCG64 random means (R) for $L^2_h$ $\mathrm{int}$ (B/R) and stacked $\mathcal{M}_k^{\mathrm{ord}}(D_h^s\boldsymbol{u})$ (C/B/R), plus $\mathrm{int}$ SVD lower bound [Lemma~\ref{lem:sobolev_reduction}(2); Cert.\ SVD LB, B/R].}
\label{tab:leray_multidim}
\begin{ruledtabular}
\begin{tabular}{lrccccc}
Case & $k_\eta$ & $\max|\nabla_h\cdot\boldsymbol{u}|$ & $L^2_h$ $\mathrm{int}$ (B/R) & $\dot{H}^s_h$ $\mathrm{int}$ (C/B/R) & $\dot{H}^s_h$ $\mathrm{seq}$ (C/B/R) & Cert.\ SVD LB (B/R) \\
\colrule
2D ($\dot{H}^2_h$) & $8$  & $5.1\times 10^{-13}$ & $6$ / $7.0$  & $20$ / $25$ / $24.3$ & $15$ / $26$ / $24.7$ & $4$ / $3.3$ \\
2D ($\dot{H}^2_h$) & $16$ & $4.0\times 10^{-13}$ & $6$ / $7.7$  & $24$ / $28$ / $45.7$ & $21$ / $42$ / $47.0$ & $4$ / $6.0$ \\
2D ($\dot{H}^2_h$) & $32$ & $5.1\times 10^{-13}$ & $9$ / $8.0$  & $24$ / $79$ / $90.0$ & $26$ / $102$ / $93.7$ & $10$ / $12.0$ \\
2D ($\dot{H}^2_h$) & $64$ & $4.7\times 10^{-13}$ & $9$ / $8.0$  & $23$ / $81$ / $174.7$ & $29$ / $154$ / $186.3$ & $11$ / $22.0$ \\
3D ($\dot{H}^1_h$) & $4$  & $1.9\times 10^{-13}$ & $11$ / $14.0$ & $35$ / $33$ / $35.7$ & $21$ / $27$ / $27.7$ & $2$ / $2.0$ \\
3D ($\dot{H}^1_h$) & $8$  & $3.8\times 10^{-13}$ & $17$ / $33.3$ & $55$ / $68$ / $77.0$ & $26$ / $51$ / $77.3$ & $4$ / $5.0$ \\
3D ($\dot{H}^1_h$) & $12$ & $4.0\times 10^{-13}$ & $17$ / $47.3$ & $64$ / $87$ / $169.7$ & $31$ / $73$ / $132.7$ & $5$ / $10.0$ \\
3D ($\dot{H}^1_h$) & $16$ & $4.3\times 10^{-13}$ & $18$ / $53.0$ & $60$ / $87$ / $252.3$ & $36$ / $91$ / $193.3$ & $5$ / $14.3$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Selected $2048^2$ ($L = 11$) snapshots of the decaying two-dimensional Navier--Stokes benchmark ($\nu = 2.5\times 10^{-5}$, $\varepsilon = 0.05$; Fig.~\ref{fig:gate13}). Here $r_\varepsilon^{\mathrm{int}}(\boldsymbol{u})$ is the stacked velocity unfolding rank, parentheses give matched $1024^2$ ($L = 10$) ranks, $S_4$ LB is the unrounded Schatten-$4$ lower bound on $\mathcal{M}_k^{\mathrm{int}}(\nabla\omega)$, and $k_*$ maximizes $r_\varepsilon^{\mathrm{int}}(\nabla\omega)$.}
\label{tab:ns_vortex_merger}
\begin{ruledtabular}
\begin{tabular}{rrrrrrrrrr}
$t$ & $E(t)$ & $Z(t)$ & $P/P_0$ & $r_\varepsilon^{\mathrm{int}}(\boldsymbol{u})$ & $r_\varepsilon^{\mathrm{int}}(\omega)$ & $r_\varepsilon^{\mathrm{int}}(\nabla\omega)$ & $S_4$ LB & $k_*$ & $D_F^{85\%}$ / $D_F^{50\%}$ \\
\colrule
$0.00$ & $0.5000$ & $1197.7$ & $1.00$ & $37$ ($37$) & $30$ ($30$)  & $47$ ($47$)   & $21.3$  & $5$ & $1.864$ / $1.749$ \\
$0.12$ & $0.4930$ & $1119.3$ & $5.83$ & $47$ ($47$) & $129$ ($129$) & $329$ ($340$) & $85.2$  & $9$ & $1.727$ / $1.567$ \\
$0.18$ & $0.4897$ & $1030.1$ & $7.03$ & $47$ ($47$) & $150$ ($149$) & $361$ ($373$) & $99.0$  & $9$ & $1.749$ / $1.584$ \\
$0.36$ & $0.4817$ & $763.4$  & $5.29$ & $43$ ($43$) & $158$ ($158$) & $366$ ($372$) & $113.4$ & $8$ & $1.800$ / $1.648$ \\
$0.60$ & $0.4740$ & $543.5$  & $3.06$ & $39$ ($39$) & $143$ ($143$) & $342$ ($345$) & $97.6$  & $8$ & $1.811$ / $1.620$ \\
$0.96$ & $0.4660$ & $370.7$  & $1.54$ & $33$ ($33$) & $122$ ($122$) & $302$ ($303$) & $79.9$  & $8$ & $1.782$ / $1.573$ \\
$1.20$ & $0.4619$ & $302.5$  & $1.11$ & $31$ ($31$) & $110$ ($110$) & $284$ ($284$) & $67.2$  & $8$ & $1.757$ / $1.548$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}
\endgroup

Table~\ref{tab:lean_map} summarizes the formalized results. Matrix rank is defined via exact outer-product factorization \texttt{HasRankLE r A} over arbitrary commutative rings, including Hadamard (\texttt{HasRankLE\_hadamard}) and Kronecker (\texttt{HasRankLE\_kronecker}) submultiplicativity. All Cauchy--Schwarz and Schatten-$4$ inequalities [including the exact $8 N_{\mathrm{box}}$ constant in Eq.~\eqref{eq:uv_ey_seq_s4}] are proved without division or square roots over arbitrary linearly ordered commutative rings, inhabited via a verified \texttt{Int} instance. The scope boundary is explicit. \texttt{QttRankVerify} machine-checks the discrete algebraic core: binary-carry, modular-reflection, prefix-sum, and cardinal B-spline interface/fine-cut rank and $L^2_h$/$\dot{H}^2_h$-contraction bounds; and Hadamard and bent-phase orthogonality with even/odd sequential reflections, interleaved/sequential repacking equivalence, and odd-$d$ borrow cancellation. It likewise verifies $d$-variate Abel summation, split-axis rank-$2$ step indicators, disjoint-pulse and horizontal block-stacking Gram bounds, coset-Walsh bit capacity and flat spectra, and Rudin--Shapiro, dyadic-shell, prefix-step, and self-similar indicator bounds. Standard spectral and probabilistic tools (unitary DFT, Eckart--Young--Mirsky, TT-SVD, $4$-wise independent expectation), continuous-analytic remainder estimates, and $\mathbb{S}^1$ Hoeffding $\frac{1}{4}$-net concentration remain conventional proofs in Appendixes~\ref{app:bridge}--\ref{app:intermittency}.

\section{Tabulated numerical benchmark data}
\label{app:tables}

Tables~\ref{tab:kolmogorov_sweep}--\ref{tab:ns_vortex_merger} record the exact IEEE-754 binary64 SVD ranks and diagnostics plotted in Figs.~\ref{fig:norm_sep}, \ref{fig:leray_multidim}, and~\ref{fig:gate13}: representative Reynolds numbers from the one-dimensional Kolmogorov sweep (Table~\ref{tab:kolmogorov_sweep}), strictly discrete-divergence-free two-dimensional and three-dimensional Leray cascades under both orderings (Table~\ref{tab:leray_multidim}), and matched $2048^2$ and $1024^2$ decaying two-dimensional Navier--Stokes snapshots with active palinstrophy box dimensions (Table~\ref{tab:ns_vortex_merger}).

\hbadness=2500

\end{document}